%% file: BoxCongruences.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{needspace,booktabs,microtype,geometry,xcolor,fancyhdr,enumitem,graphicx}
\definecolor{navy}{HTML}{192F49}
\definecolor{teal}{HTML}{00665E}
\definecolor{mist}{HTML}{ECF3F3}
\definecolor{quiet}{HTML}{50637A}
\usepackage[unicode,colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal,
  bookmarksnumbered=true,pdfauthor={Aditya Bhattad},pdftitle={Box congruences and reciprocal moments},
  pdfsubject={Conditional estimates from a truncated height inequality}]{hyperref}
\setlist{itemsep=.14em,topsep=.32em,parsep=0pt,leftmargin=1.7em}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}{-2.1ex plus -.5ex minus -.2ex}{1.45ex}{\color{navy}\sffamily\Large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}{-2ex plus -.5ex minus -.2ex}{.95ex}{\color{teal}\sffamily\large\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{0pt}{-1.7ex}{.7ex}{\color{navy}\bfseries}}
\makeatother
\newcommand{\nextsection}{\par\Needspace{11\baselineskip}\vspace{1.3em}}
\newcommand{\partline}[1]{\clearpage\noindent{\small\color{teal}\sffamily\bfseries #1}\par\nobreak\vspace{.2em}\nobreak}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{navy}#1.}\enspace}
\newtheoremstyle{formal}{.75em}{.55em}{\itshape}{}{\color{navy}\bfseries}{.}{.5em}{}
\theoremstyle{formal}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\G}{\mathbb G}
\newcommand{\N}{\mathbb N}
\newcommand{\cO}{\mathcal O}

\newcommand{\cM}{\mathcal M}

\newcommand{\ep}{\varepsilon}
\newcommand{\vp}{v_p}

\newcommand{\1}{\mathbf 1}
\newcommand{\V}{\textnormal{(V)}}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ceil}[1]{\lceil#1\rceil}
\newcommand{\floor}[1]{\lfloor#1\rfloor}
\newcommand{\supp}{\operatorname{Supp}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\cond}{cond}
\DeclareMathOperator{\lcm}{lcm}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\divi}{div}

\DeclareMathOperator{\vol}{vol}
\newcommand{\proofguide}{\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/81b0d9dcb320733f585edf6bd062d37ec4e9fdd6/box-congruences-and-moments/guide}{proof guide}}
\newcommand{\leansource}{\href{https://github.com/pissedmf/box-congruences-and-reciprocal-moments/tree/81b0d9dcb320733f585edf6bd062d37ec4e9fdd6/box-congruences-and-moments/lean}{Lean source}}
\begin{document}
\input{sections/overview}
\input{sections/curves}
\input{sections/finite}
\input{sections/comparison}
\input{sections/heights}
\input{sections/sites}
\input{sections/selection}
\input{sections/applications}
\input{sections/fourier}
\input{sections/adelic}
\input{sections/patches}
\input{sections/pairs}
\input{sections/certificate}
\input{sections/algebra}
\input{sections/triples}
\input{sections/triangle}
\input{sections/limits}
\input{sections/notes}

\end{document}

%% file: sections/overview.tex
\thispagestyle{plain}
\noindent{\color{teal}\sffamily\small\bfseries DIOPHANTINE GEOMETRY \quad / \quad ANALYTIC NUMBER THEORY}\par
\vspace{1.5em}
\noindent{\color{navy}\sffamily\fontsize{26}{30}\selectfont\bfseries
Box congruences and\\[2pt] reciprocal moments\par}
\vspace{.65em}
\noindent{\large\color{quiet}Interpolation, partial leading coefficients and conductor cycles}\par
\vspace{.85em}
\noindent{\sffamily\bfseries Aditya Bhattad}\enspace
{\small\sffamily\color{quiet}\href{https://github.com/pissedmf}{@pissedmf}
\enspace $\cdot$ \enspace 27 December 2026 \enspace $\cdot$ \enspace \leansource\ \texttt{81b0d9dc} \enspace $\cdot$ \enspace \proofguide}\par
\smallskip
\noindent{\small\sffamily\color{quiet}Primary research by 6.3 Astra \enspace $\cdot$ \enspace Lean proofs and exposition by OpenAI Codex (GPT-6)}\par
\vspace{.7em}
\noindent{\color{teal}\rule{\linewidth}{1pt}}\par
\vspace{1.1em}
\noindent
How many integer points in a translated box can have a prescribed product modulo
$q$? How often can two tuples give the same sum of modular inverses?
In the first problem the natural scale is the volume of the box divided by $q$,
with a minimum of one. In the second, every subset of the summands can impose
a different scale. A cancellation at just one prime can change which subset matters.

\medskip\noindent
We develop a common conditional argument. A deformation of maps from a curve
turns local polynomial tests into inequalities for divisors. A second prime forces
a collision of many integer sites on one model. The truncated height inequality
\V\ converts this collision into a contradiction. Three versions of the local
test give estimates for separate monic factors, sparse systems and partial
leading coefficients. Applying the last test to weighted reciprocal sums
requires retaining the precision of subsums at every prime. We work out the
result for prime powers, forests of conductor incidences, all pairs of lists
and specified families of triples.

\medskip\noindent
For instance, for a unit $c$ and a translated box of $M$ integer tuples in
fixed dimension $n$, our product estimate is
\[
 \#\{x\text{ in the box}:\ x_1\cdots x_n\equiv c\pmod q\}
 \ll_{n,\ep} M^\ep(1+M/q).
\]
The length and position of each side may vary independently.

\medskip\noindent
All counting estimates obtained from the geometric argument are conditional on
\V. The general mixed problem retains a possible loss. The final sections
locate that loss and describe a limitation of one projection method.

\vspace{1.25em}
\noindent{\color{navy}\sffamily\bfseries A first example}\par\smallskip
At $q=p^{6h}$, take three lengths $p^{2h}$ and additive orders
$p^{2h},p^{2h},p^{6h}$. The total volume equals $q$. Yet the first two
lists have $p^{4h}$ pairs in a subgroup of size $p^{2h}$. Orthogonality
and Cauchy--Schwarz force a factor of order $p^{2h}$ for suitable indicator
weights. The subset scale below predicts precisely this factor.

\vfill
\noindent{\color{quiet}\small\sffamily
AI-assisted manuscript and Lean development. See Section~\ref{sec:checks} for scope and credits.\\[3pt]
2020 Mathematics Subject Classification \quad 11D79 \quad 11G50 \quad 11L07 \quad 14C20\par}
\clearpage
\thispagestyle{plain}
\tableofcontents
\vspace{1em}
\noindent{\large\color{navy}\sffamily\bfseries How the proofs fit together}\par
\smallskip
\noindent\includegraphics[width=\linewidth]{route.pdf}
\smallskip
\noindent
For the arithmetic applications one can start with the boxed hypothesis and
the statements in Section~\ref{sec:results}. The local geometric arguments use
no height conjecture. The passage to integer points uses \V\ on fixed pairs,
with constants chosen only after the pair and the error have been fixed.
The \proofguide\ links each numbered statement to the checked deductions
and lists the data needed to apply them.
\partline{I \quad THE COUNTING PROBLEM}
\section{Two tests for small fibres}\label{sec:results}
\subsection{Boxes and precision}
Let $[n]=\{1,\ldots,n\}$ with $n\ge1$. Let $I_j$ consist of $H_j\ge1$
consecutive integers, $B=\prod I_j$, $H_J=\prod_{j\in J}H_j$ and $M=H_{[n]}$.
Count ordered integer tuples, even when distinct entries have the same residue.
Write $q\ge2$, $e_q(t)=\exp(2\pi i t/q)$ and
\[
 \cond_q(t)=\frac{q}{(q,t)},\qquad
 v_{p,a}(t)=\min(a,v_p(t)),\qquad v_p(0)=+\infty .
\]
Thus $\cond_q(0)=1$ and the $p$-part of $\cond_q(t)$ is
$p^{a-v_{p,a}(t)}$ for $p^a\parallel q$. A bound $T^{o(1)}$ means
$O_\eta(T^\eta)$ for every fixed $\eta>0$, uniformly in the varying data.
Dimensions, prescribed degrees and fixed comparison constants may enter implied
constants. Empty products and the empty least common multiple are one.

\medskip
\begingroup\setlength{\fboxsep}{8pt}
\noindent\fcolorbox{teal}{mist}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\textbf{Height hypothesis \V.}
Let $Y/\Q$ be smooth, projective and geometrically integral, $D$ a reduced
simple normal crossings divisor and $A$ an ample Cartier divisor. For any
rational $\eta>0$, outside $D$ and a proper closed subset of $Y$, rational
points satisfy
\[
 h_{K_Y+D}(y)\le N_D^{(1)}(y)+\eta h_A(y)+O(1).
\]
Use absolute logarithmic heights. In a fixed proper model away from a fixed
finite set, count $\log p$ once if $y$ reduces into $D$ at $p$. The exceptional
set and constant may depend on the fixed data and $\eta$.
\end{minipage}}\par\endgroup\medskip
We use this fixed-pair form of the bounded-degree truncated inequality
in \cite{OAI,verification}. Section~\ref{sec:height} gives the degree-one
specialization. The Lean arguments take the upstream theorem and geometric
model data explicitly as inputs. No uniform choice over families of pairs
is assumed.

\subsection{A test by polynomial paths}
Fix a finite down-set $\Lambda\subset\Z_{\ge0}^n$ containing all the unit
vectors. Thus $\mu\le\nu\in\Lambda$ coordinatewise implies $\mu\in\Lambda$.
Set
\[
 l=|\Lambda|,\quad D_*=\max_{\nu\in\Lambda}\sum_j\nu_j,\quad
 C_*=1+lD_*,\quad U=\max_{\nu\in\Lambda}H^\nu,\quad H^\nu=\prod_j H_j^{\nu_j}.
\]
At every $p^a\parallel q$ choose a finite system of polynomials over
$\Z/p^a\Z$ supported on $\Lambda$. A site is a common solution in $B$.
It is $K$-admissible if for each $p\mid q$ every tuple of polynomials
$u_j\in\overline{\F}_p[T]$ of degrees at most $K$ through the reduced site
at $T=0$ on which all equations vanish identically modulo $p$ is constant.
This includes inseparable substitutions. Write $N_K$ for the count.

\begin{theorem}[Short boxes]\label{th:path}
Assume \V. For $0<\ep\le1$ take
\[
 K=\ceil{192 n^3 C_*/\ep}.
\]
If $U\le q$, then $N_K\ll_{\Lambda,\ep} M^\ep$. For all boxes,
\begin{equation}\label{eq:tiling}
 N_K\ll_{\Lambda,\ep} M^\ep
 \min_{\substack{1\le L_j\le H_j\\ \max_{\nu\in\Lambda} L^\nu\le q}}
 \prod_j H_j/L_j ,
\end{equation}
where the $L_j$ are real. The implied constants are ineffective.
\end{theorem}
Thus a power-sized set in the short range forces a path at almost every
one of its points, at a prime that may vary with the point. A path alone
does not force many solutions. Over a prime $p>2H$, the lines $x=y$ and
$x+y=2$ both admit paths everywhere, but have respectively $H$ and one
point in $[1,H]^2$.

\begin{corollary}[Separate factors and modular hyperbolas]\label{th:prod}
Assume \V. Fix $d_j\ge1$ and let $P_j$ be monic of degree $d_j$ over
$\Z/q\Z$. For a unit $c$,
\[
 \#\{x\in B:\ \prod_jP_j(x_j)=c\bmod q\}
 \ll_{d,\ep} M^\ep\left(1+\frac{\prod_jH_j^{d_j}}q\right).
\]
In particular for $P_j=X$ this is $\ll_{n,\ep} M^\ep(1+M/q)$
in every fixed dimension.
\end{corollary}
\begin{proof}
Use the rectangle $0\le\nu_j\le d_j$. A product equal to a nonzero
constant in $\overline{\F}_p[T]$ has only unit factors. Composition with a
monic polynomial of positive degree multiplies the degree of any nonconstant
input, so every input is constant. If $U>q$, take $L_j=H_j^{\log q/\log U}$
in \eqref{eq:tiling}. Since $M\le U$, the loss is at most $U/q$.
This also treats unit leading coefficients after division.
\end{proof}
For example four sides $h\le q^{1/4}$ give $O_\ep(h^\ep)$ by starting
with $\ep/4$. For boxes consisting entirely of units and of volume $M\le q$, division by the
largest fibre gives $\gg_{n,\ep}M^{1-\ep}$ distinct products. No smoothness
condition at primes dividing a degree was used. For the short-product
context see \cite{CG,BGKS}.

\subsection{A test by partial leading coefficients}
For multidegree at most $d=(d_1,\ldots,d_n)$ and $G\in(\Z/q\Z)[X_1,\ldots,X_n]$
put
\[
 G_J=\Big[\prod_{j\in J} X_j^{d_j}\Big]G,\qquad
 U_J=\prod_{j\in J}H_j^{d_j}.
\]
The bracket extracts in the named variables only. In particular $G_\varnothing=G$.
Translation commutes with extraction in the remaining variables.
\begin{theorem}[Partial leading coefficients]\label{th:plc}
Assume \V. For fixed $d_j\ge1$ and $C\ge1$, the number of solutions in
$B$ of $G(x)=0\bmod q$ satisfying
\begin{equation}\label{eq:plc}
 \cond_q(G_J(x))\ge U_J/C\qquad(\varnothing\ne J\subseteq[n])
\end{equation}
is $O_{d,C,\ep}(M^\ep)$ for every $\ep>0$.
\end{theorem}
This gives a second proof of Corollary~\ref{th:prod} in short boxes.
Indeed, at a solution of the product equation every partial leading
coefficient is a unit. In contrast, clearing denominators in
$\sum c_j/x_j=t$ gives
\begin{equation}\label{eq:clear}
 G=\sum_j c_j\prod_{h\ne j}X_h-t\prod_hX_h,\qquad
 G_J(x)=-\prod_{h\notin J}x_h\,\sum_{j\in J}c_j/x_j .
\end{equation}
The identity follows by subtracting the full equation. A vanishing subsum can
therefore remove some or all of the precision at one prime.

\subsection{The weighted question}
Take weights $w_j$ on $I_j$ supported on the units modulo $q$, and integers
$c_j$, including zero. With counting measure define
\begin{align}
 z_j(x)&=c_jx^{-1}\bmod q,\quad
 S_j(u)=\sum_{x\in I_j}^{*}w_j(x)e_q(uz_j(x)),\nonumber\\
 \cM&=\frac1q\sum_{u\bmod q}\prod_j|S_j(u)|^2,\quad
 W=\prod_j\norm{w_j}_2^2,\nonumber\\
 m_j&=\cond_q(c_j),\quad
 m_J=\lcm_{j\in J}m_j,\quad Q=m_{[n]} . \label{eq:moment}
\end{align}
The star omits nonunits. The scale we seek is
\begin{equation}\label{eq:sharp}
 \cM\ll_{n,\ep} M^\ep D(m)W,\qquad
 D(m)=\max_{J\subseteq[n]}\frac{H_J}{m_J}
      =\max_{d\mid q}\frac1d\prod_{j:m_j\mid d}H_j .
\end{equation}
For the equality set $d=m_J$ in one direction and take all indices whose
orders divide $d$ in the other. The empty subset supplies one.

\begin{theorem}[Guide to the sharp cases]\label{th:guide}
Under \V, \eqref{eq:sharp} holds in each of the following settings.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $q$ is a prime power, or cube-free, or the incidence graph in
Section~\ref{sec:adelic} is a forest.
\item The same weighted interval with unit frequency is repeated any fixed
number of times at an arbitrary modulus.
\item $n=2$ with arbitrary conductors and lengths.
\item $n=3$ in the conductor triangle of Section~\ref{sec:triangle}, or under
any of the sign or width conditions of Section~\ref{sec:triples}.
\end{enumerate}
\end{theorem}
Theorems~\ref{th:general} and \ref{th:triple} give quantitative substitutes
in general. For $k$ repeats of one interval with unit frequency the
unnormalized statement is
\[
 \sum_{u\bmod q}\left|\sum_{x\in I}^{*}w(x)e_q(u/x)\right|^{2k}
 \ll_{k,\ep}(q+H^k)H^\ep\norm{w}_2^{2k}.
\]
Here and below $u/x$ denotes multiplication by an inverse in the indicated
ring. Fixed $k$ permits replacing $\ep$ by $\ep/k$ before using $M=H^k$.

%% file: sections/curves.tex
\clearpage
\section{Interpolation on a surface}\label{sec:curves}
Here $k$ is algebraically closed of arbitrary characteristic and $C$ is a
smooth integral projective curve. Write $L(B)=H^0(C,\cO_C(B))$ for
rational functions with poles bounded by $B\ge0$. Fix $B_j\ge0$,
$h_j=\deg B_j$ and a contact divisor $F=\sum m_P[P]\ge0$. Write
$Z(f)$ for the zeros of $f$, with infinite orders for $f=0$. Minima and
positive parts of divisors are coefficientwise. All coefficients of the
equations in this section can be rational functions on $C$.

\lead{A common device}
Prescribed orders of vanishing at the points of $F$ are closed conditions
in $\prod L(B_j)$. Indeed each polynomial evaluation belongs to a fixed
finite-dimensional space of functions with bounded poles. Requiring the
Laurent coefficients below a given order to vanish imposes finitely many
polynomial equations, including those at negative exponents. In a moving
family, each coefficient of the series in the family parameter still lies
in that same linear vanishing subspace. This is how the multiplicities of
$F$ survive specialization.

\subsection{A single pole for separate factors}
Let $P_j=X^{d_j}+\sum_{l<d_j}a_{jl}X^l$, $d_j\ge1$, $c\in k(C)^\times$,
$A=\sum_{j,l}(a_{jl})_\infty$. Suppose $x^0_j\in L(B_j)$ and
\begin{equation}\label{eq:moniccontact}
 \ord_P\left(c^{-1}\prod_j P_j(x^0_j)-1\right)\ge m_P\quad(P\in\supp F).
\end{equation}
\begin{lemma}\label{lem:monicsurface}
If $\deg(F-A)^+>\sum_j d_j h_j$, the solution locus of
\eqref{eq:moniccontact} has local dimension at most $n|\supp F|$ at $x^0$.
For an exact product identity over a finite extension of $k(C)$ the
dimension is at most $n$ without an inequality.
\end{lemma}
\begin{proof}
At each $P$ in the support, fix one Laurent coefficient of each
$P_j(x_j)$ at $b_{jP}=\ord_P P_j(x^0_j)$. These coefficients are nonzero,
$\sum_j b_{jP}=\ord_P c$ by positive contact, and
$b_{jP}\ge-d_j B_j(P)-\sum_l(a_{jl})_\infty(P)$.
If the bound fails, the cut by these $n|\supp F|$ equations is infinite
by Krull's height theorem. Take a boundary point $(s_j,X_j)_j$ in the
product of the projective completions of the pole spaces. Both steps are
justified in detail in the next proof. Put $J=\{j:s_j=0\}\ne\varnothing$.

Off $J$ the functions $y_j=X_j/s_j$ have $\ord_P P_j(y_j)\le b_{jP}$
by homogenizing the frozen coefficients in their own blocks. Homogenize
$\prod_j P_j-c$ to degree $d_j$ in each block. After removal of nonzero
scalars its value is the nonzero function
\[
 \prod_{j\in J}X_j^{d_j}\prod_{j\notin J}P_j(y_j).
\]
Its order is at least $m_P+\ord_P c$, by the linear subspace condition.
Thus $(m_P-A(P))^+\le\sum_{j\in J}d_j(\ord_P X_j+B_j(P))$.
Each $\divi X_j+B_j$ on the right is effective of degree $h_j$.
Summation gives the contradiction.

For an exact identity, take any finite-dimensional coordinate spaces
in the extension field. For each $j$ choose a $k$-linear functional
nonzero on $P_j(x_j^0)$ and freeze its value on $P_j(x_j)$. With these
$n$ tests, every finite block still gives a nonzero factor. At infinity
the displayed product must now be zero, which is impossible.
\end{proof}

\subsection{Successive poles for a general polynomial}
For a polynomial $G$ of multidegree at most $d$, suppose
$Z(G(x^0))\ge F$. Set $E_J=F-\min(F,Z(G_J(x^0)))$.
\begin{lemma}[Successive specialization]\label{lem:successive}
If $\deg E_J>\sum_{j\in J}d_jh_j$ for every nonempty $J$, then
$Z(G(x))\ge F$ cuts out a locus of local dimension at most $n^2$ at $x^0$.
\end{lemma}
\begin{proof}
Work in bases of the pole spaces. One round of tests fixes one scalar
linear form per space to its value at $x^0$. For $J\subseteq[n]$ and
$0\le F'\le F$, let $V_b(J,F')$ consist of tuples with $x_J=x_J^0$,
$Z(G_J(x))\ge F'$ and the first $b$ rounds fixed. Choose $n$ rounds
successively. At step $b$ consider all the \emph{finite} sets
$V_{b-1}(J,F')$. There are finitely many pairs $(J,F')$. For each $j$
choose a form distinguishing $x_j^0$ from every different $j$th entry
in their union, by avoiding finitely many proper hyperplanes. Thus if
$V_b(J,F')$ contains a point other than $x^0$, dropping one round makes
the locus infinite. This holds even if $x^0$ does not belong to the locus.

If the dimension bound fails then $V_n(\varnothing,F)$ is infinite.
Indeed in the affine coordinate ring of the original locus a finite cut
makes each point on it minimal over the cutting ideal. A prime containing
that ideal has finite zero set and is maximal by the Nullstellensatz.
Krull's height theorem then bounds the local dimension by the number
of tests, here $n^2$.

For an infinite $V_b(J,F')$ take a point of its closure at infinity in
the product of the projective completions of the pole spaces. Here is
an algebraic construction. Choose a sequence with one scalar coordinate
taking distinct values. In an ultraproduct over a free ultrafilter its
value $t$ is transcendental over $k$, since a nonzero polynomial has
finitely many roots. Dominate $k[t^{-1}]_{(t^{-1})}$ by a valuation ring
of the ultraproduct field \cite{Stacks}. Normalize each block $(1,x_j)$
by an entry of largest multiplicative valuation. Reduce, then specialize
the algebra generated by all reduced entries to $k$ by the
Nullstellensatz. A unit entry equal to one in each block survives,
and the denominator in the block of $t$ becomes zero. Every polynomial
relation valid under independent block rescalings survives both steps.

Write the result as $(s_j,X_j)$, with $X_j\in L(B_j)$, and put
$A=\{j:s_j=0\}$. Then $A\ne\varnothing$, $X_j\ne0$ on $A$ and
$A\cap J=\varnothing$. Set $y_j=X_j/s_j$ off $A$ and restore $x_j^0$
on $A$. All linear tests hold at $y$. Homogenize $G_J$ to degree $d_j$
in each remaining block. After removing nonzero scalar factors its
value is
\[
 \prod_{j\in A}X_j^{d_j}\,G_{J\cup A}(y).
\]
Only top powers in each escaping variable survive. This formula includes
the case of a zero product. The order conditions persist by the linear
subspace argument above, so $y\in V_b(J\cup A,F'')$ for
\[
 F''=\left(F'-\sum_{j\in A}d_j(\divi X_j+B_j)\right)^+,\qquad
 \deg(F'-F'')\le\sum_{j\in A}d_j h_j .
\]
If the original tuple meets the remaining contacts, stop. Otherwise
$y\ne x^0$, so drop one round and repeat. At least one variable disappears
each time and the empty tuple forces termination. The final nonempty
$J_*$ satisfies $\deg E_{J_*}\le\deg(F-F_*)\le\sum_{j\in J_*}d_j h_j$,
a contradiction.
\end{proof}
A finite specialization can move. Replacing it by the original tuple
immediately would discard the retained contacts.

\begin{example}\label{ex:moving}
On $\PP^1$ take $G=X_1X_2-1$, $x^0=(1,1)$, $F=b[0]$,
$B_1=(b+c)[\infty]$, $B_2=0$. All $x_1=1+t^bz(t)$, $x_2=1$
with $\deg z\le c$ retain the contact. For $c=0$ the separate factor
bound is attained. For fixed $c>4$ and $b\to\infty$ the ratio $(b+c)/b$
approaches one with more than four free parameters. A fixed decrease in
the coefficient of the pole budget in Lemma~\ref{lem:successive} fails.
\end{example}

\subsection{A finite test for paths}
For $l=|\Lambda|$ use $l$ universal equations
$G_h(a,X)=\sum_{\nu\in\Lambda}a_{h\nu}X^\nu$.
Write $R=\Z[a,x]$ for the parameter ring. The locus where a nonconstant
common polynomial path of degree at most $K$ passes through $x$ is closed
on geometric points. Here is a construction that gives integral
identities at the same time.

Write $P_j(T)=\sum_{b=1}^K P_{jb}T^b$ and
$C_{hu}=[T^u]G_h(a,x+P(T))$. For each slot $s=(j,b)$ let $I_s$ be
the ideal generated by the $C_{hu}$ and $1-wP_{jb}$ in $R[P,w]$.
Take generators $B_v$ for $\bigcap_s(I_s\cap R)$. Every path kills
these generators. Conversely, a prime $\mathfrak p$ containing this
intersection contains some $I_s\cap R$, since there are finitely many
slots. Localize away from $\mathfrak p$ and choose a prime above the
equations there. Its contraction to $R$ is contained in $\mathfrak p$.

In an algebraic closure of the fraction field of that prime quotient
we have a path. Choose a valuation ring dominating the image of
$R_{\mathfrak p}$ \cite{Stacks}. For each coefficient $P_{jb}$ take a
$b$th root. Divide all these roots by one of largest multiplicative
valuation. This amounts to scaling $T$, makes every coefficient integral
and makes one positive-degree coefficient one. On reduction we obtain a
path over an extension of the residue field at $\mathfrak p$. A closed
point of the algebra generated by the reduced coefficients gives a path
over the algebraic closure of $\kappa(\mathfrak p)$, with the chosen
coefficient still one.

By construction, on each chart we have identities over $\Z$
\[
 B_v=\sum Q_{hu}C_{hu}+Q_0(1-wP_{jb}).
\]
Suppose the entries of $a,x$ have additive valuation $\ge-\beta$ and
some $B_v$ has valuation $\le\beta$, with $\beta\ge0$. For integral $P$
of degree at most $K$ having a unit coefficient, choose its chart,
put $w=P_{jb}^{-1}$ and take $C_K=1+\max\deg Q_{hu}$ over the finite data
(with $1$ sufficient for an empty sum). The triangle inequality gives
\begin{equation}\label{eq:witness}
 \min_{h,u}v(C_{hu})\le C_K\beta .
\end{equation}

\lead{Normalizing a deformation}
Use an auxiliary valuation $v(s)=1$ on a finite extension of $k(s)$ at a
place above zero. Suppose an affine locus of coefficient vectors $(y_j)$
has positive local dimension at zero. In a complete valued extension it
has a point satisfying
\begin{equation}\label{eq:normalize}
 g_j=\max(0,\max_b -v(y_{jb})),\qquad \max_{\nu\in\Lambda}\sum\nolimits_j\nu_jg_j=1.
\end{equation}
To see this, choose a curve through zero after finite extension. Adjoin the
monomials $\prod_{\nu_j>0}y_{jb_j}^{\nu_j}$ for every nonzero $\nu\in\Lambda$
and all choices of indices. This is a closed embedding since unit vectors
occur. Downward closure lets us drop integral blocks, so the largest pole
order with zero included is the maximum in \eqref{eq:normalize}.
Multiply all embedded coordinates by $s$ and take the affine closure over
the local base curve. This integral surface contains the zero section.
A component of the special fibre through the origin has dimension one by
the principal ideal theorem. Some scaled coordinate is nonzero at its
generic point. Take a prime divisor above it on the finite normalization
and rescale its valuation by $v(s)=1$. All the scaled coordinates are
integral and one is a unit. Undo the scaling at the generic point and
complete. This proves the assertion.

\subsection{Recovering a low-degree path from a cluster}
\begin{lemma}[Clustered interpolation]\label{lem:cluster}
Fix rational $0<\rho<1/2$, $0<\delta<1$ and $K\ge\ceil{3/\delta}$.
There exists $N$, depending only on these data and the universal test,
with the following property. Suppose $x^0\in\prod L(B_j)$ satisfies
$\ord_P G_h(a,x^0)\ge m_P$ for every $h$ on $\supp F$. Let $A\ge0$,
$\beta_P=A(P)$, $E=(F-NA)^+$. At the points with $m_P>N\beta_P$ suppose
\[
 B_j(P)\le\beta_P,\qquad \ord_P a_{h\nu}\ge-\beta_P,\qquad
 \min_v\ord_P B_v(a,x^0)\le\beta_P .
\]
If $\max_{\nu\in\Lambda}\sum_j\nu_jh_j<(1-\rho)\deg E$,
the local dimension at $x^0$ of the contact locus is at most
$n\delta\deg F+n|\supp F|$.
\end{lemma}
\begin{proof}
Set $R=1+\rho/4$, $\eta=3\rho/(4D_*)$, and take $N\ge2$ with
\begin{equation}\label{eq:chooseN}
 (C_K+D_*+1)R/N<\min(\rho/4,\eta/K).
\end{equation}
At each point of $\supp E$ use a rational uniformizer $t_P$ and fix every
coordinate equal to its original value at
\[
 t_P=c_b s^{\lambda_P},\qquad
 \lambda_P=R/m_P,\qquad 1\le b\le\ceil{\delta m_P},
\]
with distinct nonzero $c_b\in k$ for each $P$. The basis evaluations lie in a finite extension of $k(s)$,
since $k(C)/k(t_P)$ is finite and the exponents have a common denominator.
Use the Laurent valuation in a root of $s$. The linear conditions cost
at most $n\sum_{P\in\supp E}\ceil{\delta m_P}\le n\delta\deg F+n|\supp F|$.
If the dimension exceeds this, \eqref{eq:normalize} applies to $y_j=x_j-x^0_j$.
Every Laurent coefficient of $y_j$ has valuation $\ge-g_j$. By the support
condition every Laurent coefficient of $G_h(a,x)$ has valuation $\ge-1$.

\lead{Find a point of growth}
For a maximizing $\nu$ in \eqref{eq:normalize} we have
$\sum_j\nu_j(g_j-Rh_j/\deg E)>1-R(1-\rho)\ge3\rho/4$.
Thus $g_j-Rh_j/\deg E>\eta$ for some $j$. Multiply $y_j$ by a scalar of
valuation $g_j$ and reduce to a nonzero $X_j\in L(B_j)$ over the residue
extension. Since $\sum_{P\in\supp E}m_P\ge\deg E$, the effective divisor
$\divi X_j+B_j$ gives a point there with
$\ord_P X_j+B_j(P)\le m_P h_j/\deg E$.
Write $m,\lambda,\beta$ for the local data. Substitute $t_P=s^\lambda\tau$.
Let $v_G$ be the least coefficient valuation in $\tau$. There are finitely
many negative exponents and the tail valuations tend to infinity. Reading
the term at $\ord_P X_j$, and using the original orders for the equations,
gives simultaneously
\[
 v_G(y_j)\le-g_j+\lambda\ord_P X_j<-\eta,\qquad
 v_G(G_h(a,x))\ge-1+\lambda m=\rho/4 .
\]

\lead{Change scale again}
Put $-g=\min_j v_G(y_j)$, attained at $j'$. Multiply this displacement by
a scalar of valuation $g$ and by $\tau^{B_{j'}(P)}$. The reduction is a
nonzero polynomial of degree at most
$(g_{j'}-g)/\lambda+B_{j'}(P)\le 2m$. All the $c_b$ are roots.
Some $c=c_b$ has multiplicity $b'\le2/\delta\le K$.
Expand each displacement in $\tau-c$ with coefficients $u_{jh}$. The
constant terms vanish, all valuations are at least $-g$ and
$v(u_{j'b'})=-g$. Indeed $\tau$ is a unit at $c$, binomial coefficients
are integral and the positive tail converges coefficientwise.

Normalize the first $K$ positive coefficients by the root construction
of Section~2.3. Thus $\tau=c+\pi T$ with $\Delta=v(\pi)$ makes those
coefficients integral and one a unit. Since $v(u_{j'b'})=-g$, we have
$\Delta\ge g/b'\ge g/K>\eta/K$. All terms with $h>K$ have valuation
at least $h\Delta-g\ge g/K$. Truncate at $K$ to obtain $P(T)$.
For the same binomial and convergence reasons the
rescaled equations still have coefficient orders $\ge\rho/4$.

\lead{Freeze the coefficients}
Evaluate $a,x^0$ at $t_P=cs^\lambda$ to obtain $a^*,x^*$. Their entries have
valuation at least $-\beta'$ for $\beta'=\lambda\beta<R/N$. The change from
them in the second substitution has valuation at least $g/K-\beta'$.
Telescoping the products of at most $D_*+1$ factors gives
\[
 \min_{h,u}v(C_{hu}(a^*,x^*,P))\ge
 \min\{\rho/4,g/K-(D_*+1)\beta'\}.
\]
At $cs^\lambda$ the chosen witness has valuation $\lambda\ord_P B_v\le\beta'$,
so \eqref{eq:witness} contradicts \eqref{eq:chooseN}. A single evaluation
could leave multiplicity of order $m$.
\end{proof}

\begin{lemma}[Identities]\label{lem:exact}
For $K\ge1$ and equations over $k(C)$ vanishing identically at $x^0$, suppose
there is no nonconstant degree-$\le K$ polynomial path through the
specialized point on a nonempty open of $C$. The local dimension of the
identity locus is at most $n(\floor{(\sum_j h_j)/K}+1)$.
\end{lemma}
\begin{proof}
Fix all coordinates at $m$ distinct good points off the poles, with
$m(K+1)>\max_j h_j$. The stated choice suffices. If the cut is infinite, record for $x-x^0$
its basis coordinates with weight $K$ and its Taylor coefficients of
orders $1\le l\le K$ at all marks with weight $l$. For every entry of weight
$w$ take a $w$th root. Specializing this block at infinity as in
Lemma~\ref{lem:successive} and raising back gives a nonzero limiting table
of entries scaled by $s^w$, with $s=0$ on the boundary.

Some Taylor entry survives. Otherwise the limiting sections vanish to
order at least $K+1$ at every mark by linearity, multiplying each scaled
$l$th coefficient by $s^{K-l}$. The degree bound forces them to be zero.
At a surviving point substitute $t=sT$ in the local parameter. Terms of
order $l>K$ in the displacement vanish since they use the scaled basis
vector times $s^{l-K}$. Each coefficient of each identity is a polynomial
relation, so survives specialization. The parameters and $x^0$ specialize
to constants, giving the forbidden path.
\end{proof}

%% file: sections/finite.tex
\clearpage
\subsection{A finite proof of clustered interpolation}\label{sec:finitecluster}
We give the version of Lemma~\ref{lem:cluster} used in Lean. Its extra
conditions are evaluations of polynomials chosen before the deformation.
Consequently they can be imposed simultaneously on an affine family
mapping to several sites. We use $R,\eta,N$ from \eqref{eq:chooseN}.

\lead{Which coefficients suffice}
At a mark $P$ abbreviate $m=m_P$, $\beta=A(P)$ and write $T$ for a local
parameter. Increase $\beta$ at discarded marks if needed to bound all
poles there. This leaves $E$ unchanged. For each basis function in
$L(B_j)$, and for each coefficient $a_{h\nu}$, multiply by $T^\beta$
and take a polynomial representative modulo $T^H$. Successively take the
residue, subtract it and divide by $T$. This constructs the representative
over $k$ and respects sums and products modulo $T^H$. Write $X_j^0$ and
$Y_j$ for the resulting polynomials of the initial section and of the
displacement, formed by linear combination in the basis. Write $A_{h\nu}$
for the coefficient representatives. Explicitly, if $b_{ja}$ are the
basis functions, $p_{ja}(T)$ represent $T^\beta b_{ja}$ and $y_{ja}$ are
the scalar displacements, then
\[
 Y_j(T)=\sum_a y_{ja}p_{ja}(T),\qquad
 T^\beta(x_j-x_j^0)\equiv Y_j(T)\pmod {T^H}.
\]
The representatives can be chosen separately at each mark. The scalar
displacements are shared by all marks of a site.

At a retained mark choose a witness $B_v$ of order at most $\beta$ and
homogenize it to any sufficient degree $w$ with one extra variable.
At each mark choose $H$ with
\[
 H\ge m+(D_*+1)\beta,\qquad
 H>\beta+\max_j h_j,\qquad H>(w+1)\beta
\]
where the last condition is only needed at retained marks. The cleared row
\[
 \sum_{\nu\in\Lambda} A_{h\nu}
   \prod_j(X_j^0+Y_j)^{\nu_j}\,T^{(D_*-|\nu|)\beta}
\]
has zero coefficients below $m+(D_*+1)\beta$. These are polynomial
relations on the contact locus and persist over field extensions.
The homogenized witness at $(T^\beta,A,X^0)$ has a nonzero coefficient
at or below $(w+1)\beta$ because it agrees with $T^{w\beta}B_v(a,x^0)$
modulo $T^H$.

\lead{One parameter for all sites}
Choose $d>0$ with $e_P=dR/m_P$ integral at every mark of every site.
Put $s=u^d$. Impose
\[
 Y_j(c_b u^{e_P})=0,\qquad 1\le b\le\ceil{3m_P/K},
\]
with distinct $c_b\in k^\times$ for each mark. In particular
\[
 n\sum_{P\in\supp F}\ceil{3m_P/K}\le n(3/K)\deg F+n|\supp F|
 \le n\delta\deg F+n|\supp F|.
\]
Let $M$ be the initial
point ideal in the affine coordinate ring. Its extension $M[u]$ has
the same height. If this height exceeds the count, including any fixed
equations of the family, Krull's height theorem gives a prime strictly
below $M[u]$ containing all the equations. Its contraction is strictly
below $M$, since otherwise it would contain $M[u]$. Assuming finite
fibres over the initial tuple, at least one scalar displacement is
nonzero in this prime quotient. For a single site this is automatic.

\lead{The scaled closure}
In this domain take the subalgebra generated by $u$ and by $s$ times
the monomials of \eqref{eq:normalize} at each site. Include the choice
of one as a scalar in any block. Subtract the initial values of the
monomials before scaling. Restriction to the initial section maps this
algebra onto $k[u]$. Its kernel is nonzero by the coordinate axes.
Writing $U$ for the subalgebra, we have a chain of prime ideals
\[
 (0)\ \subsetneq\ \ker(U\to k[u])\
       \subsetneq\ \ker(U\to k[u]\to k),
\]
where the last map sets $u=0$. The parameter belongs only to the final
ideal. This is the step that lets one consider all sites at once.
\clearpage
\lead{A valuation with the required scale}
The principal ideal theorem gives a prime below the origin containing
$u$ but missing a scaled coordinate. Dominate its local ring by a
valuation ring in an algebraic closure of the ambient fraction field
\cite{Stacks}. In additive notation $v(s)>0$. The scaled coordinates
are integral and one is a unit. Restoring the initial values adds only
terms of positive order.

For a valuation of arbitrary rank use the following cut for $r\in\R$.
\[
 v_0(z)\ge r\quad\Longleftrightarrow\quad
 v(z)\ge qv(s)\quad\text{for all }q\in\Q,\ q<r .
\]
Use roots in the algebraic
closure to interpret rational powers. Addition preserves a common lower
bound and multiplication adds bounds. For a nonzero element with a finite
threshold $r$ the inverse has threshold $-r$, by rational approximation
from both sides. The elements of order at least zero form a valuation ring
containing the first one, and $v_0(s)=1$. The scaled unit remains a unit.
Taking a largest pole in each finite block with one adjoined now gives
$\sum_j\nu_jg_j\le1$ everywhere, with equality at some site and exponent.
Work at this site.

\lead{A coefficient in the original pole space}
As in Section~2.4 choose $j$ with $g_j>\eta+Rh_j/\deg E$.
Divide its displacement vector by an entry of order $-g_j$, then reduce.
The resulting vector has an entry equal to one. Pass to a closed point
of the $k$-algebra generated by these residue entries. All polynomial
relations persist, so an entry of one remains one. The descended section
$X_j$ is nonzero by independence. Hence
\[
 d_P=\ord_P X_j+B_j(P)\ge0,\qquad
 \sum_{P\in\supp F}d_P\le\deg(\divi X_j+B_j)=h_j.
\]
Since the $m_P$ on retained marks sum to at least $\deg E$,
we may choose such a $P$ with $d_P\deg E\le m_Ph_j$.
Some coefficient of the descended cleared section at index
$l\le\beta+d_P$ is nonzero. The same coefficient was nonzero before
descent, hence $[T^l]Y_j$ has order exactly $-g_j$.

\lead{A polynomial of controlled degree}
Write $t=u^{e_P}$, so $v_0(t)=\lambda=R/m$. For each displacement use
the numerator $U_i(\tau)=t^{-\beta}Y_i(t\tau)$. Let $-g$ be the least
order of a coefficient of any $U_i$. Then
\[
 -g\le -g_j+\lambda(l-\beta)\le -g_j+\lambda d_P<-\eta .
\]
For $l>2m$ each coefficient has order at least
$-1+(l-\beta)\lambda>0$. Divide an attaining numerator by an attaining
coefficient and reduce. This gives a nonzero polynomial of degree at
most $2m$, vanishing at the chosen centers. At some $c$ its multiplicity
is at most $K$. Indeed, if every multiplicity exceeded $K$, their sum would exceed
$K\ceil{3m/K}\ge3m$. Taylor translation commutes with reduction. Since
$\tau^\beta$ is an integral unit at $c$, a coefficient of
$\tau^{-\beta}U_i$ of index between $1$ and $K$ attains $-g$ there.
Indeed, otherwise multiplication back by $\tau^\beta$ would make all
the numerator coefficients through that index have larger order.

\lead{The two bounds at the center}
Every coefficient of the cleared row has order at least $-1$ by the
monomial bound. Substituting $T=t\tau$ and removing the common denominator
gives order at least $-1+\lambda m=\rho/4$. At $\tau=c$ the first nonzero
term of the cleared witness is the unique term of least order, so the
uncleared witness has order at most $\lambda\beta$. All inverse powers
of $\tau$ here are expanded in $\tau-c$ over the valuation ring.

Set $\beta'=\lambda\beta$. Normalize the first $K$ Taylor coefficients as
in Section~2.4, rescaling by a parameter of order at least $g/K$.
The terms beyond $K$ then have order at least $g/K$. Freezing the
coefficients and the initial section at the center costs at most
$(D_*+1)\beta'$ in the product estimate. The integral witness bound gives
\[
  \min\{\rho/4,\ g/K-(D_*+1)\beta'\}\le C_K\beta'.
\]
But $g>\eta$ and $\beta'<R/N$, contrary to \eqref{eq:chooseN}. This
completes the proof, using only finitely many local coefficients of the
original functions.

%% file: sections/comparison.tex
\clearpage
\section{One comparison for all sites}\label{sec:comparison}
Let $Y$ be smooth, projective and integral over $\C$. Use morphisms to
$\PP^1$ with affine coordinates $z_1,\ldots,z_b$ and $x_{ij}$,
$i\in[r]$, $j\in[n]$, jointly giving an isomorphism onto their image
on a dense open. No coordinate is identically infinite. Write
\[
 B=\sum_l(z_l)_\infty,\quad H_{ij}=(x_{ij})_\infty,\quad
 D=\left(\sum_{i,j}H_{ij}\right)_{\rm red},\qquad L_0=K_Y+D+2B .
\]
Assume $D$ has simple normal crossings. The $z_l$ are parameters shared
by all sites. The same parameter may enter every equation. In the
congruence cases include the coefficients among the $z_l$ and resolve
each indicated evaluation as a map to $\PP^1$, neither identically zero
nor identically infinite.

\subsection{The divisors to compare}
For effective divisors $Z_\alpha$ write
$\mathfrak m(Z_\alpha)$ for the divisor $F$ with
$\cO(-F)=\sum_\alpha\cO(-Z_\alpha)$, after principalizing the sum.
The notation refers to an ideal, so on any test curve meeting the
relevant open the pullback is the minimum of the pullbacks. Merely
discarding common components on $Y$ would miss intersections on curves.

\lead{Partial leading coefficients}
Use the zero divisors $Z_{iJ}$ of $G_J(x_i)$, including the empty subset,
and put
\[
 F=\mathfrak m(Z_{i\varnothing}:i\in[r]),\quad
 E_{iJ}=F-\mathfrak m(F,Z_{iJ}),\quad
 W_{iJ}=\sum_{j\in J}d_jH_{ij}.
\]
The comparison list consists of
\begin{equation}\label{eq:lPLC}
 L_0+F,\qquad W_{iJ}-E_{iJ}\quad(i\in[r],\ \varnothing\ne J\subseteq[n]).
\end{equation}

\lead{Polynomial paths}
Use $Z_{ih}$ for the zero divisor of $G_h(a,x_i)$. Put
$S=\sum H_{ij}+\sum_{h,\nu}(a_{h\nu})_\infty$ and $b_*=\max_v\deg B_v$
for the witnesses in Section~\ref{sec:curves}. Principalize their base ideal
at site $i$ as $\cO(-J_i)$, with local generators
$B_v(a,x_i)$ times the $b_*$th power of a local equation of $S$.
Put
\[
 F=\mathfrak m(Z_{ih}:i,h),\quad A=S+\sum_i J_i,\quad
 E=F-\mathfrak m(F,NA),\quad W_{i\nu}=\sum_j\nu_j H_{ij}.
\]
Here $N$ comes from Lemma~\ref{lem:cluster}. On a curve $f$, the minimum
order of the witnesses equals the coefficient of $f^*(J_i-b_*S)$ and is
bounded above by that of $f^*A$. Also $f^*E=(f^*F-Nf^*A)^+$. The list is
\begin{equation}\label{eq:lpath}
 L_0+(1+rn\delta)F,\qquad W_{i\nu}-(1-\rho)E\quad(i\in[r],\ \nu\in\Lambda).
\end{equation}

\lead{Exact equations}
Assume $Q_h(z,x_i)=0$ identically on a dense chart where the coefficients
are regular in $z$ and there are no nonconstant degree-$\le K$ paths
through the specified points after geometric specialization. The list is
the single class
\begin{equation}\label{eq:lexact}
 L_0+(n/K)\sum_{i,j} H_{ij}.
\end{equation}

\begin{theorem}[Simultaneous comparison]\label{th:sim}
In each case the convex hull of the indicated list meets the closed cone
generated by effective divisor classes in the real numerical divisor space
of $Y$.
\end{theorem}
\begin{proof}
Fix a dense recovery chart avoiding the divisors. For the normalization
$h:C\to Y$ of any irreducible curve meeting it we show that the listed
classes cannot all have negative degree on $C$.

\lead{Reduction and Frobenius}
If the degrees are negative, spread the data and $h$ over a finitely
generated subring of $\C$. After localization, smooth projectivity,
geometric integrality, the normal crossings condition and the required
noncontainments persist. The inverse formulas, ideal generators and
expressions for the $H_{ij}$ in the components of $D$ persist by finite
presentation. In the exact case the closed path locus of the previous
section still misses the chart after shrinking, by constructibility.
Degrees on the smooth curve stay fixed by constancy of Euler characteristics
in flat projective families. Use the determinant of relative differentials
for the canonical class \cite{Stacks}. Specialize at a closed point with
finite residue field and extend scalars to its algebraic closure. We use
the smooth source curve even if its map ceases to be birational.

Precompose with the base change of a power of the finite-field Frobenius,
giving $h_e$ with $e$ a growing power of the field size. Degrees multiply
by $e$, the genus $g$ stays fixed and the cardinality of each pulled-back
support is unchanged. The deformation estimate for $\Hom(C,Y)$ at $h_e$
is at least
\[
 \chi(C,h_e^*T_Y)=-eK_Y\cdot C+(\dim Y)(1-g).
\]
This is the tangent and obstruction estimate using $H^0$ and $H^1$,
followed by Riemann--Roch \cite{Debarre}.

\lead{Conditions paid once}
Keep one point mapping to the recovery chart. Fix each $z_l\circ h_e$
of degree $d_l=e(z_l)_\infty\cdot C$ by its values at $2d_l+1$ distinct
regular points. These evaluations are regular near $h_e$. The difference
has pole degree at most $2d_l$, so agreement there forces equality.
For each component $D_\lambda$ require the moving map to send the finite
subscheme $h_e^*D_\lambda$ into $D_\lambda$. This costs at most its length
in equations. Degree is locally constant, so the pole divisors are now
fixed. In either congruence setting impose the same condition on $F$, once
for the entire tuple. Since $F$ is below all original zero divisors, every
moving site satisfies the contact condition along $h_e^*F$. No residual
divisor is held fixed. The remaining dimension is at least
\[
 -e(L_0+F)\cdot C+(\dim Y)(1-g)-b ,
\]
with $F$ omitted for identities.

Take a reduced irreducible component through the map realizing this lower
bound. The site functions define a local morphism to $\prod L(h_e^*H_{ij})$.
Indeed, evaluations at sufficiently many points off the poles are injective
on each space, so a linear left inverse recovers the coefficients regularly.
The fibres have dimension zero. Agreement of all coordinates determines
the map on a dense open and then everywhere by separatedness.

\lead{Contradiction on the curve}
In \eqref{eq:lPLC} strict negativity of the other classes gives exactly
Lemma~\ref{lem:successive} at each site. Pull its $n^2$ tests per site
back to an affine Hom chart, lifting regular functions on the reduced
constrained locus to polynomials. Finite fibres give a finite joint cut.
Krull's height theorem thus allows at most $rn^2$ remaining dimensions. In
\eqref{eq:lpath} use the pullback of $A$ at the original map and
Lemma~\ref{lem:cluster}. The upper bound is
$rn\delta eF\cdot C+rn|\supp h_e^*F|$.
In \eqref{eq:lexact} Lemma~\ref{lem:exact} gives
$(ne/K)\sum H_{ij}\cdot C+rn$.
In every case divide by $e$ and let $e$ grow. The first class must have
nonnegative degree.

\lead{From one curve to a divisor}
In dimension zero the assertion is immediate and in dimension one use
degree. Otherwise strict separation of a disjoint compact convex hull
and the pseudo-effective cone gives a linear functional nonnegative on
the cone and strictly negative on the whole list. By cone duality
\cite[Theorem 2.2]{BDPP} it is movable. By the density theorem of Lehmann and Xiao
\cite[Corollary 3.15]{LX} rays of individual irreducible covering curves
approximate it. Strictness puts all the inequalities on one ray. A general
member meets the fixed chart, contradicting the curve argument. A sum of
curves would not suffice for this last inference.
\end{proof}

\lead{An alternative finite curve test}
The Lean files also give a direct argument from the volume properties
in \cite{Laz,LazII,BFJ}. Here is the reason a single curve suffices.
Let $K$ be the disjoint compact hull in dimension $d>0$, fix an ample
class $A$ and let $\tau$ be the infimum of $t\ge0$ for which $K+tA$
contains a big class. Strict separation gives $\tau>0$. Choose such a
$t$ just above $\tau$, with $0<h\le t/(2d)$ and $t-h<\tau$.
Maximize volume on $K+tA$ at $G$ and put $v=\vol(G)>0$. On a modification
$\pi$ choose a rational ample Fujita approximant $M$ with $\pi^*G-M$
pseudo-effective and $m=M^d$ arbitrarily close to $v$ from below.
For real $G$, first subtract a small ample class to make the remainder
rational, using continuity of volume. Apply Fujita approximation there
and, if necessary, decrease the approximant slightly toward a rational
ample class on the modification, keeping the small ample margin on
the base. Write $c(X)=M^{d-1}\cdot\pi^*X$. By the algebraic Morse inequality,
$0=\vol(G-hA)\ge m-dh\,c(A)$. If $c(Z)\ge0$ for any listed class $Z$,
then $X=Z+tA$ satisfies $c(X)\ge 2m$.

For clarity, choose $H$ ample with $H-G,H+X$ nef. Apply the same inequality
to the difference of the nef classes $(1-s)M+s\pi^*(H+X)$ and $s\pi^*H$.
For $0<s<1$ this gives
\[
 \vol((1-s)G+sX)\ \ge\ m+ds\bigl(c(X)-m\bigr)-O(s^2).
\]
The error is uniform in the approximation. Indeed $M$ and $\pi^*(H+X)$
are dominated in pseudo-effective order by the pullback of a fixed
sufficiently large ample class, so all the mixed products are bounded
by its top power. There are only finitely many $Z$. Fix $s$ small and
then take $m$ sufficiently close to $v$. The right side exceeds $v$,
contrary to maximality. Thus $c$ is strictly negative on the list.
General complete intersections of divisible multiples of $M$ give
individual covering curves in this ray by Bertini. The preceding
duality argument is the one used for the main applications.

\lead{Symmetry}
If permutations of the sites act birationally and preserve the shared
parameters, one may replace each family of site classes by its average
over $i$. Resolve the graph of all permutations, including the identity,
with projections $p_\sigma:Z\to Y$. Use the common reduced inverse image
$D_Z$ of the poles, made normal crossings. The generating ideals show
that $F$ pulls back independently of $\sigma$ and the other divisors are
fixed or permuted as indicated. In each pulled-back combination replace
$p_\sigma^*(K_Y+D)$ by $K_Z+D_Z$, adding an effective class by
Lemma~\ref{lem:log}. Average and push down by the identity projection.
Both operations preserve pseudo-effectivity by continuity, preservation of
effective classes and the projection formula. In fact the $r$ cyclic shifts
suffice, since the images of one site under them run through all sites
once. The first coefficient may be zero. We will make every height negative.

%% file: sections/heights.tex
\nextsection
\section{Heights and integral models}\label{sec:height}
We now work over $\Q$. We explain how to obtain \V\ from the
bounded-degree theorem in \cite{OAI}. In that statement the field of
definition is an intermediate field of an algebraic closure. Extend the
rational section to a geometric point. It descends to the bottom field,
which is necessarily minimal. The underlying point is unchanged, the
degree is one and the logarithmic root discriminant is zero. A prime ideal
in this field has prime norm $p$ and equals $(p)$, since $(p)$ is contained
in the ideal and has the same index. Thus different primes have different
norms.

\lead{Why the count is a finite sum}
In the proper counting model over a ring of $S$-integers, intersect the
closure of the rational point with the closure of the boundary. Its image
on the base is closed by properness. It misses the generic point, since the
rational point is closed in the generic fibre and lies off the boundary.
A nonzero defining equation for this image has a nonzero integral
numerator $N$ after clearing denominators. Every reduction counted by
the upstream definition specializes from the given point and lies in this
intersection. The image of $N$ in the local valuation ring therefore lies
in the maximal ideal, so its prime norm divides $|N|$. This proves
finiteness for each point, with no uniformity in $N$ required.

Consequently the normalized count is exactly the sum of $\log p$ over
the good primes of contact. Omitting any further fixed set $T$ of primes
costs at most $\sum_{p\in T}\log p$. Apply the theorem with degree bound
one, the given normal crossings divisor and an ample, hence big, error
bundle. If the two heights are replaced by representatives differing by
at most $b_K,b_A$, enlarge the constant by $b_K+\eta b_A$. This proves
the displayed form in Section~\ref{sec:results}. Lean checks this deduction
from the upstream statement, including finiteness and equality of counts.
The choice of a model and Weil heights for each particular resolution
is discussed in Section~\ref{sec:checks}.

\subsection{Height conventions}
Normalize $|p|_p=p^{-1}$ and take the usual real absolute value. Then
$h([x])=\sum_v\log\max_i|x_i|_v$, the logarithm of the largest absolute
coordinate of a primitive integral vector. Sum the heights on products.
For a line bundle $L$ take a projective model and extend the bundle off
finitely many primes by spreading its transition functions. At good primes
integral local frames have norm one. At the remaining places take continuous
metrics, for instance by expressing $L$ as a difference of very ample bundles
with the projective maximum metrics. For a nonzero rational frame $e$ in the
fibre at $y$ put $h_L(y)=-\sum_v\log\norm{e}_v$.

A frame is integral and generating almost everywhere. A change by
$a/b\in\Q^\times$ adds $\sum_p v_p(a/b)\log p-\log|a/b|=0$ by prime
factorization. Two metrizations agree almost everywhere by spreading. At the others the ratios of metrics on the compact sets of
local points are bounded above and away from zero. Thus addition of
divisors and pullback of bundles give addition and composition of heights
up to $O(1)$. Use multiples to clear denominators. For an effective Cartier
divisor $G$ take the canonical section $s_G$ and
$\lambda_{G,v}=-\log\norm{s_G}_v$. Off the support these local heights
are bounded below, with lower bound zero at good finite places. There
they equal the order of the pulled-back ideal times $\log p$.
Consequently an effective remainder in a divisor comparison gives a
height inequality off a fixed proper closed subset. For background on
these conventions see \cite{Matsuzawa,Silverman}.

A fixed ample height controls any fixed divisor height in absolute value,
up to a constant and a multiplier, by adding and subtracting the divisor
from large ample multiples. For a fixed rational map the output ample
height on a dense open is bounded by a constant times one plus the sum
of the input projective heights. Represent the map by multihomogeneous
polynomials and evaluate on primitive coordinates to obtain this assertion.

\begin{lemma}[Integral coordinates]\label{lem:integral}
For morphisms $x_j:Y\to\PP^1$ and $D$ the reduced union of their poles,
$N_D^{(1)}(y)=O(1)$ on points with every $x_j(y)\in\Z$.
\end{lemma}
\begin{proof}
Spread the maps, model and boundary over a fixed localization of $\Z$.
Away from the excluded primes the support lies over the infinities, while
an integer reduces to an affine point. Each excluded prime costs at most
its logarithm. Changing fixed models changes only this bounded cost.
\end{proof}

\begin{lemma}[Contact at all prime powers]\label{lem:local}
Let $\phi:Y\to(\PP^1)^a$ be a morphism from a smooth projective variety,
$U\subset\A^a_\Z$ open, and let $g_h$ be fixed integral polynomials.
Suppose $\cO(-G)$ on $\phi^{-1}(U_\Q)$ is generated by the $g_h\circ\phi$.
For $y\notin G$ with $z=\phi(y)$ integral at $p$ and reducing into $U$,
\[
 \left|\lambda_{G,p}(y)-\min_h v_p(g_h(z))\log p\right|\le c_p ,
 \qquad c_p=0\ \text{for almost all }p .
\]
The errors are uniform in the orders. If $G$ is effective and these
conditions hold with $g_h(z)\in q\Z_p$ at all primes dividing $q$,
then $h_G(y)\ge\log q-O(1)$.
\end{lemma}
\begin{proof}
At good primes spread the generator equalities by clearing denominators
on a finite affine cover. Properness extends the section. Its affine
coordinates lie in $U$ since the closed point does. Pull back the ideal.
At an excluded prime the full inverse image of the allowed integral residue
classes in $Y(\Q_p)$ is compact, including points of $G$. It lies in the
generic open by the same closed-point argument. In a frame with $s_G=ae$,
the functions $(g_h\circ\phi)/a$ are regular with no common zero. Thus
$\max_h|g_h\circ\phi|_p/\norm{s_G}_p$ extends across $G$ as a continuous
strictly positive function. Its logarithm is bounded on that compact set.
Sum and use the other local lower bounds.
\end{proof}

\subsection{Choice of a smooth model}
We use characteristic-zero resolution and principalization
\cite[Theorems 26 and 27]{Kollar}. Take projective graph closures to retain
the specified morphisms. Resolve preserving the designated smooth open.
Principalize nonzero ideals, with unchanged unit locus, and make the
reduced pole divisor simple normal crossings, meaning that locally it is
a product of distinct parameters. An ideal specified on an open can first
be blown up along its scheme-theoretic closure. Invertibility over the
open persists on dominating models.

\begin{lemma}[Logarithmic discrepancy]\label{lem:log}
For a projective birational morphism $\pi:Y'\to Y$ of smooth varieties,
with $D,D'=(\pi^{-1}D)_{\rm red}$ simple normal crossings,
$K_{Y'}+D'\ge\pi^*(K_Y+D)$ for compatible canonical divisors.
If over a smooth open disjoint from $D$ the map blows up a smooth centre
of codimension $a\ge2$, one may add $(a-1)J$ on the right, where $J$
is the closure of the exceptional divisor there.
\end{lemma}
\begin{proof}
At a prime divisor upstairs, a pulled-back logarithmic factor is
$d(t^mu)/(t^mu)=m\,dt/t+du/u$ for a unit $u$. A top wedge has at most
one $dt/t$ and a pole only above the boundary. Explicitly, for the regular
matrix $R$ and the row $v$ of $dt$ the determinant is
$\det R+t^{-1}\sum_i m_i\det R_{i\gets v}$, where ordinary rows have
$m_i=0$. Terms with two replacements have equal rows. In the blowup chart
$x_j=x_1u_j$ for $2\le j\le a$ the top wedge gains $x_1^{a-1}$.
The centre ideal pulls back there to $\cO(-J)$.
\end{proof}

%% file: sections/sites.tex
\nextsection
\section{Selecting one integral tuple}\label{sec:sites}
We prove Theorems~\ref{th:path} and \ref{th:plc} together. Translate to
$1\le x_j\le H_j$. Downward closure preserves the support, and translation
carries a polynomial path to a path of the same degree. In the partial
coefficient case specialize and translate the unextracted variables.

\subsection{Strict ranges and a small modulus}
For the path test take
\begin{equation}\label{eq:parameters}
 \alpha=\ep/2,\quad\gamma=\ep/4,\quad\sigma=\alpha/(2n^2),\quad
 \delta=3/K\le \sigma/(16nC_*),\quad 0<\rho<\gamma
\end{equation}
with $\rho$ rational, and use $U\le q^{1-\gamma}$. Take $N$ as in
Lemma~\ref{lem:cluster}. For the partial coefficient test take any fixed
$0<\alpha\le1$, $\gamma>0$, the same $\sigma$ and require
\begin{equation}\label{eq:strictPLC}
 \cond_q(G_J(x))\ge M^\gamma U_J \quad(J\ne\varnothing).
\end{equation}
Suppose there are at least $M^\alpha$ sites in the respective strict
range along a sequence with $M\to\infty$. We pass to subsequences freely.

\begin{lemma}[Changing the equation]\label{lem:modulus}
In \eqref{eq:strictPLC} one may replace $G,q$ preserving all selected sites
and their inequalities, with $\log q\le C_q\log M$ for $C_q$ depending
only on $d,\gamma$.
\end{lemma}
\begin{proof}
Let $u$ be an integral coefficient column divided by $q$. Write $A$ for
the matrix evaluating all allowed monomials at the sites and $\mathcal B$
for the rows evaluating all their nonempty partial coefficients. Then
$Au$ is integral and the conductors are the reduced denominators of $Bu$,
$B\in\mathcal B$. Choose a maximal nonsingular minor of $A$ of determinant
$\Delta$. Solve $Aw=Au$ on its pivot rows using only its pivot columns.
This works on all rows and $\Delta w$ is integral. Also $Bw=Bu$ for $B$
in the rational row span.

Take a prime $r_0$ above $2^n M$, all $M^\gamma U_J$ and the absolute
values of all minors of the stacked matrices. Fixed column count and the
entry bounds allow $r_0=M^{O_{d,\gamma}(1)}$ by Bertrand's postulate.
Every row outside the rational span cuts out a proper hyperplane on
$\ker(A\bmod r_0)$. Fewer than $r_0$ such hyperplanes cannot cover the
kernel. Lift a vector avoiding all of them to $v$. Then
$A(w+v/r_0)$ is integral. In the span the denominators are unchanged,
since $Bv=0\bmod r_0$. Outside the span they contain $r_0$ because
$r_0\nmid\Delta$. Use modulus $|\Delta|r_0$ and multiply $w+v/r_0$ by
it. Only the chosen sites need be preserved.
\end{proof}

\subsection{A family of supports of bounded degree}
Put $\alpha_j=j\alpha/n$. Minimize $d_0\in[1,n]$ so that, on a subsequence,
irreducible affine varieties $V_s$ over $\overline{\Q}$ of dimension
$d_0$ and uniformly bounded degree carry sets $S_s$ of at least
$M_s^{\alpha_{d_0}}$ selected sites. Affine space is a candidate.
Uniformly for each fixed degree bound $b$,
\begin{equation}\label{eq:sparse}
 \sup_{\deg P\le b,\ P|_{V_s}\ne0}
 |\{x\in S_s:P(x)=0\}|\le M_s^{\alpha_{d_0-1}+o(1)} .
\end{equation}
Otherwise a fixed power saving in the opposite direction survives on
a component of a proper intersection, by the degree sum bound of
Bézout. A zero-dimensional component cannot carry that growing set.
A smaller-dimensional component would contradict minimality.

Choose $b_0$ at least the common degree bound and the largest total degree
in the test. Such a variety is cut out set-theoretically at this degree.
Indeed for a point outside its projective closure project to $\PP^{d_0+1}$
from a general linear space of dimension $n-d_0-2$ disjoint from the join
with the point. The join has dimension at most $d_0+1$. The projection
on the variety is finite by ampleness of the pulled-back hyperplane
bundle. The image hypersurface has degree at most the original degree
and misses the projected point. Pull back its equation. Codimensions
zero and one are immediate.

By \eqref{eq:sparse} the kernel of degree-$b_0$ evaluation on $S_s$ is
eventually exactly the kernel of restriction to $V_s$. Fix the rank and
pivot columns on a subsequence. With rows taken from witness sites,
Cramer's rule yields an integral basis over $\Q$ for the kernel, of size
$M_s^{O(1)}$, by setting each free entry in turn to the pivot determinant
and the others to zero. The reduced common zero set descends to $\Q$.
The parameter $b_s$ comprising these entries and witnesses satisfies
\begin{equation}\label{eq:bheight}
 \sum_l h(b_{sl})\le C_0\log M_s+O(1)
\end{equation}
before any tuple power is chosen.

Choose a minimal closed subset $T$ over $\Q$ containing infinitely many
of these terms. It is irreducible and every proper closed subset now
contains only finitely many retained terms. Rational points remain dense
after scalar extension by expansion of coefficients in a rational basis.
Geometric reducibility would put all rational points in the intersection
of conjugate components. Thus $T$ is geometrically integral.
Impose the basis equations and take the reduced total space. Remove vertical
components, apply generic flatness and shrink to a smooth principal open
$T^0$ with a flat family $V\to T^0$ of geometrically integral fibres
of dimension $d_0$. Here the generic fibre is geometrically reduced in
characteristic zero. After shrinking, reducedness, component count and
dimension persist by constructibility \cite{Stacks}, and the retained
fibres give the stated values. Choose a nonempty principal chart
$W\subset V$ smooth over $T^0$ meeting the generic fibre.

\begin{lemma}[Tensor evaluation]\label{lem:tensor}
For fixed $r,k$ the space $X_r=V^r_{/T^0}\times\A^k$ is geometrically
integral. Given a nonempty open over $\Q$ there is $b$ so that eventually
it contains a tuple over $b_s$ from any prescribed subsets of $S_s$ of
sizes at least $M_s^{\alpha_{d_0-1}+\tau}$ in its $r$ blocks and any
grid of $b+1$ distinct rational choices per extra coordinate. Here
$\tau>0$ is fixed.
\end{lemma}
\begin{proof}
Use flatness and geometric integrality of the base and generic fibre.
Take a nonempty principal open inside the given open, clear denominators
and bound all block degrees by $b$. Its polynomial remains nonzero on
the retained fibres eventually, since its open image contains an open
of the base by constructibility. Evaluation on the restricted degree
spaces is injective by \eqref{eq:sparse}, and ordinary interpolation
gives the same for each grid. Tensoring these injective maps over the
field stays injective. The coordinate ring of the product fibre is the
tensor product, proving the assertion.
\end{proof}

\subsection{Large moduli in the path test}
For $v(x)=(x^\nu)_{\nu\in\Lambda}$ select a maximal independent set
of rows from $S_s$ and complete it by coordinate vectors to a square
matrix $A_s$. Its determinant $\Delta_s\ne0$ and all adjugate entries
have size at most $l!U_s^l\le M_s^{C_*}$ eventually. Columns of the
adjugate indexed by the added rows annihilate every $v(x)$ on $S_s$.

\lead{Congruence}
For $q_s\le M_s^{C_*}$ lift all rows at each $p^a\parallel q_s$ to
integers and multiply them by $q_s/p^a$. A basis of the lattice generated
by the combined list has at most $l$ rows. Pad with zeros. Vanishing
modulo $q_s$ is equivalent to all the local congruences. Modulo $p$
the original rows at $p$ are scaled by a unit and all others vanish.
Thus the basis gives the same path tests, with $l^2$ entries in all.

\lead{Identities}
If $q_s>M_s^{C_*}$ choose a prime $p$ dividing
$q_s/\gcd(q_s,\Delta_s)$. Then $a=v_p(q_s)>v_p(\Delta_s)$.
A nonconstant degree-$\le K$ path through a chosen site in $V_s$ would
give one over $\overline{\Q}_p$. Replace $T$ by $cT$ with
$v_p(c)=\max(-v_p(b)/h)$ over nonzero positive-degree coefficients
$bT^h$. The path now has integral coefficients and a unit nonconstant
coefficient. Every column relation vanishes on $V_s$ by
\eqref{eq:sparse}. Thus $v(x(T))$ belongs to the span of the pivot
rows, and the adjugate gives
\[
 \Delta_s v(x(T))=\sum_m c_m(T)v(x^{(m)}),\qquad
 c_m(T)\in\cO_{\overline{\Q}_p}[T].
\]
Pairing with each local equation forces strictly positive valuation of
every coefficient after division by $\Delta_s$. Reduction gives a forbidden
path. Consequently the family equations satisfy the path exclusion on an
open containing the retained sites. Intersect with $W$ and shrink to a
nonempty principal chart. There is now no parameter of height depending
on $q_s$.

\subsection{The model and the auxiliary prime}
Fix $r\ge3$, to be made large. On $X_r$ take $k=0$ for identities,
$k=l^2$ for path congruences or $k=\prod_j(d_j+1)$ for partial
coefficients. The extra coordinates are free coefficient lifts.
Retain the smooth chart where every site lies in $W$ and all the
relevant evaluations $G_h$ or $G_J$ are nonzero, including $G_\varnothing$
when applicable. This chart contains a nonempty open of the small diagonal.
At a fixed site the required evaluations are nonzero linear forms in
the free coefficients, each having a coefficient one.

Using Section~\ref{sec:height}, compactify with all the graphs in
Section~\ref{sec:comparison}, resolve and principalize in the displayed
order, retaining this chart. The ideals there are unit ideals. In
particular a nonzero equation at a point precludes all the path
witnesses vanishing there. Denote the model by $Y$. Its small diagonal
on the chart is smooth of codimension $a=d_0(r-1)$. Blow up its closure
and resolve, preserving the ordinary blowup over the chart, to obtain
$\pi:Y'\to Y$ with reduced inverse boundary $D'$ simple normal crossings.
For the closure $J_\Delta$ of the exceptional divisor on the chart,
Lemma~\ref{lem:log} gives
\begin{equation}\label{eq:diagonal}
 K_{Y'}+D'\ge\pi^*(K_Y+D)+(d_0(r-1)-1)J_\Delta.
\end{equation}

\lead{Selecting the prime}
We can meet any fixed dense open of this construction with distinct
sites all equal modulo a prime $\ell\in[M^\sigma,2M^\sigma]$ on the
retained chart. Omit finitely many bad primes, and in the congruence cases
require $\ell\nmid q$. Each nonzero integral parameter test and the
controlled modulus are $M^{O(1)}$ in size and exclude $O_\sigma(1)$
primes there. The complement of $W$ costs at most
$M^{\alpha_{d_0-1}+o(1)}$ sites in characteristic zero by
\eqref{eq:sparse}. Each remaining site fails its integral open condition
at only $O_\sigma(1)$ of the primes. By the prime number theorem and
averaging, some prime retains at least half the sites. A single class
among at most $\ell^n$ classes then has
\[
 \gg M^{\alpha_{d_0}-n\sigma}=M^{\alpha_{d_0-1}+n\sigma}
\]
sites.

\lead{Selecting lifts after the open}
For $b$ from Lemma~\ref{lem:tensor}, prepare $b+1$ choices of lift per
coefficient. At the common reduction the product of the required linear
forms over every grid tuple is a nonzero polynomial in the $k(b+1)$
independent choice variables. Include all within-coordinate pairwise
differences. Its degree $D_0'$ is fixed. Each variable can take
$D_0'+1$ distinct residues at $\ell$ by adding $0,q,\ldots,D_0'q$
to a least representative. Successive interpolation gives a nonzero
choice. Every lift now has absolute value at most $C_rq$ for a fixed
$C_r$. Split the retained class into $r$ disjoint subsets of size at least
$M^{\alpha_{d_0-1}+n\sigma/2}$ and apply Lemma~\ref{lem:tensor}. For
identities omit the grid. On the common inverse chart, at the resulting
$y'\mapsto y$ the differences of site coordinates vanish at $\ell$.
The pulled-back diagonal ideal gives
\begin{equation}\label{eq:gain}
 h_{J_\Delta}(y')\ge\log\ell-O_r(1)\ge\sigma\log M-O_r(1).
\end{equation}

\subsection{Height signs on the same point}
We suppress bounded additive errors, which can depend on fixed models
and lift multipliers. The integral coordinates and \eqref{eq:bheight}
give
\[
 \sum_{i,j} h_{H_{ij}}\le r\log M+O_r(1),\qquad
 h_B\le C_0\log M+k\log q+O_{r,C_r}(1).
\]
In the path congruence case
\[
 h_{W_{i\nu}}\le\log U+O_r(1),\qquad
 h_E\ge\log q-O_r(1),\qquad h_F\le \log q+\log U+O_{r,C_r}(1).
\]
Indeed on the finite coordinate open where each site has some nonvanishing
witness the correction $A$ has empty support, and the ideal of $E$ is
generated by the $G_h(a,x_i)$. At primes dividing $q$, admissibility puts
the integral coordinates in that open on reduction. Apply
Lemma~\ref{lem:local}. For the upper bound use $F\le Z_{11}$ off the
effective remainder and the absolute evaluation bound $l C_rqU$.

In the partial coefficient case $h_{W_{iJ}}\le\log U_J+O_r(1)$,
$h_F\le\log q+(\max d_j)\log M+O_{r,C_r}(1)$ by the same evaluation.
On the finite chart the polynomial formulas hold by separatedness.
At $p^a\parallel q$ put $f_p=\min_i v_p(G(x_i))\ge a$ for the integral
lifts. Apply Lemma~\ref{lem:local} to both generators of the difference
of divisors defining $E_{iJ}$. Up to summable errors the local contribution is
\[
 \big(f_p-\min(f_p,v_p(G_J(x_i)))\big)\log p
 \ \ge\ \big(a-v_{p,a}(G_J(x_i))\big)\log p .
\]
Effectivity elsewhere gives $h_{E_{iJ}}\ge\log\cond_q(G_J(x_i))-O_r(1)$.
In particular excess divisibility of the chosen lifts causes no loss.

Take fixed ample divisors $P,P'$ on the two models. Rational inverse maps
on dense opens and the modulus controls give
$h_P(y),h_{P'}(y')\le C_2(r)\log M+O_{r,C_r}(1)$ with $C_2(r)\ge1$
independent of the multiplier $C_r$. Choose a rational error in \V\ with
$\eta C_2(r)<1$. Apply \V\ to $Y'$ and use Lemma~\ref{lem:integral},
\eqref{eq:diagonal} and \eqref{eq:gain}. The result is
\begin{equation}\label{eq:negative}
 h_{K_Y+D}(y)\le [1-(d_0(r-1)-1)\sigma]\log M+O_{r,C_r}(1).
\end{equation}

\lead{The contradiction}
The height of $2B+F$ (omit $F$ for identities) is at most
$C_3\log M+O_{r,C_r}(1)$ with $C_3$ independent of $r$. In the path
case use $C_3=2C_0+(2+2k)C_*$, and in the partial coefficient case
$2C_0+(2k+1)C_q+\max d_j$. The extra $rn\delta h_F$ is at most
$2rn\delta C_*\log M+O_{r,C_r}(1)$ and the identity correction at most
$(rn/K)\log M+O_r(1)$. Each coefficient is $\le r\sigma/8$.
Choose $r$ so large that
$(d_0(r-1)-1)\sigma>C_3+r\sigma/8+3$. The first height on each list is
then at most $-2\log M+O_{r,C_r}(1)$. The others are bounded by
$-(\gamma-\rho)\log q+O_r(1)$ for paths and $-\gamma\log M+O_r(1)$
for partial coefficients. Since $M\le U^n$ in the path case, all are at
most $-\xi\log M+O_{r,C_r}(1)$ for fixed $\xi>0$.

By Theorem~\ref{th:sim} a convex combination of these classes is
pseudo-effective over $\C$. Add $\kappa P$ for a positive rational
$\kappa$ with $\kappa C_2(r)<\xi/2$. The resulting class is big.
By openness \cite{Laz} enclose the weights in a small box with rational
corners, keeping the perturbed class big at every corner. The corners need
not have weight sum one. At each, a divisible multiple has a nonzero
section over $\C$, hence over $\Q$. Indeed the gluing equations on a
finite affine cover form a kernel and extension of fields preserves kernels
and detects nonzero vector spaces. Intersect the finitely many opens where
these sections do not vanish. At any point there, choose the lower endpoint
for each nonnegative height and the upper one for each negative height.
The resulting rational height is bounded below and is at most the original
real combination plus $\kappa h_P$. The latter is at most
$-(\xi/2)\log M+O_{r,C_r}(1)$, a contradiction.

The order of choices is important. Fix the family, case and constants
independent of $r$, then $r$, the models, ample divisors and error in
\V. Choose the height exceptions, rational combination, section and
charts. These impose one fixed dense open before selecting $\ell$, the
grid and the tuple. Thus the lower bound from the section and the upper
bounds occur at the same point. We have the strict estimates
$O(M^\alpha)$, since bounded $M$ costs at most $M$.

\subsection{Restoring the endpoints}
For paths with $U\le q$ cut each side into intervals of length at most
$\floor{H_j^{1-\gamma}}$. At most $3^n M^\gamma$ boxes result. Their
monomial budgets are at most $q^{1-\gamma}$, so the strict estimate costs
$O(M^{\alpha+\gamma})$ and $\alpha+\gamma=3\ep/4$. For general $U$ use
$\floor{L_j}$ in \eqref{eq:tiling}. The number of boxes is at most
$4^n\prod H_j/L_j$. This proves Theorem~\ref{th:path}.

For \eqref{eq:plc} take $0<\ep\le1$, $\tau=\ep/(4n)$. Freeze sides with
$H_j\le M^\tau$ at cost $M^{n\tau}$ and cut all other sides to length at
most $\floor{H_j^{1-\tau}}$, with at most $3^n M^\tau$ boxes per choice.
For a remaining nonempty $J$, specialization commutes with extraction and
$U'_J\le U_J^{1-\tau}$. Thus
$U_J/C\ge M^{\tau^2}U'_J/C$. For large $M$ this gives \eqref{eq:strictPLC}
with $\gamma=\tau^2/2$ and new volume $M'\le M$. Use $\alpha=\ep/2$,
or count one point if no sides remain. Since $n\tau+\tau+\ep/2\le\ep$,
Theorem~\ref{th:plc} follows. More generally, requiring the orders only
at real lengths $1\le L_j\le H_j$ gives by tiling the bound
\begin{equation}\label{eq:tileplc}
 O_{d,C,\ep}\left(M^\ep\prod_j H_j/L_j\right).
\end{equation}

%% file: sections/selection.tex
\subsection{An integral alternative to changing the modulus}\label{sec:integerchange}
Lean uses the following proof of Lemma~\ref{lem:modulus}, uniform in the
number of test rows, and the alternative construction in Section~5.8.

Take a positive integer $B$ bounding the absolute entries of all equation
and test rows in $\Z^l$ and all requested lower bounds for conductors.
After translation take $B=M^{\sum d_i+\ceil\gamma}$. Write $u$ for the
integral coefficient column. Every equation row $a$ satisfies $q\mid au$.
Construct integral data
\[
 d u=q y+Ru,\qquad d\ne0,\qquad aR=0\quad\text{for every equation row }a,
\]
where $d$ here is a scalar and $R$ is an $l$ by $l$ matrix. Only $d$ and
$R$ need bounds.

Start with $(d,y,R)=(1,0,I)$. While some equation row has $aR\ne0$,
choose such a row and a column $R_j$ with $h=aR_j\ne0$. Write $au=qz$.
Replace
\[
 d\longmapsto hd,\qquad
 y\longmapsto hy+(dz-ay)R_j,\qquad
 R_k\longmapsto hR_k-(aR_k)R_j .
\]
Indeed $aRu=q(dz-ay)$, so the identity persists. The new matrix
annihilates the chosen row on the left. Every zero column stays zero and
column $j$ becomes zero. There are at most $l$ steps. If $C\ge1+2lB$
bounds the old scalar and entries, $C^3$ bounds the new ones. Thus
$M_0=(1+2lB)^{3^l}$ suffices.

Put $U=lBM_0$. The column $w$ of successive powers of $U+1$, starting
with one, satisfies $bw\ne0$ for every nonzero integral row $b$ with
entries of absolute value at most $U$. Reduce modulo $U+1$ to see that
the first entry of a row with $bw=0$ must be zero. Divide out the base and
continue. Set
\[
 D=2+BlU(U+1)^l,\qquad N=D|d|,\qquad v=Dy+Rw .
\]
For a test row $a$ with $aR=0$, the rational numbers $av/N$ and $au/q$
agree up to the common sign of $d$. This preserves the order exactly
and applies to every equation row. Otherwise $0<|aRw|\le lU(U+1)^l$.
If $N\mid t av$ with $1\le t\le B$, then $D\mid t aRw$, impossible.
All the inequalities persist and $N$ has the required polynomial bound.

\subsection{Selecting sites by the height of a prime ideal}\label{sec:primeheight}
All growth rates now refer to a sequence $M_i\to\infty$. Use a free
ultrafilter on its indices. The word \emph{eventually} means membership
in this ultrafilter. A finite list of eventual properties has a common index.
For the count assume failures with cardinality divided by $M_i^\alpha$
tending to infinity, as one may if there is no uniform constant.

\lead{The field}
Identify sequences that agree eventually. Integer sequences of size
$M_i^{O(1)}$ form an integral domain. Write $K$ for its fraction field.
For a family $T=(T_i)$ of finite sets of translated sites, let
$I(T)\subset K[X_1,\ldots,X_n]$ be the ideal vanishing on all choices
$x=(x_i)$ with $x_i\in T_i$ eventually. After clearing denominators,
a polynomial belongs to $I(T)$ exactly when the resulting integral
equation holds on all of $T_i$ eventually. Otherwise choose a violating
site at each index of failure.

Call $T$ large at $t$ if $|T_i|/M_i^t$ tends to infinity along the
ultrafilter. In a binary partition of a large family one part is large at
the same level. By Noetherianity, among large subfamilies choose one
whose ideal of relations is maximal under inclusion. This ideal is prime.
Indeed, if a product vanishes, partition by the vanishing of the first
factor and use maximality on a large part. When $t\ge0$, two distinct
choices of sites exist. The prime is strictly contained in a point ideal,
so its height is less than $n$.

\lead{The gap}
Set $\beta=\alpha/n$. Take the greatest $k\in\{0,\ldots,n\}$ for which
some $T$ large at $\alpha-k\beta$ has $I(T)$ prime of height at least
$k$. The preceding paragraph gives $0\le k<n$. For
$t=\alpha-(k+1)\beta$ every subfamily of $T$ large at $t$ has the same
ideal. Otherwise choose an ideal maximal under inclusion at that level
inside the subfamily. Its height is at least $k+1$, a contradiction.
Clear a finite set of generators of $I(T)$. Their coefficients have
polynomial size before any tuple power is fixed. The $K$-points are
dense by definition. The resulting integral variety is geometrically
integral in characteristic zero, since its rational points are dense
even after extending scalars, by expansion in a basis.

For the family over $\Q$, take the locus of the coefficient tuple defined
by all its polynomial relations over $\Q$. Its function field embeds
in $K$. The generic support becomes the chosen variety over $K$. In the
large-modulus case the adjugate equations of Section~5.3 have bounded
degree and polynomial height. Their images belong to $I(T)$ because they
vanish on every retained site. Include them among the generators before
passing to the parameter family.
The shrinking and model construction of Sections~\ref{sec:comparison}
and~\ref{sec:height} apply as before. Every fixed nonvanishing condition
on the parameter tuple holds eventually.

\lead{The prime and the sites}
Remove the zero set of a chart polynomial outside $I(T)$. The remainder
is still large at $t+\beta$. Incorporate into the chart value the modulus
when present and the fixed bad primes. The absolute values are now
between one and $X^D$ for some fixed $D$, $X=\ceil{M_i^\sigma}$.
Bertrand's postulate in successive dyadic intervals gives $2D+1$ primes
between $X$ and $2^{2D+1}X$. At most $D$ divide any one value. One prime
retains at least half the points. One residue class is still large at $t$
because $n\sigma<\beta$.
For a polynomial open on the tuple space, replace the sites one at a time
as in Lemma~\ref{lem:tensor}. Finitely many previous choices can be
excluded by multiplying by differences in a varying coordinate. These
linear factors stay outside the prime ideal. This yields distinct sites
in the same class.

\lead{The lifts}
Keep the sites fixed. In each coefficient the choices $a_j+qk_j$ for
ordinary $k_j\in\N$ give an infinite subset of $K$. Polynomial
interpolation permits a choice off the exception. Impose the finitely
many nonvanishing linear tests at the auxiliary prime successively.
Change a coordinate of coefficient one in the new test by $qu$.
Each old or new test excludes at most one fixed integer $u$. Indeed two
failures force the slope and constant to vanish on reduction since the
primes tend to infinity. The new slope is $q$, a unit, and the old
constants are units. The exceptional polynomial is nonzero at zero in $K$
so excludes finitely many integers. Thus fixed integer lifts suffice and
only the additive height errors depend on their sizes.

%% file: sections/applications.tex
\nextsection
\section{Consequences of the path test}\label{sec:apps}
\subsection{An integral consequence and two systems}
Assume \V. For a rational affine zero set supported in $\Lambda$ the
number of integer points of $B$ through which there is no nonconstant
geometric path of coordinate degrees $\le K$ is $O_{\Lambda,\ep}(M^\ep)$,
uniformly in the coefficient heights. Clear denominators after translation.
Use a basis of the lattice of equations and pad with zero rows.
At each such point some integral witness of Section~2.3 is nonzero.
Choose a prime above $U$ avoiding the prime divisors of these values
for the finite box and apply
Theorem~\ref{th:path}. In particular a geometrically integral curve with
at least two points over infinity on its smooth completion has no such
nonconstant map. Otherwise lift on the smooth locus to the normalization
and extend to $\PP^1$ by properness. Surjectivity would require the one
missing source point to cover both points at infinity.

For an invertible affine change $y=Ax+b$ in $2m$ variables modulo $q$
consider $y_{2i-1}y_{2i}=c_i$ for unit $c_i$ and all $1\le i\le m$.
On a geometric path all $y_j$ are constant, hence so are all $x_j$.
The degree-two simplex gives $U=H^2$ in the cube of side $H$.
Taking $L_j=\min(H,\sqrt q)$ in \eqref{eq:tiling} yields
\[
 \ll_{m,\ep} H^\ep(1+H^{2m}/q^m).
\]
Already with two pairs, either equation alone leaves two directions free.
For prime $q$ with the identity change and all intervals $[1,H]$,
$H<q$, each input has exactly one tuple of nonzero targets. The mean
over these targets is $H^{2m}/(q-1)^m$, and some target has a
representation. For translated intervals the numerator instead counts
tuples avoiding zero in every coordinate.

For $m$ factors in $\F_{p^e}$ in arbitrary $\F_p$-bases, let each
coordinate of factor $j$ range over an interval of length $H_j\le p$.
A nonzero product imposes $e$ equations. Over $\overline{\F}_p$ the
algebra splits into $e$ fields by separability, so each factor is constant
along a polynomial path. The support has degree at most one in each
block. Put $U=\prod H_j$. If $U>p$, take lengths $H_j^{\log p/\log U}$
throughout block $j$. The count is
$\ll_{m,e,\ep} U^\ep(1+U^e/p^e)$.
For any fixed input exactly $(p^e-1)^m$ of the $p^{em}$ independent
translations keep all factors nonzero. Each such choice contributes to
one target. Averaging translations and nonzero targets therefore gives
$U^e(1-p^{-e})^m/(p^e-1)$.

\subsection{Why a surface helps in four variables}
Over $\C$ take $V=\{\sum_{j=1}^4x_j=0\}$. In its projective closure
$\PP^3$ write $x_j=z_j/w$, $\sum z_j=0$ and $B_0=(w=0)$.
Blow up the six intersections of the four base lines of $[z_j:w]$ in
$B_0$, then their disjoint strict transforms. Locally two base ideals
are $(w,u),(w,v)$. The $w$-chart of the first blowup resolves both.
In the $u$-chart they become $(u)$ and $u(w/u,v/u)$, with the symmetric
formula in the $v$-chart. The second blowups finish the resolution with
normal crossings. Write $P,R$ for the respective sums of exceptional
divisors on the final space $X$, $H=\sum (x_j)_\infty$ and $D=H_{\rm red}$.
Each point removes a base factor twice and each line once. The log
discrepancies are two and one. Therefore
\[
 K_X+D+tH\sim_\R(-3+4t)\pi^*B_0+(2-2t)P+(1-t)R .
\]
Pairing with $(\pi^*B_0)^2$ excludes pseudo-effectivity for $t<3/4$.
At $3/4$ the representative is effective.

\lead{Checking the coefficients directly}
Label a boundary prime by the set of pencils that stay finite there.
There are $e=0,1,2$ such indices at the plane, a line and an intersection
respectively. Near its generic point use $s=1/v$ for a uniformizer $v$.
After reordering, the four coordinates are
\[
 s,\quad s^{\epsilon_1}u,\quad s^{\epsilon_2}w,\quad
 -s-s^{\epsilon_1}u-s^{\epsilon_2}w,\qquad
 \epsilon_i\in\{0,1\},\quad \epsilon_1+\epsilon_2=2-e .
\]
These are the ordinary charts above, with a moving pencil used to
dehomogenize. The variables $u,w$ here are independent residue coordinates.
The Jacobian in $s,u,w$ is $s^{2-e}$ and $ds=-s^2\,dv$. Thus a volume
form on the affine hyperplane has pole order $4-e$, also the coefficient
of $H$. Adding the reduced boundary gives $-3+4t+(1-t)e$ for the log
canonical class plus $tH$.

Every prime divisor meeting the affine three-space is cut out there by
a polynomial. Substitution in the displayed chart gives a polynomial
in $s$ over $\C(u,w)$, so the class of its closure is represented on the
boundary by nonnegative pole orders. These boundary classes are independent
in the numerical space. Indeed the hyperplane pullback and the successive
exceptional classes form a basis by the blowup formula, or one can
test against a general line and lines in the successive exceptional
fibres in reverse order. Passing to strict transforms is triangular.
Hence the closed effective cone in these coordinates is the nonnegative
orthant. The empty label already forces $t\ge3/4$.

\lead{Curves}
For a polynomial curve interpolating $a\ge2$ independently general points,
normalize two marks to $0,1$. Degrees $e_1,e_2$ and the remaining marks
supply $e_1+e_2+a$ parameters for $2a$ general plane coordinates, so
$e_1+e_2\ge a$. The other pair gives the same bound. Thus $a/\sum e_j\le1/2$,
also true for one point as two coordinates must vary. A line through two
general points attains it.

The surface comparison uses a different condition. For the fourth roots
of unity $\zeta$ set
\[
 x_\zeta=\zeta(1+t)+\zeta^2t^bz(t),\qquad
 \sum_\zeta x_\zeta=0,\qquad
 \prod_\zeta x_\zeta+(1+t)^4=t^{4b}z(t)^4 .
\]
With $\deg z\le c$, $b\ge1$, there are $c+1$ parameters, common contact
$4b[0]$ and total pole budget $4(b+c)$. At zero a nonzero product
excludes paths. For $c=0$ the two independent vectors $(\zeta)$ and
$(\zeta^2)$ recover $1+t$ and $t^bz$ and the image is a surface.
In Lemma~\ref{lem:cluster} replacing $1-\rho$ by $1+\tau$ for fixed
$\tau>0$ would fail. Take $c=\floor{\tau b/2}$ and
$\delta<\min(1,\tau/32)$, so $c+1>16\delta b+4$ for large $b$.
Indeed the coefficients of degrees $b$ through $b+c$ in $x_1-(1+t)$
recover every parameter linearly. The budget satisfies
$4(b+c)<(1+\tau)4b$.

\lead{The coefficient correction}
In Lemma~\ref{lem:monicsurface} the correction by $A$ can also be sharp.
Take $a,b>0$, $P(X)=X+t^{-a}$, $c=t^{-a}$ and $x=zt^b$, with constant
parameter $z$. Then $P(x)/c-1=zt^{a+b}$. The pole coefficient of order
$-a$ is fixed while the contact exceeds the pole bound for $x$ by $a$.
Subtracting $a[0]$ restores equality. This correction vanishes at the
arithmetic primes where all lifted coefficients are integral.

\subsection{Rational phases over a prime field}
\begin{theorem}\label{th:rational}
Assume \V. For $H_j\le p$, let $f_j\in\F_p(X)$ be nonconstant of degree
at most $d_j$ and regular at infinity. Set $w_j$ to zero at poles.
Then
\[
 \sum_{u\bmod p}\prod_j\left|\sum_{x\in I_j}w_j(x)e_p(uf_j(x))\right|^2
 \ll_{d,\ep} p M^\ep W
 \min_{\substack{1\le L_j\le H_j\\\prod L_j^{d_j}\le p}}\prod_j H_j/L_j .
\]
\end{theorem}
\begin{proof}
Subtract $f_j(\infty)$, which only multiplies the inner sum by a phase.
The resulting reduced fractions have numerator degree below denominator
degree. Fix feasible lengths. For a block $J$ put $R_J=\prod_{j\in J}H_j/L_j$.
Call a tuple reduced if no nonempty subsum vanishes. For a prescribed
sum $t$ on $J$, clear denominators. A polynomial path through a reduced
tuple gives an identity over $\overline{\F}_p(T)$ since all denominators
are nonzero at zero. At infinity every moving input contributes zero.
Subtracting from the identity at zero makes the moving subsum vanish.
Thus all paths are constant. By \eqref{eq:tiling} each such fibre has
$\ll H_J^\ep R_J$ tuples. If $A_J(t)$ sums their absolute product weights,
Cauchy--Schwarz on each fibre gives
\[
 \norm{A_J}_2\ll H_J^{\ep/2}R_J^{1/2}\prod_{j\in J}\norm{w_j}_2 .
\]
For a minimal zero block $J$, remove $i\in J$. The remaining tuple is
reduced. The total weight of this block is at most
$\sum_x|w_i(x)| A_{J\setminus\{i\}}(-f_i(x))$, hence at most
$\sqrt{d_i}\norm{w_i}_2\norm{A_{J\setminus\{i\}}}_2$ by the preimage bound.
Use the point mass at zero for the empty block. Repeated removal gives
one of finitely many disjoint block partitions and a reduced remainder.
The triangle inequality multiplies the displayed bounds, and orthogonality
gives $p$ times the squared norm. This proves the result.
\end{proof}

\lead{A second proof using signs}
The following version also gives a direct route to the formal statement.
Write $f_j-f_j(\infty)=P_j/Q_j$ with $Q_j$ monic and
$0\le\deg P_j<\deg Q_j\le d_j$. Discard the poles. Since $H_j\le p$,
the inputs in each interval have distinct reductions. Give each zero of
$P_j$ its own singleton class and leave the other inputs together. There
are at most $d_j$ classes. On a singleton replace $P_j$ by $1$. The
change in the phase is constant there, so the modulus of the sum is
unchanged. All numerators and denominators now evaluate to units.

For $p$ above the fixed cutoff Lemma~\ref{lem:orient} with $q=p$ makes
every nonempty signed subsum nonzero on each product piece. Conjugating
weight and character on a negated list preserves the modulus. Apply the
reduced fibre estimate with rectangular support of multidegree $d$, using
zero for unused coefficients. Orthogonality and Cauchy on fibres give the
claim with the mass of each piece. A second Cauchy costs their bounded
number since the masses add. For smaller primes the entire box is bounded.

\lead{Examples and limitations}
For all $d_j=1$ the scale is $\max(p,M)$. For $k$ repeated unit intervals
of length $H$ and $f=1/X$, the unweighted count of equal sums is
$\ll_{k,\ep}H^\ep(H^k+H^{2k}/p)$ and the sumset has size
$\gg_{k,\ep}H^{-\ep}\min(H^k,p)$. For three terms and
$t\notin I^{-1}\cup\{0\}$ no zero subsum can occur, giving
$O_\ep(H^\ep(1+H^3/p))$ representations. Regularity at infinity matters.
For $f=X$ the fourth moment is at least $pH^3/2$ since there are at most
$2H$ sums. For prime powers, vanishing modulo $p$ need not give vanishing
at full precision. We address that problem next.

%% file: sections/fourier.tex
\partline{II \quad FROM CONGRUENCES TO WEIGHTED MOMENTS}
\section{Signs, fibres and Fourier sums}\label{sec:fourier}
Return to \eqref{eq:moment}. All moment upper bounds deduced from
Theorems~\ref{th:path} and \ref{th:plc} assume \V.
For any choice of signs $\epsilon_j=\pm1$ conjugate the entire sum $S_j$
when $\epsilon_j=-1$, including its weights. Denote the new weights by
$\widetilde w_j$. Character orthogonality gives
\begin{equation}\label{eq:fourier}
 \cM=\sum_{t\bmod q}\left|
 \sum_{\sum_j\epsilon_jz_j(x_j)=t}\prod_j\widetilde w_j(x_j)\right|^2 .
\end{equation}
This follows by expanding both sides and using
$q^{-1}\sum_u e_q(uv)=\1_{v=0}$. A uniform bound $B$ on the fibre sizes
therefore gives $\cM\le BW$ by Cauchy--Schwarz. In general the original
zero fibre can be large, as shown by the pairs $(x,-x)$ in a symmetric
interval. We will choose signs on pieces, or constrain both copies of an
input before applying this inequality.

For one list, equality of phases forces the two inputs to agree modulo
$m_1$ by inversion. Thus $\cM\le\ceil{H_1/m_1}W$. More generally divide
$q,c_1,\ldots,c_n$ by their common gcd, retaining the supports. This
reduces $q$ to $Q$ and leaves the normalized moment and all orders unchanged.
If $Q=1$ the bound $MW$ is immediate. Reducing further to a divisor gives
an upper bound with absolute weights on the old supports, by inclusion
of collision sets. When a list splits into $b$ pieces use
$|\sum S_h|^2\le b\sum|S_h|^2$. The squared restricted norms add exactly.
For a tiling of a whole product use this inequality on the sum of the
products instead.

\subsection{Necessity of the subset scale}
For any $J$, indicator weights with $N_j$ unit inputs give
$\cM/W\ge\prod_{j\in J}N_j/m_J$ when the $N_j$ are positive.
Indeed the sum on $J$ lives in a subgroup of size $m_J$. Count pairs there
by Cauchy--Schwarz and use identical inputs elsewhere. One choice of shifts works simultaneously for every subset and
every choice of coefficients. We give the elementary uniform estimate
used in the formal proof.

Start with $1,\ldots,H$. For each $p\mid q$ with $p\le H$, remove a
least occupied residue class among the remaining entries, keeping at
least the fraction $1-1/p$. Choose the shift to be the negative of that
class modulo $p$, and zero modulo every $p\mid q$ with $p>H$. The Chinese
remainder theorem gives a single shift making all survivors units.
For a prime power at least half of the interval survives.

To bound the total loss, choose an integer $L\ge\exp(4/\ep)$.
The factors $p/(p-1)$ from $p<L$ cost at most $2^L$. For $L\le p\le H$
use $\vp(H!)\ge\floor{H/p}\ge H/(2p)$ to obtain
\[
 H\log\frac p{p-1}\le\frac H{p-1}\le 4\vp(H!)
 \le \ep\,\vp(H!)\log p .
\]
Summing and using $\log(H!)\le H\log H$ bounds the remaining product by
$H^\ep$. Thus $N_j\ge 2^{-L}H_j^{1-\ep}$ independently of $q$.
This proves necessity in the uniform problem up to subpower factors.

\subsection{Orientation at a single prime}
Set $D_0=(2n)^n$. For at most $n$ fractions $y_j\in\R/\Z$ of additive
order exceeding $D_0$, there is $1\le\lambda\le D_0$ with
\begin{equation}\label{eq:approx}
 0<\norm{\lambda y_j}_{\R/\Z}<1/(2n)\quad\text{for every }j .
\end{equation}
Two of the multiples with indices $0,\ldots,D_0$ land in the same small
cube of side $1/(2n)$. The index difference works by the order assumption.

\begin{lemma}[One orientation for every subset]\label{lem:orient}
At $p^a$ suppose all entries in list $j$ have order $m_j$. Each list
can be split into $O_n(1)$ pieces so that for each selection of nonempty
pieces there are signs, fixed on these pieces, satisfying for every
nonempty $J$ and all choices of entries
\[
 \cond_{p^a}\left(\sum_{j\in J}\epsilon_jz_j\right)
 \ge D_0^{-n}\max_{j\in J}m_j .
\]
For $p>D_0$ the loss can be omitted.
\end{lemma}
\begin{proof}
Omit zero lists. Write $z_j=p^{b_j}u_j$ with $u_j$ a unit, and choose
$A$ minimal with $p^A>D_0$. Order the $b_j$ increasingly and split
at gaps of at least $A$. For a group with extremes $b_-,b_+$ put
$B=b_+-b_-+A$. Then $p^{B-1}\le D_0^n$. If $b_++A>a$ the group is last
and its orders are already at most $D_0^n$. Otherwise form
$y_j=p^{b_j-b_-}u_j/p^B$ modulo one, of orders at least $p^A$.
Record for each $\lambda\le D_0$ the sign of its small representative
in \eqref{eq:approx}, or zero if none. There are at most $3^{D_0}$ records.

Choose a representative for each selected piece and apply
\eqref{eq:approx} in the group. With the recorded signs every entry has
a positive scaled representative below $1/(2n)$. Every nonempty part
has sum strictly between zero and one. Thus the original signed sum
is nonzero modulo $p^{b_-+B}$, regardless of the invertibility of
$\lambda$. For a subset use the first group it meets. Later groups vanish
at that precision. Unless the automatic last case applies, the resulting
order is at least $p^{a-b_-}/D_0^n$. For $p>D_0$ we have $A=B=1$.
\end{proof}

For example at $2^a$ the phases $1,(2^b-1)^{-1}$ with $2\le b<a$
have sum and difference of orders $2^{a-b}$ and $2^{a-1}$. Testing only
for vanishing modulo two would identify the two behaviours.

\begin{theorem}[Prime-power rational sums]\label{th:power}
Assume \V. At $q=p^a$ let $z_j=c_jP_j(x)/Q_j(x)$ where $Q_j$ is monic
of degree $d_j\ge1$, $\deg P_j<d_j$ and both evaluations are units on
the support. With $m_j=\cond_q(c_j)$,
\[
 \cM\ll_{d,\ep} M^\ep W
 \min\left\{\prod_j H_j/L_j:
 1\le L_j\le H_j,\quad \prod_{j\in J}L_j^{d_j}\le\max_{j\in J}m_j
 \quad(\varnothing\ne J\subseteq[n])\right\}.
\]
\end{theorem}
\begin{proof}
Use Lemma~\ref{lem:orient} on the values, pull the partition back to the
inputs and use \eqref{eq:fourier} on each selection. In
$G=\sum_j\epsilon_j c_jP_j\prod_{h\ne j}Q_h-t\prod_jQ_j$
the partial top coefficient at a solution is
$-\prod_{h\notin J}Q_h(x_h)\sum_{j\in J}\epsilon_jz_j$.
This follows from monicity and the strict numerator degree. Apply
\eqref{eq:tileplc} with $C=D_0^n$ and the minimizing lengths.
Cauchy--Schwarz on the fibres and summation of restricted norms finish.
\end{proof}
For reciprocals relabel $m_1\le\cdots\le m_n$. Only prefix products need
be constrained. Starting from $V_0=1$, take
$V_i=\min(V_{i-1}H_i,m_i)$ and $L_i=V_i/V_{i-1}$. Monotonicity gives
feasibility and induction shows that each prefix product is maximal.
Unrolling the recursion gives $M/V_n=\max(1,\max_i H_{[i]}/m_i)=D(m)$.

\subsection{A repeated list at every modulus}
For each $p^a\parallel q$ take $A$ as above. Ignore $a<A$ and otherwise
apply \eqref{eq:approx} to the single fraction $z/p^A$ for each unit
entry $z$. Classify by the first successful multiplier and its sign.
Any sum of at most $n$ entries from the same piece, including repetitions,
is nonzero modulo $p^A$. Intersect the local partitions. There are at most
$(2D_0)^{\omega(q)}$ pieces and each such sum has gcd with $q$ bounded
by $\prod_{p\le D_0}p^{A(p)-1}$.

For $k$ repeats put $n=k$. If $q\le H^{2k}$ or $q$ is prime, the number
$b$ of pieces is $\ll_{k,\eta}H^\eta$ for every $\eta>0$. For the
composite case absorb the fixed local factor into $p^{\eta/(2k)}$ at all
large primes. Within a piece use \eqref{eq:clear} and \eqref{eq:tileplc}
with lengths $\min(H,q^{1/k})$ and exponent $\eta/k$. The fibre bound
is $\ll H^\eta\max(1,H^k/q)$. Recombine using
$|\sum S_h|^{2k}\le b^{2k-1}\sum|S_h|^{2k}$ and
$\sum\norm{w_h}_2^{2k}\le\norm{w}_2^{2k}$. Choose $\eta=\ep/(2k)$.
If $q>H^{2k}$ and $H>1$, take a prime divisor greater than $H^k$ if
available. Otherwise multiply prime factors with multiplicity until first
reaching $H^k$, yielding a divisor at most $H^{2k}$. Reduction of collisions
proves the same bound. The case $H=1$ is immediate.

By Hölder the bound also holds for $n$ independent intervals of equal
length with unit frequencies, since multiplication by each frequency
permutes the averaging variable. For any nonempty unit subset $A$ in
an interval of length $H$ one obtains
$|k(A^{-1})|\gg_{k,\ep} H^{-\ep}|A|^k/(1+H^k/q)$ by Cauchy--Schwarz.
Likewise in any sharp mixed case the sumset of the $c_jA_j^{-1}$ has
size $\gg_{n,\ep} M^{-\ep}D(m)^{-1}\prod_j |A_j|$.

\subsection{An inverse-product bilinear sum}
Let $c$ be a unit. For intervals of lengths $H,K$ and nonzero weights on units, set
$B_c=\sum_{x,y}^*\alpha_x\beta_y e_q(c/(xy))$. Under \V, for fixed
positive integers $r,s$,
\begin{equation}\label{eq:bilinear}
 \frac{|B_c|}{\sqrt{HK}\norm\alpha_2\norm\beta_2}
 \ll_{r,s,\ep}(HK)^\ep
 \big[q(H^{-r}+q^{-1})(K^{-s}+q^{-1})\big]^{1/(2rs)} .
\end{equation}
For reciprocal sumsets and multilinear estimates in prime fields and
residue rings see \cite{BG}. Chen \cite{Chen} studies a related problem of
convolution and entropy for reciprocal subset sums. Our argument here
uses a fixed number of interval inputs and their collision counts.
Normalize the squared norms to $H,K$ and put $W_0=B_c/(HK)$.
Use averages on the entire intervals with zero weights at nonunits.
Weighted Hölder and $\mathbb E|\beta|\le1$ give
\[
 |W_0|^r\le\mathbb E_y|\beta_y|
     |\mathbb E_x\alpha_xe_q(c/(xy))|^r.
\]
Choose $b_y$ of modulus $|\beta_y|$ absorbing the phase of the $r$th
power. Expand, interchange averages and bound by
$\mathbb E_{\mathbf x}\prod_i|\alpha_{x_i}|\,
 |\mathbb E_y b_y e_q(cU(\mathbf x)/y)|$ with $U=\sum_{i\le r}x_i^{-1}$.
Repeat with power $s$ using $\mathbb E\prod_i|\alpha_{x_i}|\le1$.
For some $|a_{\mathbf x}|=\prod_i|\alpha_{x_i}|$ and $V=\sum_{i\le s}y_i^{-1}$,
\[
 |W_0|^{rs}\le\left|\sum_{u,v} A(u)B(v)e_q(cuv)\right|,\quad
 A(u)=H^{-r}\sum_{U=u}a_{\mathbf x},\quad
 B(v)=K^{-s}\sum_{V=v}\prod_i b_{y_i}.
\]
The matrix norm is $\sqrt q$ by orthogonality. Majorizing by absolute
product weights, the repeated-list bound gives
$\norm A_2^2\ll H^\eta(H^{-r}+q^{-1})$ and the analogous bound for $B$.
Take the $rs$th root. For $H,K\asymp\sqrt q$, $r=s=2$ gives
$O_\ep(q^{-1/8+\ep})$ for the ratio. The frequency average here does not
give a pointwise estimate for arbitrary weighted short sums.

%% file: sections/adelic.tex
\clearpage
\section{Simultaneous residue constraints}\label{sec:adelic}
A single sign may be inadequate. For $q=35$, phases $1,6$ have sum of
order five and difference of order seven. Neither has order $35$. The
same conflict occurs at two arbitrary odd primes by prescribing equal
phases at one and opposite phases at the other.

For $n\ge2$ write $b_{pj}=v_p(m_j)$. Make a bipartite graph on the lists
and the primes dividing $q$, joining $p$ to $j$ if $b_{pj}\ge3$. Omit a
prime altogether if $B_p=\{t\ge3:\#\{j:b_{pj}=t\}\ge2\}$ is empty.
Choose a set $\mathcal F$ of prime vertices inducing a forest with the
lists. At its primes put $g_p(b)=b$. Elsewhere put
\begin{equation}\label{eq:forest}
 \vartheta_n=\frac{2^{n-1}}{2^n-1},\qquad
 g_p(b)=\min\big(\{b\}\cup\{\ceil{\vartheta_n t}:t\in B_p,\ t\ge b\}\big),
 \qquad \widehat m_j=\prod_{p\mid q}p^{g_p(b_{pj})}.
\end{equation}
When all positive levels at $p$ coincide one can use $2/3$ there in
place of $\vartheta_n$. Each $g_p$ is nondecreasing.

\begin{theorem}[Arbitrary conductors]\label{th:general}
Assume \V. For any modulus and $n\ge2$,
\[
 \cM\ll_{n,\ep}M^\ep W\min_{\mathcal F}D(\widehat m).
\]
In particular \eqref{eq:sharp} holds on a forest, including cube-free
moduli times a coprime arbitrary prime power.
\end{theorem}

\subsection{Recombining labels}
For independent finite random variables $X_i$ let $R_i=f_i(X_i)$.
Suppose on an event $E$ each label is also a function $h_i(X_{>i})$
of the strictly later variables in one fixed ordering.
\begin{lemma}\label{lem:labels}
Under these assumptions
$\sum_r\Pr(E,R=r)^{1/2}\le1$.
For a signed target $T(x)=\sum\epsilon_i z_i(x_i)$ define
$A_E(t)=\sum_{x\in E,T(x)=t}\prod_i v_i(x_i)$ with $|v_i|=|w_i|$.
If every $(t,r)$ has at most $K_0$ preimages in $E$, then
\begin{equation}\label{eq:labelcs}
 \norm{A_E}_2\le\sqrt{K_0}\prod_i\norm{w_i}_2 .
\end{equation}
\end{lemma}
\begin{proof}
Enlarge $E$ to the specified equalities, extending the functions arbitrarily
where needed. For fixed later labels let $A$ enforce their values and
equalities. Independence followed by Cauchy--Schwarz gives
\[
 \sum_{r_1}\sqrt{\Pr(f_1(X_1)=r_1)\Pr(A,h_1(X_{>1})=r_1)}
 \le\sqrt{\Pr(A)} .
\]
Sum over the remaining labels and repeat. For the second assertion take
independent laws $|w_i(x)|^2/\norm{w_i}_2^2$ (zero norms are trivial).
Apply the triangle inequality over labels and Cauchy--Schwarz on each
target fibre. The resulting multiplier is the sum just bounded.
Independence is used before restriction to $E$.
\end{proof}

\subsection{Products on disjoint variables}
Fix $p^a\parallel q$ and nonempty $J$. Write $b_i=b_{pi}$ and
$b=\max_{i\in J} b_i>0$. After dividing out $p^{a-b}$ the signed subsum
is $Z=\sum_{i\in J}p^{b-b_i}u_i/x_i\bmod p^b$ with unit $u_i$ when
$b_i>0$, and zero terms omitted. Classify by $s=v_{p,b}(Z)$. The
original equation gives order $p^{b-s}$ at $J$ by \eqref{eq:clear}.
If $s>0$ scan $J$ in the fixed list order from $r=b-s$. Whenever
$b_i>r$, record the residue $\rho_i=x_i\bmod p^{d_i}$ with
$d_i=b_i-r$, then update $r$ to $b_i$. Just before the update,
\[
 p^{b-b_i}u_i/x_i+\sum_{h\in J,\ h>i}p^{b-b_h}u_h/x_h
       =0\bmod p^{b-r}.
\]
Earlier terms vanish at that precision. Thus later inputs determine the
residue, by division and inversion. All records for a given list in all
subsets and primes form one label in Lemma~\ref{lem:labels}.
The increments sum to $s$. Positive cancellation requires a tied maximum,
so there are at most $|J|-1$ records.

Let $S_j$ be the sum through the $j$th record at $i$, $S_0=0$, and
$L=\{h\in J:h>i\}$. Fix the labels. Use integral representatives in
\begin{align*}
 B_i&=p^{b-b_i}u_i\rho_i^{-1}\prod_{h\in L}X_h+
 \sum_{h\in L}p^{b-b_h}u_h\prod_{v\in L\setminus\{h\}}X_v,\\
 P_i&=B_i\prod_{\substack{v\in J,\ v\le i\\v\text{ recorded}}}(X_v-\rho_v)
 \prod_{\substack{v\in J,\ v\le i\\v\text{ unrecorded}}}X_v .
\end{align*}
The first polynomial vanishes modulo $p^{b-r}$, using the old $r$.
The disjoint variables make $P_i$ multiaffine and it vanishes modulo
$p^{b-r+S_j}$, with exponent at most $2a$. The top coefficient has
valuation $b-b_i$, giving order exponent $S_j+d_i$.

\begin{lemma}[Retained precision]\label{lem:retained}
The best of $b-s$ and the exponents $S_j+d_i$ is at least
$\ceil{\vartheta_n b}$. It is at least $\ceil{2b/3}$ when the positive
levels in $J$ coincide. Both give full precision at levels one and two.
A unique maximum gives full precision at every depth.
\end{lemma}
\begin{proof}
Call the maximum $w$. Since $2S_j-S_{j-1}\le w$, after $k$ records
we have $s=S_k\le(1-2^{-k})w$. Hence $b\le(2-2^{-k})w$.
Use $k\le n-1$, or at most one for equal positive levels. If $s=0$ the
original test suffices.
\end{proof}

\subsection{Aligning signs and controlling the number of strata}
At each forest prime use Lemma~\ref{lem:orient} on levels $\ge3$, padding
by zero lists, and intersect the resulting partitions. Every included
prime has degree at least two, so there are at most $n-1$ of them.
For chosen pieces write $\sigma_{pj}$ for the local signs. The equations
$\epsilon_j=\lambda_p\sigma_{pj}$ on edges have a solution in signs.
Choose a root sign in each component and propagate along unique paths.
A high-level subsum of order $>p^2$ retains it after adding lower terms.
Otherwise $p^b\le D_0^n p^2$ when $b\ge3$, so even order one suffices
up to a bounded factor. For $p>D_0$ there is no loss. Use
Lemma~\ref{lem:retained} for the low levels and outside the forest.
The resulting exponent at any subset is at least $g_p(b)$ up to bounded
factors at the finitely many small forest primes. Indeed a lost digit at
$b\ge3$ requires $b\in B_p$.

There need be no bound on $q$ in terms of $M$. Suppose $M\ge2$.
For each $J$ it suffices to attain order $\gg_n\min(M,\widehat m_J)$,
where $\widehat m_J=\lcm_{j\in J}\widehat m_j$. If some $p^b\ge M^2$ use
only this prime and set $k=\ceil{\log_p M}$. When $s<k$ the original
order exceeds or equals $M$. Otherwise use the scan starting at $b-k$.
The product of the factors $X_i-\rho_i$ at records and $X_i$ at other
indices of $J$ vanishes modulo $p^k$ with unit top coefficient. Only the
two events $s<k$ and $s\ge k$ were needed.

If there is no such prime multiply $p^{g_p(b)}$ until first reaching $M$
or exhausting the primes. The product of the $p^b$ before any overshoot
is at most $M^2$ since $g_p(b)\ge b/2$. The last factor is below $M^2$.
Splitting according to all the selected $s$ costs at most the divisor
function of an integer $\le M^4$, hence $M^{o(1)}$. To see this, bound
$b+1$ by $p^{\eta b}$ for all sufficiently large primes and use bounded
ratios at the remaining primes. For fixed $n$ this also bounds the number
of strata over all $J$, and $2^{|\mathcal P|}=M^{o(1)}$ for the union
$\mathcal P$ of used primes, including the individually large ones.

\subsection{One polynomial and one length allocation}
Fix a stratum, labels and target. At each $p\in\mathcal P$ the tests are
multiaffine and vanish on the whole fibre, each at a modulus $p^h$,
$h\le2a$. Multiply by $p^{2a-h}$ to preserve the coefficient orders
at modulus $p^{2a}$. Take a linear combination with independent uniform
scalars there and combine all primes coefficientwise by CRT. If no prime
is needed take the zero polynomial modulo two.

At a fixed point, if a test gives order $p^w$ at $J$, condition on all
other scalars. The resulting coefficient is uniform on a coset of a
subgroup of size $p^w$. Take $e_p$ least nonnegative with
$p^{e_p+1}>2^{n+1}$. The probability of order below $p^{w-e_p}$ is at
most $p^{-e_p-1}$, by counting in the smaller subgroup (zero probability
if $w\le e_p$). A union bound over subsets gives success probability at
least $1/2$ at that prime. Independence and averaging give one polynomial
successful for at least $2^{-|\mathcal P|}$ of the fibre. The product
$\prod p^{e_p}$ is bounded in terms of $n$. Thus the successful points
satisfy all required subset tests up to a fixed factor. The polynomial
vanishes on the entire fibre, including the other points.

\begin{lemma}[Allocation]\label{lem:allocate}
For positive integers $a_j$, put $a(J)=\lcm_{j\in J}a_j$. There are real
$1\le L_j\le H_j$ with $\prod_{j\in J}L_j\le a(J)$ for every $J$ and
$\prod H_j/L_j=D(a)$.
\end{lemma}
\begin{proof}
Maximize $\sum\log L_j$ on the compact feasible set. The function
$\log a(J)$ is submodular, being a sum of weighted maxima. Thus the
union of two tight subsets is tight by adding their equalities and
using feasibility on their intersection and union. Each unsaturated
index $L_j<H_j$ lies in a tight subset, since otherwise it could be
increased. Their union $U$ is tight, with $\varnothing$ allowed. Outside
$U$ all lengths equal $H_j$. The loss is $H_U/a(U)$ and every feasible
loss dominates every subset ratio.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:general}]
Allocate for $\widehat m$. Each length product is at most $M$.
Use \eqref{eq:tileplc} on the successful points, multiply by $2^{|\mathcal P|}$
and apply \eqref{eq:labelcs}. Sum the norms over $M^{o(1)}$ strata, square
and recombine the bounded partitions. Minimize over forests. On restrictions
with full precision the same proof gives $D(m)$.
\end{proof}

%% file: sections/patches.tex
\partline{III \quad TWO LISTS AT EVERY MODULUS}
\section{Integral polynomial parametrizations}\label{sec:patch}
A large two-variable fibre with a nonzero local gradient need not be
small by itself. We first extract polynomial pieces, then compare the
leading coefficients of a piece using a second, smaller box.
We give a common derivation of the one-pole step from the integral
consequence of Theorem~\ref{th:path}. This replaces a separate relative
positivity argument in the two-list draft.

\begin{lemma}[Rational parameters]\label{lem:rational}
Assume \V. Fix $\gamma,\alpha>0$ and a degree bound. Let $N\to\infty$,
$LK\le N^{1-\gamma}$. Suppose at least $N^\alpha$ points of
$[1,L]\times[1,K]$ satisfy a polynomial congruence of the prescribed
degree modulo $N$, with nonzero gradient modulo every $p\mid N$ at each
point. Along a subsequence at least $N^{\alpha/2}$ points have the form
$(P(\tau),R(\tau))$ with distinct rational $\tau$. The degrees are
bounded and all coefficient and parameter heights are $O(\log N)$.
\end{lemma}
\begin{proof}
Decrease $\gamma$ if necessary so $\gamma<1/2$.
Use the universal equation $G_z(x)$ with $k$ coefficients on
$(\PP^1)^{k+2l}$, with all coordinate infinities as boundary. On the
finite chart with nonzero site gradients the $l$ equations
$G_z(x_i)=0$ cut out a smooth centre of codimension $l$ by their disjoint
site columns. Blow up its closure and resolve preserving the chart of the
ordinary blowup. Lemma~\ref{lem:local} applied to its exceptional divisor
over the gradient open gives exceptional height at least
$\log N-O_l(1)$ for the prescribed tuples with integral coefficient lifts
of size at most $CN$. We may work on an inverse chart avoiding the centre
over $\Q$. The downstairs log canonical height is minus the sum of the
coordinate heights up to $O_l(1)$. On the inverse chart a fixed ample height
upstairs is controlled by that sum. Apply \V\ with sufficiently small error,
Lemma~\ref{lem:integral} and Lemma~\ref{lem:log}. On a fixed dense open,
\[
 (l-1)\log N\le (1+\gamma/4)(l\log(LK)+k\log N)+O_{l,C}(1).
\]
Choose $l>4(k+1)/\gamma$. This is impossible eventually. Take a principal
open within the fixed open, defined by a nonzero polynomial of degree
$D_0'$. If no nonzero polynomial of degree $\le D_0'$ vanishes on the
sites, evaluation there is injective at that degree. Tensor with evaluations
on $D_0'+1$ consecutive lifts per coefficient, choosing $C$ now. This
reaches the forbidden open. Hence there is bounded-degree support.

Choose a geometric irreducible plane component carrying a fixed fraction
of the sites. A distinct conjugate would contain the same rational sites,
contrary to Bézout. The component is defined over $\Q$. Pass to constant
degree $d$. The evaluation matrix through degree $d$ has one-dimensional
kernel eventually by Bézout, and maximal minors give its projective
equation height $O(\log N)$.

\lead{One pole}
Use the integral consequence in Section~\ref{sec:apps} for the degree-$d$
simplex, with $\ep<\alpha/2$. Since $LK\le N$, some retained point admits
a nonconstant polynomial path in this component. The path lifts to a
surjective morphism from $\PP^1$ to the smooth projective normalization.
In characteristic zero Riemann--Hurwitz forces genus zero. All points over
infinity must come from the single missing source point. There is at least
one pole because some coordinate varies. Thus there is exactly one geometric
point over infinity.

\lead{Uniform heights}
It remains to choose the parameters uniformly. Take a minimal closed
base over $\Q$ in the projective coefficient space containing infinitely
many terms as in Section~\ref{sec:sites}. The generic curve is geometrically
integral, since reducible forms are a closed set by the projective
multiplication maps. Normalize its projective closure and spread the
smooth projective curve, coordinate maps, finite birational map and
isomorphism on a dense affine chart over a smooth base open. The reduced
inverse image of infinity spreads to a finite étale divisor after shrinking
in characteristic zero. More explicitly, spread the equality of each
pole divisor with the indicated sum of generic boundary components with
multiplicities and discard vertical discrepancies. The normalization map
remains finite and generically an isomorphism on the fibres after shrinking
by finite presentation and properness. Smoothness, geometric integrality
and constancy of genus hold there as well. The retained terms eventually
lie in this open. Thus the generic normalization has genus zero and the
boundary has degree one, by the preceding paragraph.

The unique point is rational over the function field. Riemann--Roch gives
a degree-one parameter having just this pole. Both coordinates are
polynomials in it. Spread these fixed formulas and the rational inverse
over a smaller open. The omitted part of the affine curve costs only a
bounded number of sites by Bézout. Evaluating the fixed rational formulas
in the equation coefficients and sites now bounds the coefficient and
parameter heights by $O(\log N)$. Distinct points give distinct parameters.
The fixed positive fraction minus bounded losses suffices.
\end{proof}

\input{sections/parameters}

\lead{Preparing local tests}
For the next step, any test $|F|_p\le B$ with $B>0$ and $F\in\Q_p[x,y]$
can be made integral. Choose $k\in\Z$ with $p^k\le B<p^{k+1}$ and an
integer $m\ge\max(k,0)$ with $p^mF$ integral at $p$. Lift its coefficients
modulo $p^{m-k}$ to ordinary integers without increasing the degree.
Vanishing of the lift modulo $p^{m-k}$ is equivalent to the test by
discreteness. This works both at integral sites and coefficient by
coefficient after substitution of integral polynomials.

\Needspace{12\baselineskip}
\subsection{Integral patches and rational values}
\begin{lemma}[Integral patches]\label{lem:patch}
Under the hypotheses of Lemma~\ref{lem:rational}, allow translated
intervals and a bounded number of extra bounded-degree polynomial
valuation tests at each $p\mid N$, with coefficients in $\Q_p$, valid at
all selected points. For all sufficiently large $N$, at least $N^{\alpha/4}$
points can be written
\[
 x=x_0+U(T),\qquad y=y_0+V(T)
\]
on distinct integer parameters including zero. The polynomials $U,V$
are integral, vanish at zero, have degrees at most a fixed $D$ and
coefficients bounded by $C_D L,C_D K$, respectively. All tests and the
original congruence hold coefficientwise to their indicated precision.
\end{lemma}
\begin{proof}
Translate first. It suffices to construct such a piece on a subsequence
of every sequence. Otherwise choose failures with the allowed degree and
coefficient constants tending to infinity. Apply Lemma~\ref{lem:rational}.

Clear both coordinate denominators with $M\le N^{O(1)}$. Let $a$ be
the absolute leading coefficient of a nonconstant cleared coordinate.
For each retained integer value $z$ the corresponding rational parameter
is a root of this integral polynomial minus $Mz$. The rational root
theorem shows that $a\tau$ is integral. With these new nodes the common
denominator divides $Ma^D\le N^{O(1)}$. This uses only the coefficient
heights. Write $P,R$ for the reparametrized coordinates.

\lead{A common interpolation estimate}
For $d+1$ distinct nodes $S$ choose $x$ minimizing
$\Delta_x=\prod_{j\in S\setminus\{x\}}|x-j|$, using either the ordinary
or a finite absolute value. Let $r$ be the least distance from $x$ to
another node. For $F$ of degree $\le d$ with $|F(j)|\le B$ on $S$,
consider $F(b+uT)$ where $|b-x|,|u|\le r$ at a finite place, or
$b=x$, $|u|\le r$ at the real place. In the Lagrange term at $i$ the
numerator factors are $b-j+uT$ for $j\ne i$. Their coefficient maxima
have product at most $\Delta_x$. Indeed each costs at most $|x-j|$
when $j\ne x$, and if $i\ne x$ the factor at $x$ costs at most
$r\le|x-i|$. The denominator is $\Delta_i\ge\Delta_x$ in absolute value.
Every coefficient is thus at most $B$ at a finite place by ultrametricity,
and at most $(d+1)2^d B$ at the real place by expansion.

\lead{Finite places}
For each substituted test $|F|\le B$ of degree at most $d\ge1$,
join two nodes if the coefficient bound $B$ holds for every such
rescaling inside their smallest closed $p$-adic disc. This is an
equivalence relation by nesting of intersecting discs. More than $d$
classes would give $d+1$ representatives. The minimizing node and its
nearest neighbour are joined by the interpolation estimate, a contradiction.
Apply this to the congruence and the extra tests at $p\mid N$, and to
integrality of both coordinates at $p\mid Ma$. Keep a largest class at
each step. The total loss is $N^{o(1)}$ by the divisor bound.

\lead{One step for all places}
Choose a real minimizing node $x$ on any $D+1$ remaining nodes and put
$\lambda=\gcd_j(j-x)$ over the whole retained set. Write $j=x+\lambda T$.
All $T$ are integral and include zero. At each selected prime $|\lambda|_p$
is the largest distance from $x$ to a retained node. Hence all local
tests hold coefficientwise. The other primes already have integral
coefficients, so the changes from the base point are integral polynomials.
At the real place $\lambda$ is at most the least nonzero distance from
$x$ to another node. Apply the estimate to $P-P(x)$ and $R-R(x)$ with
$B=L,K$ respectively. Translating back changes only the base point.
\end{proof}

\begin{lemma}[Rational values]\label{lem:ratios}
Assume \V. Fix coprime $b,c\ge1$ and $\eta>0$. For $XY\le N^{1-\eta}$
and a unit $\lambda\bmod N$, the pairs with $0<|u|\le X$, $0<|v|\le Y$,
$(uv,N)=1$ and $u^b=\lambda v^c\bmod N$ give only $N^{o(1)}$ rational
values $u^b/v^c$.
\end{lemma}
\begin{proof}
Otherwise take one pair per distinct value in a power-sized set. Fix signs,
adjusting the class. At least one partial derivative is a unit at each
prime since $(b,c)=1$. Apply Lemma~\ref{lem:patch} to get full polynomials
$P,R$ of coefficient sizes $O(X),O(Y)$. From $P^b=\lambda R^c\bmod N$
differentiate and multiply by $PR$ to get
$P^b(bP'R-cPR')=0\bmod N$. The constant term of $P$ is a unit, so cancel
in formal power series. Each coefficient of the bracket is $O(XY)=o(N)$,
hence zero over $\Z$. Thus $P^b/R^c$ is constant over $\Q$, contradicting
distinctness. Counting pairs instead would fail even on $u^2=v$.
\end{proof}

%% file: sections/parameters.tex
\subsection{Uniform parameters by polynomial descent}\label{sec:descent}
Here is the alternative argument used in the formalization of
Lemma~\ref{lem:rational}. It proves a uniform version for all sufficiently
large $N$. Its two inputs are the path estimate for rectangular supports
in two variables and the height inequality for the smooth incidence in
the first paragraph of that proof.

\lead{The precise height input}
Allow every monomial of bidegree at most $(d,d)$, so $k=(d+1)^2$.
For an integer $a$ put $h(a)=\log\max(1,|a|)$. For each $l\ge3$ and
$\delta>0$, take a nonzero polynomial $\Psi$ in the coefficients $z$
and the $l$ sites, and a constant $C$. Off its zero set, for the smooth
solutions modulo $N$ as above, the input is
\[
 (l-1)\log N\le (1+\delta)
 \left(\sum_j h(z_j)+\sum_{i=1}^l(h(x_i)+h(y_i))\right)+C .
\]
The fixed-pair argument above gives this form before imposing the box
bounds. One may first take a smaller rational error. Translate the box
to $[1,L]\times[1,K]$, shifting the equation as well. Put
$\delta=\gamma/2$ and choose $l$ so that
$(1+\delta)(k+l(1-\gamma))+1\le l-1$. If $D$ bounds the degrees of
the restrictions of $\Psi$ to a coefficient line or a site plane,
each coefficient has $D+1$ distinct lifts of size at most $(D+1)N$.
If the sites satisfy no nonzero equation of bidegree at most $(D,D)$,
start at any point where $\Psi\ne0$ and replace one coefficient or
one site at a time, retaining nonvanishing. Each replacement exists
by the degree bound. This gives $\log N\le (1+\delta)k\log(D+1)+C$,
which is impossible for large $N$. Thus the sites lie on a curve of
bounded bidegree. Its coefficient heights will play no role.

\lead{A field encoding the height budget}
Suppose uniformity fails. For each $n$ take $N_n\ge\max(2,n)$ and a
counterexample $E_n$ of at least $N_n^\alpha$ sites. Forbid a
parametrization of at least $N_n^{\alpha/2}$ sites by two rational
polynomials of degree at most $n$, with positive common denominator
and absolute integral numerator coefficients at most $N_n^n$, and
with every rational parameter a quotient of integers of absolute
value at most $N_n^n$.

Fix a free ultrafilter $\mathcal U$ on the indices. Identify sequences
agreeing on a set in $\mathcal U$ and call such a set large. The
resulting ring of sequences in $\overline{\Q}$ is a field, by inverting
term by term where nonzero. Let $k_0$ be its subfield of rational
sequences whose numerators and denominators have size $N_n^{O(1)}$ on
a large set. We may clear finitely many such denominators at once
without leaving this size range. All equations of bounded degree
transfer by taking coefficients, because each identity tests only
finitely many equalities.

Take a second ultrafilter $\mathcal W$ on sequences of sites
$(x_n,y_n)\in E_n$ for $\mathcal U$-large $n$. Require it to avoid each
family $T_n$ of size $O(N_n^{\alpha/2})$ in the sense that a generic
sequence lies outside $T_n$ for $\mathcal U$-large $n$. This is possible
since any finite union of such families still leaves a choice at each
sufficiently large index. Thus a property holding for $\mathcal W$-generic
sequences on $\mathcal U$-large indices holds at at least $N_n^{\alpha/2}$
sites for $\mathcal U$-large $n$. Otherwise use its own solution sets as
$T_n$ on the large set of contrary indices and the empty set elsewhere.

\lead{A moving path}
Write $x,y\in k_0$ for the coordinates of a sequence. If $x$ is
generically constant use $y$ as parameter. Otherwise $x$ generically
avoids every fixed finite set. A nonzero relation $F(x,y)=0$ holds
generically, by taking the supporting equations coefficientwise.
Initially its coefficients may lie in the larger field. Apply a
$k_0$-linear functional detecting one nonzero coefficient to obtain
a relation over $k_0$. Minimize the $Y$-degree among such relations.
It is positive. The same projection argument shows that this minimum
cannot decrease over $k_1=\overline{k_0}$.

Clear $F$ to integer polynomials $F_n$ of uniformly bounded bidegree.
The leading coefficient in $Y$ evaluated at $x$ is generically nonzero.
Hence at least $N_n^{\alpha/2}$ sites satisfy the equation and this
nonvanishing condition for $\mathcal U$-large $n$. The integral path
test with exponent $\alpha/4$ gives a nonconstant path of uniformly
bounded degree through one such site, since $LK\le N_n$. Its first
coordinate must move. Otherwise the second coordinate satisfies a
nonzero univariate equation. Taking coefficients gives a path on $F$
over the larger field, still moving in the first coordinate. Adjoin to
$k_0$ the finitely many path coefficients and the inverse of a nonzero
positive-degree coefficient of the first coordinate. A maximal ideal
has finite residue extension by Zariski's lemma. Embedding it in $k_1$
gives a path $(u,v)$ over $k_1$ with $u$ nonconstant.

The generic sites and the path now have the same polynomial relations
over $k_1$. To see this, both kernels are prime, avoid nonzero elements
of $k_1[X]$ and contain $F$. Over $k_1(X)$ each becomes a nonzero prime
ideal of $k_1(X)[Y]$. Minimality makes $F$ a generator of the first,
hence irreducible there. Both ideals therefore coincide and contraction
proves the claim. Equivalently one can use division in $Y$ after clearing
powers of the leading coefficient.

\lead{The polynomial parameter}
The field $k_1(u,v)\subset k_1(T)$ has a polynomial generator $r$ and
$u=p(r),v=q(r)$ with $p,q$ polynomials. Here is a short justification.
Let $M(Z)$ be the monic minimal polynomial of $T$ over $k_1(u,v)$, of
degree $e$. It divides $u(Z)-u(T)$, and its coefficients are integral
over $k_1[T]$, hence polynomials in $T$. The quotient also has polynomial
coefficients. The total degree and the $Z$-degree of the product agree,
so they agree for each factor. Some coefficient $r(T)$ of $M$ is
nonconstant, of degree at most $e$. Since $[k_1(T):k_1(r)]=\deg r$,
the tower law gives equality and $k_1(r)=k_1(u,v)$. The degree formula
follows from independence of $1,T,\ldots,T^{\deg r-1}$ over $k_1(r)$
by distinct leading degrees after clearing denominators. A reduced
rational function of $r$ which is a polynomial in $T$ has constant
denominator, by B\'ezout after composition. This proves the assertion.

\lead{Descent and the finite conclusion}
Write $r=A(u,v)/B(u,v)$ with $B(u,v)\ne0$. Equality of the kernels
shows that generically $t=A(x,y)/B(x,y)$ satisfies $p(t)=x,q(t)=y$.
These parameters take infinitely many values. For every automorphism
$\sigma$ of $k_1/k_0$, the rational function
$H=A^\sigma(p,q)/B^\sigma(p,q)$ takes $t$ to $\sigma t$ on all such
sites. Thus $p^\sigma(H)=p$ identically. Since $p$ is nonconstant,
$H$ is integral over $k_1[T]$, hence polynomial, and comparison of
degrees makes it affine. Fix two distinct parameters $a,b$. The ratio
$(t-a)/(b-a)$ is fixed by every $\sigma$ and belongs to $k_0$. The
reparametrized coordinate polynomials also descend to $k_0$, by
evaluation on infinitely many of these parameters.

Clear their coefficients together. Each generic site sequence has a
rational parameter of height $O(\log N_n)$, with a constant allowed to
depend on the sequence. The growing bound $N_n^n$ therefore suffices on
a large set for each sequence. The defining property of $\mathcal W$
now gives the forbidden number of sites within the same finite bounds.
Distinct sites have distinct parameters. This contradiction proves
uniformity.

%% file: sections/pairs.tex
\nextsection
\section{Two readings of a collision}\label{sec:pairs}
\begin{theorem}[Two mixed conductors]\label{th:pair}
Assume \V. For all moduli, coefficients and translated intervals of
lengths $H,K$,
\[
 \frac1q\sum_{u\bmod q}|S_1(u)S_2(u)|^2
 \ll_\ep(HK)^\ep
 \max\{1,H/m_1,K/m_2,HK/Q\}\norm{w_1}_2^2\norm{w_2}_2^2 .
\]
\end{theorem}
We use $z(x)=c_1/x$, $w(y)=c_2/y$ for the phases. Reduce the modulus
to $Q=\lcm(m_1,m_2)$ as in Section~\ref{sec:fourier}. At every prime
one coefficient is a unit. After taking absolute values the same
collision has two descriptions
\begin{equation}\label{eq:two}
 t_+=z(x)+w(y)=z(x')+w(y'),\qquad
 t_-=z(x)-w(y')=z(x')-w(y).
\end{equation}
Recording information from both before choosing one target is what
allows the two conductors and interval lengths to be unrelated.

\subsection{Size reductions}
By Lemma~\ref{lem:allocate} tile to $H\le m_1$, $K\le m_2$, $M=HK\le Q$
at the cost of the displayed maximum times an absolute constant. Reuse
the lengths on a tile. The case $M=1$ is immediate. Let $g_i=(c_i,Q)$,
which are relatively prime. The first inputs agree modulo $g_2$ and the
second modulo $g_1$. If $g_2\ge H$ or $g_1\ge K$, one pair coincides and
so does the other by inversion modulo its order.

If a prime $\ell\mid Q$ exceeds $M^{12}$ then both coefficients are units
there in the remaining case. Split the second list into two by representatives
of opposite phase pairs modulo $\ell$. On either piece $w(y)+w(y')\ne0$
there, so one target in \eqref{eq:two} is nonzero modulo $\ell$.
At such a target, translate the box to start at one. The equation modulo
$\ell$ is $XY+bX+cY+d=0$ with $bc-d\ne0$. Any three distinct points
are noncollinear since a line meets this hyperbola in at most two points.
If there are three, solve on them for the coefficients by determinants.
The common denominator $A$ and numerators $B,C,D$ are integers of
magnitude at most $6M^3$ with $A\ne0\bmod\ell$. The integer
$AXY+BX+CY+D$ has magnitude at most $24M^4<\ell$, so it vanishes
exactly. Then $(AX+C)(AY+B)=BC-AD\ne0$ gives $M^{o(1)}$ points by the
divisor bound. Use Cauchy--Schwarz on fibres and sum over the two readings.

Otherwise start with $g_1g_2<M$ and multiply by prime factors from
$Q/(g_1g_2)$ until reaching $M$. The divisor $Q_0$ obtained satisfies
$M\le Q_0\le M^{13}$. The orders $Q_0/g_i$ still dominate the respective
lengths. Reduce collisions to $Q_0$ and call it $Q$. For fixed
$0<\gamma<1/4$ one more tiling costs $O(Q^\gamma)$ and gives
\begin{equation}\label{eq:pairtile}
 HK\le Q^{1-\gamma},\qquad H\le m_1,\qquad K\le m_2 .
\end{equation}
The bound $Q\le M^{13}$ refers to the volume before this last tiling.

\lead{A shorter reduction using Theorem~\ref{th:power}}
One can instead choose a divisor $R\ge M$ of $Q$ with $R$ prime or
$R\le M^2$. Take any prime factor above $M$ if one exists. Otherwise
multiply prime factors with repetition up to the first crossing of $M$.
Since $(R,c_1)\le g_1<K$ and $(R,c_2)\le g_2<H$, both reduced orders
still dominate the lengths. Project collisions to $R$ after taking
absolute values. At a prime the sharp estimate of
Theorem~\ref{th:power} has scale one. In the other case apply
\eqref{eq:pairtile} with $R$ in place of $Q$. Thus the subsequent
argument can use $M^2$ in place of $M^{13}$.

\subsection{The four residue classes}
Call $p^a\parallel Q$ tied if both coefficients are units at $p$.
At every odd tie use the two-piece partition of opposite phases just
described. At a tied two of exponent at least two split by the second
phase modulo four. The cost is $Q^{o(1)}$. Split collisions according to
$s_p=v_{p,a}(t_+)$ and $r_p=v_{p,a}(t_-)$, also at subpower cost. At an
untied prime both vanish. At an odd tie at least one vanishes, and at two
the smaller is at most one, by the difference of the targets. Exchange
$y,y'$ and negate $c_2$ if needed so that
\begin{equation}\label{eq:pairorientation}
 \sum_p s_p\log p\le\sum_p r_p\log p,\qquad
 \sum_p\min(s_p,r_p)\log p\le\log 2 .
\end{equation}
Assign each tie to a sign attaining $h_p^0=\max(s_p,r_p)$. The plus
classes match $x$ to $y$ and $x'$ to $y'$ modulo $p^{h_p^0}$. The minus
classes match $x$ to $y'$ and $x'$ to $y$. The matches are bijections
$y=\mp(c_2/c_1)x$ in the respective rings. Combine labels by CRT and
relabel the second classes accordingly.

Write $A_{ij},B_{ij}$ for the two restricted weight norms with plus label
$i$ and minus label $j$. A bound by the four norms on fixed classes
recombines since
\begin{equation}\label{eq:rectangle}
 \sum_{i,i',j,j'} A_{ij}B_{ij'}A_{i'j'}B_{i'j}
 =\operatorname{tr}((AB^\top)^2)
 \le\norm{AB^\top}_F^2\le\norm A_F^2\norm B_F^2 .
\end{equation}
These are Cauchy--Schwarz with the transpose and on rows, respectively.
Here $\norm{\cdot}_F$ is the Frobenius norm.

\begin{proposition}[A single restricted profile]\label{prop:profile}
Under \V, \eqref{eq:pairtile} and \eqref{eq:pairorientation}, fix classes
of both inputs modulo $p^{h_p}$ at ties, $h_p^0\le h_p\le a$, taking
$h_p=0$ elsewhere. On any subset $E$ of these pairs with the prescribed
plus depths $s_p$ put
\[
 P_E(t)=\sum_{(x,y)\in E,\ z(x)+w(y)=t} b_1(x)b_2(y).
\]
Then $\norm{P_E}_2\le Q^{o(1)}\norm{b_1}_2\norm{b_2}_2$ for fixed $\gamma$.
\end{proposition}
Indeed this suffices for the theorem. Discard the remaining minus
conditions on fixed classes and take the inner product of the two plus
profiles. Apply Cauchy--Schwarz, \eqref{eq:rectangle} and the proposition.
Choose $\gamma$ sufficiently small in terms of $\ep$ before using
$Q\le M^{13}$. The minus depths remain as fixed numerical data throughout
the refinement.

\subsection{A local differential estimate}
Normalize $v=v_p$ by $v(p)=1$, including on algebraic extensions, and
write $\langle z\rangle_p=p^{-v(z)}z$ for the unit part of $z\in\Q_p^\times$.
Fix positive integers $m,n$ and put $d=(m,n)$, $b=n/d$, $c=m/d$.
For $F,G\in\Z_p[T]$ of degrees $m,n$ with constant coefficient one write
$f_i,g_j$ for the coefficients and $H=FG=\sum h_kT^k$. Define
\[
 i_0=\min_{i,j>0}\{v(f_i),v(g_j)\},\quad j_0=\min_{k>0}v(h_k),\quad
 \rho=i_0+j_0-v(f_mg_n).
\]
\begin{lemma}[Leading ratio]\label{lem:leading}
There are $C_{m,n}$ and nonnegative integers $e_p=e_p(m,n)$,
zero outside finitely many primes, such that for $\rho\ge k+e_p$,
$k\ge1$, the unit part of $f_m^b/g_n^c$ belongs to at most $C_{m,n}$
classes modulo $p^k$, depending only on $m,n,p,k$.
\end{lemma}
\begin{proof}
Work first with independent coefficients over $\Q$. Let
$I=(f_i,g_j:i,j>0)$, $J=(h_k:k>0)$, $L=(f_m^b,g_n^c)$,
$h_*=f_mg_n$ and $R=f_m^b/g_n^c$. Use $\mathrm d$ on coefficient
space and primes for $T$-derivatives. Direct extraction and the product
rule give
\begin{align}
 d\,h_*\,\mathrm d\log R
 &=[T^{m+n}](TG'\,\mathrm dF-TF'\,\mathrm dG)\nonumber\\
 &=[T^{m+n}]\frac{TH'\,\mathrm dF-TF'\,\mathrm dH}{F}.
 \label{eq:logid}
\end{align}
The first coefficient is $ng_n\,\mathrm df_m-mf_m\,\mathrm dg_n$,
and the inverse series of $F$ has polynomial coefficients.

Principalize $I,J,L$ over affine coefficient space by a smooth projective
modification, with normal crossings including the zero set of $h_*$,
unchanged where $h_*\ne0$. One may principalize their product with
$(h_*)$, since factors of an invertible product are invertible locally.
At a geometric prime divisor $E$ with parameter $z$, the differential of
a regular function of order $t$ is divisible by $z^t$ in the basis allowing
$\mathrm dz/z$ and ordinary tangential differentials. Hence
$\mathrm d\log R$ has order at least
$l_E=\ord_E I+\ord_E J-\ord_E h_*$ by \eqref{eq:logid}.
If $l_E>0$, the logarithmic residue forces $\ord_E R=0$, and tangential
differentiation forces $R|_E$ to be an algebraic constant $\xi_E\ne0$
in characteristic zero. In fact $\ord_E(R-\xi_E)\ge l_E$. If the
difference has finite order $k'>0$, its leading unit times $k'$ is
nonzero in the coefficient of $\mathrm dz/z$ at order $k'$.

The distinct constants form a finite Galois-stable set $\Xi$ of size $w$.
Set $W_*(X,Y)=\prod_{\xi\in\Xi}(X-\xi Y)\in\Q[X,Y]$. On the modification,
\[
 h_*W_*(f_m^b,g_n^c)\in IJL^w\cO .
\]
Each factor contributes at least the order of $L$. At $l_E>0$ the two
entries have equal order and the corresponding factor contributes the
extra $l_E$. Normality permits checking membership in an invertible ideal
at divisors. Spread a projective model over the affine integral base and
clear denominators on a finite affine cover by one integer $C\ne0$.
An integral $p$-adic coefficient vector with $h_*\ne0$ lifts by properness,
first using the generic isomorphism. Dividing out $g_n^c$ in each factor
yields
\begin{equation}\label{eq:xival}
 \sum_{\xi\in\Xi}\big(v(R-\xi)-\min(v(R),0)\big)\ge \rho-v_p(C).
\end{equation}

Fix an embedding into $\overline{\Q}_p$. Bound the absolute valuations of
the constants and of their nonzero differences by an integer $B_p\ge0$,
zero at almost all primes. If $|v(R)|>B_p$ each summand is at most $B_p$.
Otherwise at most one exceeds $2B_p$, by ultrametricity. If the sum
exceeds $2wB_p$, some $\xi$ therefore satisfies
$v(R/\xi-1)\ge\rho-v_p(C)-(2w+2)B_p$. Take
$e_p=v_p(C)+(2w+2)B_p$. Values associated with the same constant agree
in valuation and in unit part modulo $p^k$. For $\Xi=\varnothing$,
\eqref{eq:xival} already bounds $\rho$.
\end{proof}

\lead{Sharpness of the local loss}
For $s\ge1$, $0\le\delta<s$, $z=p^{2s}$ take $F=1-zT$,
$G=\sum_{j=0}^{n-1}(zT)^j+(1+\lambda p^{2s-\delta})(zT)^n$ for a unit
$\lambda$. The two nonconstant terms of $FG$ have orders $2s(n+1)-\delta$
and $2s(n+1)$. Hence $\rho=2s-\delta$ and the ratio is
$(-1)^n/(1+\lambda p^{2s-\delta})$. At precision $\rho+j$ it takes
$\varphi(p^j)$ values as $\lambda$ varies. Taking $\delta=s-1$ at a fixed
prime prevents reducing the coefficient of the subtracted excess by a
fixed positive amount.

\subsection{A rectangle of leading coefficients}
\begin{proof}[Proof of Proposition~\ref{prop:profile}]
Fix $\zeta>0$. In each fibre with at least $Q^\zeta$ points apply
Lemma~\ref{lem:patch} to $c_1y+c_2x-txy$ with the input residue tests.
At a solution the gradient is $(-c_1y/x,-c_2x/y)$ modulo each prime
power and is nonzero modulo each prime. Remove the patch and repeat
until fewer than $Q^\zeta$ points remain. Equivalently, retain each point
which is the parameter zero of some such patch. If the points left out
form a large fibre, extraction on them supplies a missing parameter zero.
We count groups by common data, independently of the number of patches.

At a base point $(x_0,y_0)$ put $A=c_2-ty_0$, $B=c_1-tx_0$.
On a patch the changes satisfy coefficientwise
\begin{equation}\label{eq:uv}
 AU+BV-tUV=0\bmod p^a,\qquad U,V\in p^{h_p}\Z_p[T].
\end{equation}
Both vary because fixing either input determines the other on
\eqref{eq:pairtile}. Denote degrees and leading coefficients by $m,n$
and $u,v$. Use $b,c$ of Lemma~\ref{lem:leading}, and write
\[
 \alpha_p=v_{p,a}(u),\quad \beta_p=v_{p,a}(v),\quad
 \delta_p=\alpha_p+\beta_p-(a-s_p)\ge0 .
\]
The inequality is the top coefficient of \eqref{eq:uv}, and
$\alpha_p,\beta_p\ge h_p$. At a tie write $s=s_p$, $h=h_p$. If $s<a$,
recenter at any retained point $(x,y)$ by integer translation of the
parameter and take $t=c_1/x+c_2/y$ exactly in $\Q_p$. The new $A,B$ are
$-c_1y/x,-c_2x/y$ and are units. Use
\[
 F=1-tU/B,\quad G=1-tV/A,\qquad FG=1-\frac{t}{AB}(AU+BV-tUV).
\]
Then $i_0\ge s+h$, $j_0\ge a+s$. When $s+h-\delta_p>0$ neither leading
valuation is capped, since capping forces their sum to be at least $a+h$.
Thus $\rho\ge s+h-\delta_p$. Set $e=b-c$, $J=b+c$ and
\[
 \Psi_p(x,y)=\left(\frac{c_1/x+c_2/y}{p^s}\right)^e(y/x)^J,\qquad
 k_p=(s+h-\delta_p-e_p)^+ .
\]
Direct division shows
\begin{equation}\label{eq:psi}
 \langle f_m^b/g_n^c\rangle_p
 =c_1^c c_2^{-b}\Psi_p(x,y)\langle u^b/v^c\rangle_p .
\end{equation}
By Lemma~\ref{lem:leading} the right side has boundedly many classes
modulo $p^{k_p}$, uniformly in the target. A zero precision is vacuous.
When $s=a$ we have $h=a$, $\delta_p=2a$ and need no assertion.

Group the points by $m,n$ and all $\alpha_p,\beta_p$. This costs
$Q^{o(1)}$ by bounded degrees and the divisor bound. Put
$D_1=\prod p^{\alpha_p}$, $D_2=\prod p^{\beta_p}$,
$u'=u/D_1$, $v'=v/D_2$. These nonzero integers lie in a rectangle of
bounds $X=C_D H/D_1$, $Y=C_D K/D_2$. In a nonempty group
\begin{equation}\label{eq:area}
 1\le XY\le C_D^2 Q^{-\gamma}\prod_p p^{s_p-\delta_p}.
\end{equation}
Keep the negative exponents. Form
$N=\prod_p p^{g_p}$ with $g_p=(r_p-s_p-\delta_p-e_p)^+$.
If $g_p>0$ we have a tie, $s_p<a$, $g_p\le k_p$ and both valuations
are uncapped. The given classes fix $\Psi_p$ modulo $p^{h_p-s_p}$,
enough for $g_p$. Removing the fixed unit part of $D_1^b/D_2^c$ in
\eqref{eq:psi} gives only $O_D(1)$ unit classes for $(u')^b/(v')^c$
modulo $p^{g_p}$. Combine them at cost $Q^{o(1)}$. By
\eqref{eq:pairorientation},
\begin{align*}
 \sum_p(s_p-\delta_p)\log p
 &\le\sum_p(r_p-\delta_p)\log p\\
 &\le\log N+\sum_p(\min(s_p,r_p)+e_p)\log p\le\log N+O_D(1).
\end{align*}
The second line uses $r_p-\delta_p\le g_p+\min(s_p,r_p)+e_p$.
Consequently $1\le XY\ll_D NQ^{-\gamma}$ and, as $N\le Q$,
$XY\le N^{1-\gamma/2}$ for large $Q$.
Lemma~\ref{lem:ratios} now leaves only $Q^{o(1)}$ exact rational values
$\Lambda=u^b/v^c$. In equal degrees this step is just the vanishing
of the cross determinant, divisible by $N$ and bounded by $2XY<N$.

\lead{Gaining input digits}
Fix $\Lambda$. At each tie with $k=k_p>h=h_p$, \eqref{eq:psi} prescribes
$\Psi_p\bmod p^k$ up to boundedly many choices. Sort individual points
accordingly, at combined cost $Q^{o(1)}$. Here $s>\delta_p$ and
$k\le a+h-\alpha_p-\beta_p\le a-h$. The bipartite graph of possible
input classes modulo $p^k$ has bounded degree on both sides if $e=0$
or $s>v_p(e)$ for $e\ne0$.

For $e=0$ use the at most $2J$ unit roots of a prescribed $J$th power at
$p^k$, by the structure of the unit group. Otherwise put
$T_i=(c_1/x_i+c_2/y_i)/p^s$ at actual points. Since $y_i/x_i$ is fixed
modulo $p$, there are at most $|e|$ choices of $T_i\bmod p$. At two
subdivide also modulo four. Within a class, take $x_1=x_2\bmod p^k$.
If $j=v_p(y_1-y_2)<k$ then $j\ge h$ and
\[
 v_p(T_1/T_2-1)=j-s,\qquad
 v_p((y_1/x_1)/(y_2/x_2)-1)=j .
\]
The first valuation is positive, at least two at $p=2$. For such a unit
$z$ the binomial expansion gives $v_p(z^e-1)=v_p(z-1)+v_p(e)$, also for
negative $e$ by inversion. Hence the first factor in the quotient of
$\Psi_p$ values differs from one to order $j-s+v_p(e)<j$, the other
to order at least $j$. This contradicts agreement modulo $p^k$.
Exchange the inputs for the other degree bound. This argument uses
actual points, since their residues at precision $k$ need not determine
$T_i$ to that precision.

Increase $h_p$ to $k_p$ wherever the degree bound applies and $k_p>h_p$,
otherwise retain it. Skipping $s_p\le v_p(e)$ for $e\ne0$ costs at most
$\log|e|$ since each gain is at most $s_p$. With
$W(h)=\sum h_p\log p$ we have by \eqref{eq:area}
\begin{equation}\label{eq:iterate}
 W(h')-W(h)\ge\sum_p(s_p-\delta_p)\log p-O_D(1)
 \ge\gamma\log Q-O_D(1)\ge(\gamma/2)\log Q .
\end{equation}
The untied summands are nonpositive. The product graph of the refined
classes has maximum degree $\Delta=O_D(1)^{\omega(Q)}=Q^{o(1)}$.

\lead{Integer form of the budgets}
Write $S=\prod p^{s_p}$, $R=\prod p^{r_p}$ and $D_0=SD_1D_2/Q$.
The top coefficient makes $D_0$ an integer. Let $C$ be a fixed positive
multiple of $\prod p^{e_p}$ and of $|e|\prod p^{e_p}$ when $e\ne0$.
One may reduce the quotient modulus and the factor of growth to
\[
 N_0=\frac{R}{(R,SD_0 C)},\qquad G=\frac{Q}{(Q,D_1D_2 C)} .
\]
Their exponents are $(r_p-s_p-\delta_p-v_p(C))^+$ and
$(s_p-\delta_p-v_p(C))^+$. Since $(S,R)\mid 2$, we have
$S\le R\le 2N_0 D_0 C$. Hence $Q\le 2CN_0D_1D_2$ and also
$Q\le CGD_1D_2$. These give $XY\ll_D N_0 Q^{-\gamma}$ and
$G\gg_D Q^\gamma$ directly, including primes where the excess exceeds
the target depth.

\lead{Termination}
For an edge set of maximum degree $\Delta$ on both sides, Cauchy--Schwarz
on the edges gives
$\sum_{(i,j)}\norm{b_{1,i}}_2\norm{b_{2,j}}_2
 \le\Delta\norm{b_1}_2\norm{b_2}_2$
for the disjoint restrictions. Apply the triangle inequality on the
profile over groups and then edges. Each edge poses the same problem
with refined classes and the original numerical $s_p,r_p$. The discarded
points cost at most $Q^{\zeta/2}$ times the product of norms by the
fibre bound. Each next round costs a factor $Q^{o(1)}$. Since
$W(h)\le\log Q$, \eqref{eq:iterate} allows at most $\floor{2/\gamma}$
increases on a branch. The resulting normalized profile norm is
$Q^{\zeta/2+o(1)}$. Let $\zeta$ be arbitrarily small. This proves the
proposition and completes Theorem~\ref{th:pair}.
\end{proof}

\begin{corollary}[Four distinct inputs]\label{cor:four}
Assume \V. For each pair put
\[
 B_{ij}=\max(1,H_i/m_i,H_j/m_j,H_iH_j/m_{\{i,j\}}).
\]
For any $t\bmod q$ the sum of $\prod_{i=1}^4|w_i(x_i)|$ over
$\sum_{i=1}^4c_i/x_i=t$ is
\[
 \ll_\ep \left(\prod_i H_i\right)^\ep
 \min_{\{ij,kl\}}\sqrt{B_{ij}B_{kl}}\,\prod_i\norm{w_i}_2 .
\]
\end{corollary}
\begin{proof}
Pair two profiles at targets $u,t-u$ and use Cauchy--Schwarz and
Theorem~\ref{th:pair} on each pairing. Reflection permutes the targets
at even moduli as well.
\end{proof}

\subsection{A direct check at two sixth powers}
There is an unconditional estimate for a specific conflict. Let $p<r$
be odd primes, $q=p^6r^6$, $HK\le q$, with unit coefficients.
The part of the nonnegative collision sum with $(t_+,q)=p^2$ and
$(t_-,q)=r^2$ is at most $(\sqrt2+4)^2W$, also with the readings reversed.

\lead{A common three-point test}
In one target fibre $t$ let $g=(t,q)$ and fix both inputs modulo
$D\mid q$. We give the test for general $q$ with unit coefficients,
$HK\le q$ and $q\mid gD^3$. From a base solution $(x,y)$ write the
other two solutions as displacements $(X,Y),(X',Y')$. Put
$A=c_1y^2$, $B=c_2x^2$, $T=txy$. Clearing denominators gives
\[
 AX+BY+TXY=0\bmod q,\qquad
 B(XY'-X'Y)=TXX'(Y-Y')\bmod qD .
\]
For the second congruence multiply the first by $X'$ and subtract
its counterpart multiplied by $X$. Both multipliers are divisible by
$D$. The right side vanishes modulo $q$ and $B$ is a unit. The
determinant has magnitude below $HK$. Indeed, taking the middle point
in horizontal order as vertex makes the two horizontal distances add
to at most $H-1$, and each vertical distance is at most $K-1$.
Thus the determinant vanishes and $qD\mid tXX'(Y-Y')$.

Suppose $\ell^s\mid D$ and $v_\ell(q)\ge v_\ell(g)+2s+1$.
There are at most two residue pairs modulo $\ell^{s+1}$. Indeed, the
first congruence and the units $A,B$ show that agreement in either
coordinate is equivalent to agreement in both. Three distinct classes
would make all three differences $X,X',Y-Y'$ have order exactly $s$.
The product would be short of one digit.

\lead{Application to the sixth powers}
Fix the classes modulo $D=p^2r^2$ by \eqref{eq:rectangle}. In the
plus reading $g=p^2$ and $D^3=q$. The test at $r$ with $s=2$
gives at most two classes modulo $r^3$.
Put $E=p^2r^3$. A point with no distinct mate in its fibre congruent
modulo $E$ in both coordinates contributes to at most two singletons
per fibre. For a paired secant $(X,Y)=E(u,v)$ neither coordinate
vanishes by inversion. Since $\min(H,K)\le p^3r^3$, one has
$\min(|u|,|v|)<p$. With $P=p^4r^3$ we have $Au+Bv=0\bmod P$
because $P\mid TE$. Both $u,v$ are units at $p,r$. At the endpoint,
\[
 v/u=-(c_1/c_2)(y/x)^2\bmod P .
\]
Modulo $D$ this slope is fixed throughout the profile. The cross
determinant of any two such secants is divisible by $D$ and bounded by
$2HK/E^2\le2p^2<D$. Thus the rational slope is common even across
different targets. There are at most four classes of $y/x\bmod P$.
Indeed, the difference of the squares factors, and at each odd prime
at most one factor can vanish modulo that prime. This gives two signs
per prime, independently. Each class matches residues bijectively,
and $P>\min(H,K)$ makes the shorter input unique on an edge, with the
other determined by the target. The graph has degree at most four
on each side. The paired part thus costs at most four times the product
of norms. The singletons cost at most $\sqrt2$ times that product by
Cauchy--Schwarz. Apply the triangle inequality to these profiles before
using \eqref{eq:rectangle}.

\subsection{Two alternative estimates and their limits}
For comparison we record the earlier approaches to the same difficulty.
Theorem~\ref{th:pair} subsumes their moment conclusions.

\lead{Two primes of exponents three and at most four}
Take distinct primes with $q=p^3r^a$, $a=3,4$, both coefficients units.
When $a=3$ let $p$ be the larger prime. Tile to $HK\le q$ and partition
opposite phases as above, so the two target gcds have common part
dividing two. At level $b$ with target valuation $s$ the retained exponent
is at least $\min(b,\max(b-s,2s))$. For $b=3,4$ only $s=1$ can fail.
At two one discarded digit costs at most a factor two in the volume.
If one reading avoids depth one at all odd primes, apply the restricted
form of Theorem~\ref{th:general} to it. The same precision works for
both singleton subsets since the coefficients are units. There are at
most twenty divisors and eight colours, independently of the lengths.

In the remaining conflict both primes are odd. After interchanging
readings the target gcds are exactly $r$ and $p$, respectively.
Fix both inputs modulo $D=pr$ in a plus fibre. Then $q\mid rD^3$,
so the three-point test at $p$ gives at most two classes modulo $p^2$.
For $a=3$ this suffices since $\min(H,K)\le p^2r$. For $a=4$ use
the same test at $r$ with $s=1$ to get at most two classes modulo $r^2$.
Now $\min(H,K)\le p^2r^2$. In each case the combined label determines
the shorter input, hence both inputs by inversion in the target fibre.
This gives at most four points. Cauchy--Schwarz and \eqref{eq:rectangle}
give a collision cost at most $4W$ for these two depths. Thus the sharp
estimate here needs just the two-variable leading estimate.
At $p^4r^4$ the divisibility $q\mid rD^3$ fails. The same area test
alone gives no conclusion.

\subsection{Separate coordinate costs}
A second estimate only loses a factor
$L=\prod_{\rm tied}p^{\floor{\kappa a}}$, $\kappa=3-2\sqrt2$, on
the term $HK/Q$. In particular it suffices through all tied exponents
five. Here is a short derivation using integral patches.
For a fixed reading keep both inputs fixed modulo $p^s$ at ties, with
$s$ the target valuation. If its fibre has power size on a strict tile,
obtain a patch as above with degrees $d_1,d_2$ and
$\theta=d_1/(d_1+d_2)\in(0,1)$. At ties the valuations of the two
leading coefficients are at least
\[
 f_{a,s}(\theta),\ f_{a,s}(1-\theta),\qquad
 f_{a,s}(u)=\max(s,\ceil{(a+s)u}-s).
\]
Indeed for $s<a$ rescale $T$ by an element of valuation
$-(a+s)/(d_1+d_2)$ in the product $FG$ of the patch argument.
Its Gauss norm is one. By multiplicativity, proved by reducing normalized
polynomials, both factors have norm one since each has constant term one.
Read the leading terms, retaining the known $s$ digits. The case $s=a$
is immediate. At untied primes write $k_i=v_{p,a}(c_i)$, $k=k_1+k_2$.
For $k<a$ the same calculation with $-(a-k)/(d_1+d_2)$ gives costs
$k_2+\ceil{(a-k)\theta}$ and $k_1+\ceil{(a-k)(1-\theta)}$ since $t$
is a unit. For $k_1=a$ use $(B-tU)V=0\bmod p^a$ and the unit constant
of $B-tU$ to force $p^a\mid V$, and symmetrically for $k_2=a$.
The two logarithmic costs sum separately to at most
$\log H+O_D(1)$ and $\log K+O_D(1)$ by the integral leading coefficient
bounds.

If both readings have power-sized fibres, take the first coordinate cost
at the larger parameter $v$ and the second at the smaller $u$. For
$0<u\le v<1$,
\[
 \min\{f_{a,0}(v)+f_{a,s}(1-u),f_{a,s}(v)+f_{a,0}(1-u)\}
 \ge a-\floor{\kappa a}.
\]
By monotonicity and symmetry take $v=u$ in the first sum. Its
deficit $d$ from $a$ satisfies $d\le a-au-s$ and $d\le su$. If
$s+au\ge2(\sqrt2-1)a$ use the first inequality. Otherwise the second gives
$ad\le(s+au)^2/4\le\kappa a^2$. Use integrality. At two both depths
can be positive, costing at most one digit, and untied costs add to at
least $a$. Thus $Q\le 2C_D^2HKL$ for a patch constant $C_D$, impossible
on a sufficiently large tile with $HKL\le Q^{1-\gamma}$.
For the reading with small maximal fibre use Cauchy--Schwarz on each
fibre and recombine the matched classes by Lemma~\ref{lem:labels}.
The number of depth pairs and colours is $Q^{o(1)}$.

For precision, take the usual two side lengths from
Lemma~\ref{lem:allocate}. If their product exceeds $Q/L$, shrink it
to $Q/L$, keeping both sides at least one. This changes only the volume
term to $HKL/Q$ in the maximum. Write $M$ for the new integer volume.
After the injective cases of Section~\ref{sec:pairs}, if $Q>M^2$ use
its shorter reduction with cutoff $M^2$. For a prime we are done.
Otherwise the new modulus $R$ lies in $[M^2,M^4]$. Even with new ties,
$L_R^4\le R$ since $\kappa<1/4$, hence $ML_R\le R$.
We now have $ML\le Q\le M^4$ in the current notation. Shorten both
lengths to their $(1-4\gamma)$-powers. This costs $O(M^{4\gamma})$
and the new volume times $L$ is at most $QM^{-4\gamma}\le Q^{1-\gamma}$.
Choose the extraction exponent and $\gamma$ sufficiently small.

At level six with $s=2$ and $u=v=1/2$ the sum is only $3+2=5$.
For example take $c_1=1,c_2=p^2-1,t=p^2$ and
$x=1+(1-p^2)p^2T$, $y=1+p^2T$. The residual is
$-p^6(1-p^2)T^2$. For the other sign take $c_2=1-p^2,t=2-p^2$,
$x=1+(p^2-1)p^3T$, $y=1+p^3T$. This time the residual is
$-p^6(2-p^2)(p^2-1)T^2$. These separate lines realize the two costs
individually for odd $p$. The joint proof keeps both sets of records.

%% file: sections/certificate.tex
\subsection{An integral identity for the leading ratio}\label{sec:identity}
Here is a second way to finish Lemma~\ref{lem:leading} after the divisor
calculation. It separates a polynomial identity over $\Z$ from the
arithmetic of approximate roots. In particular one can work with
unnormalized polynomials and specialize the same identity at every prime.

Let $F=\sum_{i=0}^m f_iT^i$ and $G=\sum_{j=0}^n g_jT^j$ have independent
coefficients. In their polynomial ring over $\Z$, let $I$ be generated by
the positive-degree coefficients of $F$ and $G$, and $J$ by those of $FG$.
With the same $b,c$ as in Lemma~\ref{lem:leading}, put
\[
 A=f_m^b g_0^c,\qquad B=g_n^c f_0^b,\qquad L=(A,B).
\]
For a polynomial $P$ of degree $w$ let $P^h(X,Y)=Y^wP(X/Y)$.

\Needspace{8\baselineskip}
\lead{The identity}
There are $P\in\Z[X]$ with $P(0)\ne0$, positive integers $\Delta,C$ and
an integer $e\ge0$ such that $UP+VP'=\Delta$ for some $U,V\in\Z[X]$ and,
writing $K=IJL^w$ and $Z=C(f_0g_0)^e f_mg_nP^h(A,B)$,
\begin{equation}\label{eq:monic}
 Z^N=\sum_{j=0}^{N-1}a_j Z^j,\qquad a_j\in K^{N-j},\quad N\ge1 .
\end{equation}
For $m=1$ take $P(X)=X-(-1)^n$. Modulo $J$ the equations
$f_0g_i=-f_1g_{i-1}$ for $1\le i\le n$ imply
$f_0^ng_n=(-f_1)^ng_0$. Hence $P^h(A,B)\in J$. Since $f_1\in I$ and
$f_0^ng_n\in L$, we get $Z\in K$ with $C=1,e=n$. Interchanging the factors
gives the same assertion when $n=1$, using $P(X)=X-(-1)^m$.

\lead{From the divisor calculation to a monic equation}
In general take $P$ to be a nonzero integral multiple of $W_*(X,1)$
with integral coefficients. Its distinct nonzero roots give the
B\'ezout identity by clearing rational denominators. The empty product
also works. First work over the coefficient ring $S$ with $\Q$ as
base field and $f_0g_0$ inverted. Normalize $F,G$ by their constant
terms. This identifies the base with the normalized space times two
copies of $\G_m$. The ideals are unchanged up to units, and both
entries of the normalized pair are scaled by the same unit. Consequently
$z=f_mg_nP^h(A,B)$ belongs to $K\cO_Y$ on the proper modification $Y$
used above, where $K\cO_Y$ is invertible.

To see the algebraic consequence directly, write $K=(t_1,\ldots,t_r)$.
The map $[t_1:\cdots:t_r:z]$ extends over $Y$ by dividing locally by a
generator of $K\cO_Y$. Its image in $\PP^r_S$ is closed by properness
and misses the section $[0:\cdots:0:1]$. In the last affine chart the
closure of the generic image has ring $S[t_1/z,\ldots,t_r/z]$ inside
$\operatorname{Frac}(S)$. Thus the elements $t_i/z$ generate the unit
ideal there. Expand an expression for one as a polynomial in the $t_i/z$
with zero constant term and multiply by $z^N$, with $N$ its total degree.
Grouping terms gives \eqref{eq:monic} for $z$ over $S$. Choose a single
$D=C(f_0g_0)^e$ clearing the denominators in the expressions of all
these coefficients in the generators of the ideal powers. Replacing $z$
by $Dz$ multiplies the coefficient at $j$ by $D^{N-j}$. This proves
\eqref{eq:monic} over the original ring.

\lead{Specialization}
Take coefficients in $\Z_p$ with $f_0,g_0$ units and both leading
coefficients nonzero. Write $f=v(f_m)$, $g=v(g_n)$ and take $i_0,j_0$
as before. Every element of $K$ has order at least
$r=i_0+j_0+w\min(bf,cg)$. If $v(Z)<r$, every term on the right of
\eqref{eq:monic} has order strictly greater than $Nv(Z)$, a contradiction.
Work first with $bf\ge cg$ and put
\[
 d'=bf-cg,\quad A=p^{bf}u,\quad B=p^{cg}v_0,\quad
 t=i_0+j_0-f-g-v_p(C).
\]
Here $u,v_0$ are units. By homogeneity, $x=p^{d'}u/v_0$ satisfies
$P(x)=0\bmod p^t$ when $t>0$. Set $\delta=v_p(\Delta)$ and
$\lambda=v_p(P(0))$. Suppose $t\ge k+\delta+\lambda$, $k\ge1$.
Then $d'\le\lambda$, since otherwise $P(x)$ has order $\lambda$.

\lead{Separating the roots}
Partition these approximate roots modulo $p^{\delta+1}$. If $\delta=0$
there are at most $w$ classes by reduction of the B\'ezout identity and
the root bound over $\F_p$. Otherwise there are at most
$p^{\delta+1}\le\Delta^2$. Suppose $x,y$ in the same class agree modulo
$p^h$ with $\delta+1\le h<t-\delta$. Taylor expansion gives
\[
 0\equiv P(y)-P(x)\equiv(y-x)P'(x)\pmod{p^{h+\delta+1}}
\]
because $2h\ge h+\delta+1$. The B\'ezout identity gives
$\Delta(y-x)\equiv0$ at this precision. Thus the agreement extends to
$h+1$, and by induction to $t-\delta$. At fixed $d'$ the unit parts
agree modulo $p^k$. The at most $\lambda+1$ choices of $d'$ are bounded
independently of $p$. For $bf<cg$, interchange the factors and invert
the resulting unit ratios. Taking the larger of the two losses
$v_p(C\Delta P(0))$ proves the lemma, including finiteness of the set of
exceptional primes. For bounded degrees one may take a common multiple
of all the nonzero absolute constants $|C\Delta P(0)|$.

%% file: sections/algebra.tex
\clearpage
\subsection{A proof on the ring of coefficient functions}\label{sec:algebra}
The following argument proves Lemma~\ref{lem:leading} directly. It is
one route used in the formalization. Its only local rings of dimension
one arise from a single principal ideal. In particular the argument
does not require a choice of simultaneous principalization.

\lead{One ring for all primes}
Fix $m,n$ and use $d,b,c$ from the lemma. Take as indices all samples
consisting of a prime $p$, two integers $i,j\ge0$ and two integer
polynomials of degrees $m,n$ with $p$-unit constant terms. Normalize
by dividing by these constant terms and call the results $F,G$, with
coefficients $f_a,g_a$. Put $H=FG$, $f=v_p(f_m)$ and $g=v_p(g_n)$.
Require $bf\ge cg$, and require the positive-degree coefficients of
$F,G$ to have valuation at least $i$ and those of $H$ at least $j$.
At each sample set
\[
 x=f_m^b/g_n^c,\qquad u=p^i,\quad v=p^j,\quad t=uv,\quad h=f_mg_n .
\]
In the product of copies of $\Q$ over the samples form the $\Q$-algebra
$S$ generated by $x,u,v$, the coefficients of $F,G$, and the
positive-degree coefficients of $F/u$ and $H/v$. These finitely many
functions are integral at the respective primes of all the samples.
For any finite list of elements of $S$, one positive integer clears
the rational coefficients in their polynomial expressions. After
multiplication by this integer the list is integral at every sample.

\lead{Finitely many tests}
Each evaluation has prime kernel, hence factors through one of the
finitely many minimal prime quotients $A$ of $S$. Keep those with
$xt\ne0$. Let $R$ be the integral closure of $A$ in its fraction field.
It is Noetherian. Indeed Noether normalization gives a polynomial ring
over $\Q$ over which $A$ is finite. In the finite separable extension
of fraction fields take a basis in $A$. Every integral element lies in
the span of its trace-dual basis over the polynomial ring, since traces
of integral elements are integral and the polynomial ring is normal.

Divisibility by $t$ in $R$ can be checked at the finitely many associated
primes of $R/(t)$. A nonzero class survives at one of these primes,
by taking a maximal annihilator among its nonzero multiples.
For such a prime $\mathfrak p=((t):y)$ with $y\notin(t)$, multiplication
by $y/t$ sends $\mathfrak p$ into $R$. It cannot send $\mathfrak p$
into itself. Otherwise the characteristic polynomial of a matrix on a
finite generating set of the nonzero ideal would imply integrality of
$y/t$. Choose $a\in\mathfrak p$ with $ay/t\notin\mathfrak p$. For every
$z\in\mathfrak p$ we have $z(ay/t)=a(zy/t)$, so $a$ generates the
localized maximal ideal. This Noetherian local domain is a discrete
valuation ring.

\lead{Detecting order and residue}
In one such ring suppose $t\nmid h$. Write $\nu$ for its order,
$\pi$ for a uniformizer and $\kappa$ for the residue field. We have
$h\ne0$ and $\ell=\nu(t)-\nu(h)>0$. For every $N\ge1$ the quotient
by $(\pi^N)$ is isomorphic to $\kappa[Z]/(Z^N)$, with $Z$ mapping to
$\pi$. Indeed a transcendence basis of $\kappa/\Q$ lifts arbitrarily
and nonzero denominators lift to units. The residual algebraic
extension is separable, so simple roots lift uniquely across each
successive square-zero ideal by the linear correction using the
derivative. This gives a field section, first on finite subextensions
and then on their union. Successive extraction of residues gives the
unique expansion in powers of $\pi$.

Use any derivation $D$ of this quotient preserving $(\pi)$. It preserves
every ideal. Applying $D$ to the coefficients, with primes denoting
$T$-derivatives, gives
\[
 F(TG'\,DF-TF'\,DG)=TH'\,DF-TF'\,DH .
\]
Every coefficient on the right belongs to $(uv)$. Since $F(0)=1$,
we can divide as power series and extract the coefficient in degree
$m+n$. Differentiating $f_m^b=xg_n^c$ now gives
\[
 d h g_n^c\,Dx=xg_n^c(ng_n\,Df_m-mf_m\,Dg_n)\in(xg_n^c t).
\]
\Needspace{7\baselineskip}
Take $N>\nu(xg_n^ct)$. As $d$ is a unit, comparison of orders in this
quotient gives $Dx\in(\pi^{\nu(x)+\ell})$. The operator $Z\partial_Z$
preserves the exact order of every element of positive order less than
$N$, since $\kappa$ has characteristic zero. Thus $\nu(x)=0$.
Every derivation of $\kappa$ acts coefficientwise, so the residue of
$x$ is algebraic over $\Q$. A transcendental residue could be included
in a transcendence basis and differentiated to one, extending the
derivation by separability. Finally, for any integer polynomial $P$
annihilating that residue, $D(P(x))=P'(x)Dx\in(\pi^\ell)$. The same
operator $Z\partial_Z$ gives $\nu(P(x))\ge\ell$.

\lead{Return to the samples}
Take the product of the distinct monic minimal polynomials of these
residues from all the tests and all the quotients, clearing rational
denominators to obtain $P\in\Z[X]$. The empty product is one. Thus
$P(0)\ne0$ and $P$ is squarefree over $\Q$. We have $t\mid hP(x)$
in every $R$, including the tests where $t\mid h$ immediately.
Consequently $hP(x)/t$ satisfies a monic equation over each $A$.
Multiply each equation by $t$ to the power of its degree. The resulting
identities in $A$ can be evaluated at the corresponding samples without
extending the evaluations to $R$.

Lift all the coefficients of these finitely many equations to $S$
and choose a common positive clearing integer $C$ as above. The monic
equation for $ChP(x)/t$ then has $p$-integral coefficients at every
sample using that equation. An element of negative valuation would
make its highest power the unique term of least valuation. Hence
\[
 v_p(P(x))\ge i+j-f-g-v_p(C).
\]
Clear denominators in a B\'ezout relation between $P$ and $P'$ and
apply the root separation in Section~\ref{sec:identity}. This gives a
single set of classes for all $i,j,f,g$ in the chosen orientation.
Interchange $F,G$ and invert the unit classes for the other orientation.
For $\Z_p$ coefficients take integer representatives modulo $p^N$ with
$N>\max(i,j,f+k,g+k)$. This preserves both degrees, the required lower
bounds and the unit parts of the leading coefficients modulo $p^k$.
Choosing constant terms one and $i=i_0$, $j=j_0$ proves the lemma.

\lead{Recovering the universal identity}
The same calculation proves \eqref{eq:monic} in all bidegrees, without
using the modification of Section~\ref{sec:identity}. Return to the
independent coefficients there and let $R_0$ be their polynomial ring
over $\Z$. Use three Laurent variables $U,V,W$ over $\operatorname{Frac} R_0$.
Take the $\Q$-algebra generated by the coefficients, $(f_0g_0)^{-1}$,
$U^{-1},V^{-1},W^{-1}$ and $UI,VJ,WL$, using the displayed finite
generators of the ideals. In each of the finitely many tests for
$t=U^{-1}V^{-1}$ on its normalization, compare $WA$ and $WB$.
One divides the other. Normalize $F,G$ by their constant terms, which
changes both entries by a common unit. Where $t\nmid f_mg_n$ the local
calculation in the integral orientation forces the quotient to be a unit.
Thus $WA/WB$ is integral at each such prime. Take one squarefree $P$
annihilating all its residues, with $P(0)\ne0$ as above. Where $t\mid f_mg_n$ no
test is needed. It follows that
\[
 UVW^w f_mg_nP^h(A,B),\qquad w=\deg P,
\]
is integral over the displayed algebra. Indeed $t$ divides
$f_mg_nP^h(WA,WB)$ in the normalization by homogeneity.

The root has multidegree $D=(1,1,w)$. In its monic equation take
degree $ND$. Only degree $(N-j)D$ of the coefficient at $j$ contributes.
Every term of degree $(i,j,k)$ in the algebra has coefficient in
$I^{i^+}J^{j^+}L^{k^+}$ after clearing rational denominators and powers
of $f_0g_0$, by inspection of the generators. Choose a common multiplier
$C(f_0g_0)^e$ for the finitely many coefficients. Scaling the root
uses its $(N-j)$th power at $j$. Removing the common Laurent monomial
gives exactly \eqref{eq:monic} over $R_0$.

%% file: sections/triples.tex
\partline{IV \quad THREE LISTS}
\section{The full-volume term}\label{sec:triples}
For three lists write
\[
 \Delta_L=\max\left(\max_{J\subsetneq[3]}H_J/m_J,\ LM/Q\right),
 \qquad j_p=\#\{i:p^a\mid m_i\}\quad(p^a\parallel Q).
\]
Thus $\Delta_1=D(m)$. Proper subsets have no extra loss in the following
bound.
\begin{theorem}\label{th:triple}
Assume \V. With
\[
 L_*=\prod_{\substack{p^a\parallel Q,\ a\ge3\\j_p=2}}p^{\floor{2a/3}/4}
       \prod_{\substack{p^a\parallel Q,\ a\ge3\\j_p=3}}p^{\floor{a/3}/4},
 \qquad \cM\ll_\ep M^\ep\Delta_{L_*}W .
\]
One may use $L=1$ instead if twice the number of double ties at levels
$\ge3$ plus the number of triple ties there is below four. One may also
use $L=1$ if all ties there are double and their pairs form a forest
without parallel edges. In particular three unit coefficients allow any
three prime powers times a coprime cube-free integer.
\end{theorem}
For $1\le L\le Q$ apply Lemma~\ref{lem:allocate} with capacities
$\min(m_J,Q/L)$. Truncation preserves multiplicative submodularity.
If neither set reaches the cap, the original inequality suffices.
Otherwise bound the union by the cap and the intersection by the smaller
truncated capacity. The largest new ratio is $LM/Q$ since $H_J\le M$.
Tiling at the floors of the allocated lengths costs $O(\Delta_L)$ and gives
\begin{equation}\label{eq:tripletile}
 H_J\le m_J\quad(J\subsetneq[3]),\qquad M\le Q/L .
\end{equation}
As before use absolute weights after orthogonality. A reading chooses signs
modulo simultaneous reversal and exchanges the two copies of each
negatively signed input. There are four readings. In each, both triples
give the same signed target. Their joint contribution is bounded by the
product of the two restricted profile norms.

\subsection{When a pair test is too weak}
At $p^a\parallel Q$ put $b_i=v_p(m_i)$, let $\tau$ be the order exponent
of the full target and $s=a-\tau$. For a pair $i,j$ with complement $k$,
write $b=\max(b_i,b_j)$, $c$ for its actual signed sum order exponent,
and $w=b_k$. Define
\[
 B_p=\min(b,\max(c,2(b-c))),\qquad D_p=(w-\min(c,\tau))^+ .
\]
The first is available by the product test of Section~\ref{sec:adelic},
since cancellation requires equal positive levels in the pair.
Suppose available full exponents $W_p\le a$ satisfy $W_p\le B_p+D_p$ for
all three pairs, and $M\ll\prod p^{W_p}$. For $Q\le M^{O(1)}$ stratify
by the orders of all pair sums and the full sum. If $H_iH_j\le\prod p^{B_p}$
for every pair, the combined polynomial and Lemma~\ref{lem:labels} give
a profile norm $\ll M^{o(1)}\prod\norm{w_i}_2$.

Otherwise choose a failing pair. At a fixed target the remaining phase
is known modulo the subgroup of order $p^c$ at each prime, giving its
input modulo $p^{(w-c)^+}$. Also the full target belongs to the subgroup
of order $p^\tau$, so the pair sum itself prescribes this input modulo
$R=\prod p^{(w-\tau)^+}$. Together the target and the latter record fix
the input modulo $\prod p^{D_p}\gg H_k$. There are boundedly many choices.
For a record $\rho\bmod R$ restrict the pair profile $A_\rho$ to the
disjoint pair targets prescribing it. Cauchy--Schwarz over the bounded
number of inputs at each output, then summation over outputs, costs
$\ll\norm{w_{k,\rho}}_2\norm{A_\rho}_2$ since translation for a fixed
input is injective. Sum over the disjoint records by Cauchy--Schwarz and
use Theorem~\ref{th:pair} with the true pair bounds in \eqref{eq:tripletile}.
This proves the same profile estimate.

\subsection{Choosing one of four readings}
At a double tie set $d=a-\min_i b_i>0$. The full exponents used are
\begin{equation}\label{eq:Wp}
 W_p=\begin{cases}
 a&j_p=1,\\
 \min(a,\max(a-s,s+\min(s,d)))&j_p=2,\\
 \min(a,\max(a-s,2s))&j_p=3 .
 \end{cases}
\end{equation}
The last record increment is at least $\min(s,d)$ at a double tie and
equals $s$ at a triple tie. If $w=a$, then $B_p\ge c$ and $D_p\ge a-c$.
If the unique maximum is in the pair, $c=a$. For a pair of top indices
with $w=a-d$, if $c>w$ then $\tau=c$ and $W_p=B_p$. If $c<w$ then
$\tau=w$, $s=d$ and $B_p+D_p$ covers both $w$ and $\min(a,2d)$.
If $c=w$ then $s\ge d$, $D_p=s-d$ and
$B_p\ge\max(w,\min(a,2d))$. Hence the preceding argument applies.
Levels at most two have no loss.

First suppose $Q<M^2$. Split each nonzero phase by its unit part
modulo opposite pairs at odd primes and modulo four at two when possible.
Use the same piece on both copies. Stratify by the four full target
orders and later by the pair orders on each side as needed. All these
costs are $M^{o(1)}$. Flipping index $i$ changes the target by the signed
sum of its two phases. At odd primes this has exact valuation $a-b_i$
if $b_i>0$, at two at most $a-b_i+1$ capped at $a$.
At a triple tie any two readings differ by one flip up to reversal,
so at most one has positive depth at an odd prime and its loss is at most
$\floor{a/3}$.

At a double tie pair the four readings by the lower-index flip. Write
$\delta=1$ at two and $0$ elsewhere. Across pairs a top index flips, so
only one pair can contain depths above $\delta$. Within it at least
one depth is at most $d+\delta$, by the lower-index flip. This includes
a zero lower phase with $d=a$. The deficit at depth $s$ is
\[
 \ell(s)=\min\{s,(a-s-\min(s,d))^+\}.
\]
If $3d\ge a$ then $\ell(s)\le a/3$ for all $s$. If $3d\le a$, each
deficit is at most $(a-d)/2$, and one is at most $d+\delta$.
The sum in the pair is therefore at most $\floor{2a/3}+\delta$.
At a triple tie at most one depth exceeds $\delta$, and every deficit
is at most $\floor{a/3}$.

Multiply the four factors $\prod_p p^{a-W_p}$, one for each reading.
Their product is at most $2^4 L_*^4$, so one reading costs at most
$2L_*$. Both sides have the same full target for this reading. On
\eqref{eq:tripletile} they therefore satisfy the profile bounds above. Fewer than
four forbidden readings leave one with no unbounded loss. On a forest
of double ties each edge forbids at most one relative sign, ignoring a
bounded dyadic loss. Propagate along the forest as before.

\lead{Arbitrarily large orders}
For $Q\ge M^2$ use the positive reading. If some pair $J$ with
$U=H_J$ has $m_J<U^2$, then $m_J H_k<UM\le M^2\le Q$ for the remaining
index $k$. Multiplication by $m_J$ kills the pair. The remaining
coefficient now has order $Q/m_J>H_k$, so equal targets force equal
remaining inputs. Apply Theorem~\ref{th:pair} on the other two lists.
Otherwise keep singleton orders and request half the digits, rounded
up at every prime, on all larger subsets. These budgets cover the
width products since $m_J\ge H_J^2$ for $|J|\ge2$. The selection in
Section~\ref{sec:adelic} uses only $2^{|\mathcal P|}=M^{o(1)}$ in cost
for the primes, with subpower stratum counts, even when $Q$ is arbitrarily
large. This proves Theorem~\ref{th:triple}.

\subsection{Unit frequencies and special widths}
\begin{theorem}\label{th:widths}
Under \V, if $m_i=q$ for all three lists, \eqref{eq:sharp} holds at every
modulus when, up to a permutation, either $H_1^2H_3,H_2^2H_3$ lie on the
same side of $q$ or $H_1^2,(H_2H_3)^2$ do. Equality with $q$ is allowed
on either side. This includes $H_1=H_2$ and $H_1=H_2H_3$.
\end{theorem}
\begin{proof}
For unit-frequency sums $A,B$ of lengths $H,K$ with weights $w,v$, set
$\mathbb E_q=q^{-1}\sum_{u\bmod q}$ and $D(x)=\max(1,x/q)$.
For $j=1,2$ we first prove, in this order,
\begin{equation}\label{eq:repeat}
 \mathbb E_q |A|^4|B|^{2j}\ll_\ep(HK)^\ep D(H^2K^j)
        \norm w_2^4\norm v_2^{2j}.
\end{equation}
Put $U=H^2K^j$ and $D_n(x)=\max(1,x/n)$. We can afford any
$U^{o(1)}$ factor since $U\le(HK)^2$. At $q=1$ use Cauchy--Schwarz on
each list. Otherwise take absolute weights in collisions and reduce to
a divisor $n>1$ that is prime or at most $U^2$, with $n=q$ or $n\ge U$,
as in the repeated-list proof. Thus $D_n(U)=D(U)$.

Suppose first that signs have been chosen so that all full targets
have order at least $n/2$. Write $U_J$ for the product of the widths in
a nonempty proper subset $J$ of the copies. On the tuples where every
such subsum has order at least $U_J$, use Theorem~\ref{th:plc} with
$C=2$. Take lengths between one and the original widths with product
$\min(n,U)$. The proper tests still hold and the cost is $D_n(U)$.

Group the other tuples by a failing $J$ and its order $d=n/g<U_J$.
Write $f$ for the nonnegative profile of $J$ restricted to this order
and $h$ for the unrestricted complement profile. Since $f$ is supported
on multiples of $g$, the triangle inequality for translates on each coset
gives
\[
 \norm{f*h}_2^2\le\norm f_2^2\sum_{a\bmod g}
    \left(\sum_{t\equiv a\bmod g}h(t)\right)^2 .
\]
Bound these factors by the unrestricted squared profile norms modulo
$n$ and $g$. Use inversion for a singleton and Theorem~\ref{th:pair}
for pairs. For $j=2$ each proper triple contains two equal widths.
Cauchy--Schwarz in frequency repeats each of those lists in turn,
so the $j=1$ result applies. The density factors satisfy
\[
 D_n(U_J)D_g(U_{J^c})\le D_n(U).
\]
Indeed for $U_J\le n$ use $1/g=d/n<U_J/n$, and for $U_J>n$ use
$D_g(U_{J^c})\le U_{J^c}$. This handles long lists directly. Summing
the profile norms costs $U^{o(1)}$ by the divisor bound, also for prime $n$.

It remains to arrange the full targets. Use $B+A-A'$ for $j=1$ and
$A+A'+B-B'$ for $j=2$, with the names denoting phases. Reversing a
phase and conjugating the weights preserves the absolute value.
At every odd $p\mid n$ choose $k_p\in\F_p$. Keep a site of the first
list if the least residue of $k_p B$ for $j=1$, or $2k_p A$ for $j=2$,
lies in $[\floor{p/3},2\floor{p/3})$ for every such $p$. Each site is
kept for exactly $R=\prod_{p\mid n,\ p>2}\floor{p/3}$ choices out of
$T=\prod_{p\mid n,\ p>2}p$, and $T/R\le5^{\omega(n)}$.
For fixed choices split both lists by the $32$ equal arcs of each
dilated phase divided by $p$, and modulo four when $4\mid n$.
The central residue stays away from zero after at most two errors of
size $<p/32$. Modulo four the targets are odd or twice an odd unit
respectively. Thus the full order is at least $n/2$.

For a wave $F$ covered with constant multiplicity $R$, the restricted
waves satisfy $\sum_i F_i=RF$. Hence
$|F|^{2a}\le (T/R)^{2a}T^{-1}\sum_i |F_i|^{2a}$ for $a\ge1$.
Use this first for the dilation choices, then for both arc partitions
with multiplicity one. Each restricted squared norm is bounded by
the original one. The cost is $O(C^{\omega(n)})=U^{o(1)}$ for an
absolute $C$, proving \eqref{eq:repeat}.

If $W=0$ the claim is immediate. Otherwise Cauchy--Schwarz and
\eqref{eq:repeat} bound $\cM/W$, up to $O_\ep(M^\ep)$, by each of
\[
 \sqrt{D(H_1^2H_3)D(H_2^2H_3)},\qquad
 \sqrt{D(H_1^2)D((H_2H_3)^2)} .
\]
For the second bound use Theorem~\ref{th:pair} on the repeated first
list. In either stated range the corresponding geometric mean is $D(M)$.
\end{proof}

%% file: sections/triangle.tex
\nextsection
\section{Conductor triangles and periods}\label{sec:triangle}
\begin{theorem}[Three edges]\label{th:triangle}
Assume \V. For distinct primes $p,r,s$ and any
$d_p,d_r,d_s\in\{3,4\}$ suppose
\[
 m_1=p^{d_p}s^{d_s},\qquad m_2=p^{d_p}r^{d_r},\qquad
 m_3=r^{d_r}s^{d_s}.
\]
Then $\cM\ll_\ep M^\ep W\max(1,H_1/m_1,H_2/m_2,H_3/m_3,M/Q)$.
The three lengths are independent.
\end{theorem}
Label edges $12,23,31$ by $p,r,s$. Each pair order is $Q$.
Use \eqref{eq:tripletile} with $L=1$ if $Q\ge M^2$, then apply
the large-modulus argument. Otherwise take $L=Q^\gamma$, with
$0<\gamma<1$ arbitrarily small. The cost rises by at most $Q^\gamma$
and the new lengths satisfy
\begin{equation}\label{eq:tristrict}
 M\le Q^{1-\gamma},\qquad H_i\le m_i .
\end{equation}
Here $Q\le M^2$ refers to volume before the final tiling. It suffices to
prove a $Q^{o(1)}$ bound times $W$ on these tiles.

\subsection{Six copies and three equations}
Use the partitions of Section~\ref{sec:triples}. At each edge only the
two endpoints contribute. At an odd prime at most one relative sign
allows positive depth, and at levels three and four only depth one can
lose a digit. If an edge has no loss or its prime is bounded, avoid losses
on the other two edges. Otherwise the three relative signs must multiply
to $+1$, and this is sufficient. If they cannot simultaneously avoid
all forbidden choices, we can place the single forbidden choice at any
edge. We now work with odd primes, positive depth one available on every
edge, and choose the cancellation at $p$ as specified below.

Use the signed reading with the single cancellation at $p$. Write
$z_i(x)=c_i/x$ with signs absorbed, and $x_i,y_i$ for the two copies.
Modulo $p$ the parallel labels $z_1(x_1),-z_2(x_2)$ agree, as do their
$y$ versions. At $s,r$ the forbidden signs are the other way round:
$z_1(x_1)=z_3(y_3)\bmod s$ and $z_2(x_2)=z_3(y_3)\bmod r$, and conversely
with $x,y$ exchanged. Each label fixes an input class. The six copies thus
form two triangles on $(x_1,x_2,y_3)$ and $(y_1,y_2,x_3)$. For each,
the sum of products of restricted norms is
$\sum_{a,b,c}U_{ab}V_{ac}W_{bc}\le\norm U_F\norm V_F\norm W_F$
by Cauchy--Schwarz first in $a$ and then in $(b,c)$. These Frobenius
norms are the original weight norms by disjointness. This proves the
six-copy bound without any power of a prime.

Both profiles now have targets of depth one at $p$ and unit targets
at $r,s$. Drop the other conditions using nonnegativity. Set
\[
 n_\ell=d_\ell-1,\quad R_\ell=\ell^{n_\ell},\quad G_\ell=R_\ell/\ell,
 \qquad D_1=ps,\quad D_2=pr,\quad D_3=rs .
\]
If $H_i\le D_i$ the fixed class determines that input and
Theorem~\ref{th:pair} suffices. Otherwise
\[
 L_i=H_i/D_i>1,\qquad V=L_1L_2L_3\le G_pG_rG_s Q^{-\gamma}.
\]
At a target and base solution $x^0$ write $x_i=x_i^0+D_iX_i$,
$|X_i|\le L_i$. On edge $\ell=ij$ absorb signs into the coefficients.
Subtract the cleared equation at the base and divide by $\ell$. This gives
\begin{equation}\label{eq:edge}
 F_\ell=A_\ell X_i+B_\ell X_j-\ell^{\nu_\ell}C_\ell X_iX_j
 =0\bmod R_\ell,\qquad \nu_p=2,\quad\nu_r=\nu_s=1 .
\end{equation}
The partial derivatives before rescaling are $-c_i x_j^0/x_i^0$ and
$-c_jx_i^0/x_j^0$. The mixed coefficient comes from $-tD_iD_j/\ell$.
All displayed coefficients are units at their edge prime. In fixed input
classes $A_\ell,B_\ell\bmod\ell$ are independent of the target. The same
holds for $C_\ell$ at the two unit edges.

\subsection{What a polynomial piece would imply}
A set has power size if it contains at least $Q^\alpha$ sites on a sequence,
for fixed $\alpha>0$. We may pass to a smaller positive power a bounded
number of times. A polynomial piece is an integral parametrization in
one integer parameter of bounded degree, satisfying \eqref{eq:edge}
coefficientwise, with nonconstant coefficients $O(L_i)$.
Here is the span estimate we will use. Let a nonconstant integral
polynomial of degree $e$ and leading coefficient $u$ take values in an
interval of $H$ consecutive integers at more than $e$ distinct integer
parameters. If $B$ counts the integers from the least to the greatest
parameter inclusive, then
\begin{equation}\label{eq:span}
 |u|B\le 3(e+1)H.
\end{equation}
Choose $e+1$ nodes including both extremes and subtract one of the
values. In Lagrange interpolation each denominator has absolute value
at least $\max(1,(B-1)/2)$, since at least one distance reaches half
the diameter and all the others are positive integers. Take the
coefficient of degree $e$. This proves \eqref{eq:span} simultaneously
for every moving coordinate. For the remaining positive degrees,
use the interpolation estimate
in Lemma~\ref{lem:patch}, with scale one and a minimizing node among
$d+1$ parameters for the common degree bound $d$. The minimizing
node may be used as the origin for all coordinates.

All applications below use integral patches with every required test
included. The modulus is at most $Q^{O(1)}$ and the area is smaller
than the modulus by a fixed power of $Q$. Since a nonempty box has
area at least one, the modulus is also at least a fixed power of $Q$.
Thus a fixed number of successive applications preserves power size.

When both ends of an edge move, the leading coefficients $u_i,u_j$
satisfy
\begin{equation}\label{eq:edgelead}
 v_\ell(u_i u_j)\ge n_\ell-\nu_\ell
\end{equation}
by the top mixed term. If some exponent is four, put the cancellation
at a fourth power. At $p$ the lower bound improves to two. The equation
is linear modulo $p^2$. Unequal degrees force $p^2$ into the higher
leading coefficient. Equal degrees force their valuations to agree below
two, while \eqref{eq:edgelead} excludes two units. Consequently if all
three move, $G_pG_rG_s\mid u_1u_2u_3$, impossible since
$0<|u_1u_2u_3|\ll V$ on a strict tile.

If one input is fixed on a power-sized set, each remaining coordinate
is fixed modulo $R_u,R_v$ at its respective edge to the fixed input.
Two fixed inputs determine all by the singleton widths. Otherwise rescale
the two classes. The remaining smooth equation at edge $\ell$ has area
$\ll V/(R_uR_v)\le G_\ell Q^{-\gamma}/(uv)$ in the new variables.
Lemma~\ref{lem:patch} gives a piece. Its moving coefficients are divisible
by $R_u,R_v$ and satisfy \eqref{eq:edgelead} with the stated improvement.
This contradicts the volume bound in the fourth-power case.
For three cubes put the cancellation at the smallest prime $p$. At a
remaining $p$ edge the required product is at least $(rs)^2\ge prs$,
and at a remaining unit edge it is at least $\ell(uv)^2\ge prs$.
Thus a fixed coordinate on a power-sized set is impossible in either case.

\subsection{Three cubes}\label{sec:cubes}
Suppose $d_p=d_r=d_s=3$, $p\le r,s$. By multiplying the three pair
widths some edge $\ell=ij$ has $L_iL_j\le\ell^2 Q^{-2\gamma/3}$.
Projection to this pair is injective since the two incident equations
determine the omitted input modulo its order. Apply Lemma~\ref{lem:patch}
to that pair modulo $\ell^2$. Both coordinates move. For parameter span
$B$ and the other primes $u,v$, interpolation and \eqref{eq:edgelead} give
\[
 B^2\ll L_iL_j/\ell^{2-\nu_\ell},\qquad
 (BL_k)^2\ll prs\, Q^{-\gamma}L_k/\ell^{2-\nu_\ell}
 \ll(uv)^4Q^{-\gamma}.
\]
Here $L_k\le(uv)^2$, and on the cancelling edge $p\le rs$.
The other two equations on the parameter and $X_k$ combine to a smooth
congruence modulo $(uv)^2$ by the unit derivative in $X_k$. Apply the
patch lemma again, compose and normalize. This gives a polynomial piece
inside any prescribed power-sized subset of the fibre.

We have $rs\mid u_1u_2u_3$ and $|u_1u_2u_3|\ll prsQ^{-\gamma}$.
No further factor $p,r,s$ occurs because $p$ is smallest. Linearity at
$p$ forces equal degrees of inputs one and two. At either unit edge
$\ell$ the valuation sum is exactly one, so the linear relation modulo
$\ell$ forces unequal degrees, with the higher leading coefficient divisible
by $\ell$ and the lower a unit. Recenter at a retained point. With
lower and higher changes $U,W$ write $AU+BW-\ell CUW=0\bmod\ell^2$.
Then
\begin{equation}\label{eq:double}
 W=-\frac AB U-\ell\frac{AC}{B^2}U^2\bmod\ell^2 .
\end{equation}
The coefficient at twice the lower degree has valuation exactly one,
and every higher coefficient vanishes modulo $\ell^2$. Thus the higher
degree is exactly twice the lower. List three is on the same side of both
degree comparisons.

Remove the compulsory factors $r,s$, writing $u_i=D'_iv_i$,
$\prod D'_i=rs$. Then $|v_i|\le Z_i=C L_i/D'_i$ and
$\prod Z_i\ll pQ^{-\gamma}$, with $Z_i\ge1$ for a nonempty group.
On each unit edge \eqref{eq:double} fixes the higher $v$ divided by
the square of the lower $v$ modulo the prime, independently of the target.
Lemma~\ref{lem:ratios} gives $Q^{o(1)}$ rational values for each ratio.
The quotient of the two ratios gives $v_2/v_1$ or its square up to
inversion. Thus $u_2/u_1$ has $Q^{o(1)}$ possibilities across all targets.

At $p$, linearity modulo $p^2$ at every recentered site gives
\[
 \frac{D_2u_2}{D_1u_1}=-\frac{c_1}{c_2}(x_2/x_1)^2\bmod p^2 ,
\]
cancelling the common $p$ first. For each rational ratio there are at
most two roots since $p$ is odd. Fix a root and matching input classes
modulo $p^2$. Suppose a power-sized set remains at a fixed target in these classes.
Extract a fresh integral piece in that set. By \eqref{eq:span},
$B\ll\min_i L_i/|u_i|\ll (V/(rs))^{1/3}<p$ for large $Q$.
The first polynomial has unit leading coefficient modulo $p$ but
is constant modulo $p$ on the retained parameters. They are distinct
modulo $p$ by the span bound. The polynomial root bound gives a
contradiction.

In fact $c_1(x_2/x_1)+c_2=t_px_2\bmod p^2$ by the original equation.
Since $p\mid t_p$ and $x_2$ is fixed modulo $p$, the ratio is constant
on the entire target fibre. Outside the listed ratios each fibre has
fewer than $Q^\alpha$ sites for any fixed $\alpha>0$ and large $Q$,
so Cauchy--Schwarz costs $Q^{\alpha/2}$ in profile norm. For each listed
ratio sum over the matched classes modulo $p^2$ by Cauchy--Schwarz on
lists one and two, using the refined fibre bound. Let $\alpha$ decrease
and recombine the six classes. This proves the cube case.

\subsection{From short pairs to a single period}\label{sec:wide}
Write $G=\ceil{Q^{\gamma/100}}$, so $8G^4\le Q^\gamma$ for large $Q$.
For the fourth-power case, cancel
at an edge of exponent four. Use integer widths $\ceil{L_i}$ after
fixing the matched classes. These lie between $L_i$ and $2L_i$ and
are at most the product of the two incident reduced moduli. Their
product is at most $8V$. If the product of two such widths times
$G^2$ is at most their edge modulus, apply the two planar extractions
of Section~\ref{sec:cubes}. Indeed, on edge $\ell$ the product
of the two leading coefficients is divisible by $G_\ell$, including
the improvement on the cancelling edge. For the omitted coordinate
$k$ and the remaining primes $u,v$ this gives
\[
 B^2\ll L_iL_j/G_\ell,\qquad
 (BL_k)^2\ll V L_k/G_\ell
 \le (R_u R_v)^2(uv)^{-1}Q^{-\gamma}.
\]
Composing the two integral parametrizations preserves the original
equations coefficientwise. This contradicts the leading product bound.

It remains to treat the case of three wide pairs. We give a direct
argument that uses a period with a prescribed zero coordinate. It
applies also when the set lies in a plane. The key is to leave one
coordinate unchanged. Its width then controls the span of the first
parameter, and the second patch can use that parameter together with
one of the original coordinates. The price for insisting on this form
of the projection is the extra factor $Z$ in the last area condition
below. Section~\ref{sec:center} explains how to choose which coordinate
to keep.

\Needspace{15\baselineskip}
\begin{lemma}[Projection and lift]\label{lem:period}
Assume Lemma~\ref{lem:patch}. Let $F$ be an odd prime, $T=F$ or
$F^2$, and let $TF,L,R$ be pairwise coprime positive integers.
On $(x,y,w)$ consider three equations
\[
 Ax+By+TCxy=0\bmod TF,\qquad
 f(x,w)=0\bmod L,\qquad j(y,w)=0\bmod R .
\]
Here $A,B,C$ are units at $F$. Each outer polynomial has the form
$A'x+B'w+C'xw$ in its two variables, with unit linear coefficients
and mixed coefficient zero modulo every prime of its modulus.
Let $N=TFLR\le G^k$ for fixed $k$ as $G\to\infty$. Suppose the
three integer widths $X,Y,Z$ satisfy
\begin{equation}\label{eq:wide}
 XZG^2>L,\qquad YZG^2>R,\qquad XYZ^2G^4\le TLR .
\end{equation}
For each $\alpha>0$, a set of at least $G^\alpha$ solutions contains
either a power-sized subset with $w$ fixed or a bounded-degree
integral polynomial piece of power size satisfying all three
congruences coefficientwise. The degrees and positive exponents
depend only on $\alpha,k$ and the patch bounds. Here power size
is measured with respect to $G$.
\end{lemma}
\begin{proof}
Map integer pairs in the rectangle with lower corner zero and side
limits
\[
 U_0=\frac{TR}{YZG^2},\qquad V_0=\frac{TL}{XZG^2}
\]
to $ALu+BRv\bmod T$. Both limits are strictly below $T$ and
$U_0 V_0\ge T$. The rectangle has more than $T$ lattice points.
The difference $(u,v)$ at a repeated value has both entries nonzero
by the unit conditions. Then $(FLu,FRv,0)$ is a period. Write its
first two entries as a common positive multiple of $(a,b)$ with
$\gcd(a,b)=1$. Set
\[
 h_0=\gcd(T,Aa+Bb),\quad h_L=\gcd(L,a),\quad h_R=\gcd(R,b),
 \quad H=h_0h_Lh_R .
\]
The least positive multiplier giving a period on this ray is
\[
 g=g_0g_Lg_R,\qquad g_0=TF/h_0,\quad g_L=L/h_L,\quad g_R=R/h_R .
\]
Indeed the central equation requires the multiplier to contain $F$
by primitivity, and requires $TF$ to divide its product with $Aa+Bb$.
The outer equations require divisibility of the respective entries
by $L,R$. These conditions are sufficient by expansion. Thus $gH=N$
and the two upper bounds give
\[
 |a|YZG^2\le H,\qquad |b|XZG^2\le H .
\]
Also $FL\mid ga$ and $FR\mid gb$. Since
$XYZ^2G^4\le TLR\le F^2LR$, after exchanging endpoints we have
\begin{equation}\label{eq:liftarea}
 XZG^2\le |a|g\le N.
\end{equation}

\lead{Projection}
Choose $bc-ad=1$, put $U=bx-ay$ and write
$x=cU+az,\ y=dU+bz$. The inverse has $z=cy-dx$. In $(U,w,z)$,
each equation has the form
\[
 C_i(U,w)+B_i(U,w)z+a A_i z^2\pmod {h_i g_i},
 \qquad i\in\{0,L,R\}.
\]
Here $A_0=TCb$, $A_L=A_R=0$ and $h_i$ divides both $B_i$ and $A_i$.
For the central equation $B_0=Aa+Bb+TC(ad+bc)U$.
Project onto $(U,w)$ and impose $C_i=0\bmod h_i$. At outer primes
the $w$ derivative is a unit. At a prime of $h_0$ the derivative
$Ac+Bd$ is a unit since $Aa+Bb$ vanishes there and the substitution
is unimodular. Combine the equations by CRT, retaining each as a test.
The box has area at most $(|b|X+|a|Y)Z\le 2H/G^2$.

If any fibre above a projected point is large, $w$ is fixed there.
Otherwise there are at least $G^{\alpha/2}$ distinct projected points,
and Lemma~\ref{lem:patch} gives integral $U=P(t),w=Q_0(t)$ of bounded
degree satisfying the three projected congruences coefficientwise on
a power-sized piece. Keep the preimages of those points. If $Q_0$ is
constant we are done. Otherwise \eqref{eq:span} gives a parameter
interval of length $O(Z)$. Distinct projected points have distinct
parameters, and conversely on this piece.

\lead{Lifting with overlapping prime factors}
After substitution divide $C_i,B_i,A_i$ by $h_i$, writing
$C'_i,B'_i,A'_i$ for the integral quotients. On $(t,x)$ put
$D=x-cP(t)$ and use the tests
\begin{equation}\label{eq:lift}
 D=0\bmod |a|,\qquad
 K_i=a C'_i+B'_iD+A'_iD^2=0\bmod |a|g_i .
\end{equation}
When $D=az$, the latter expression is exactly $a$ times the divided
equation. This explains why no prime of $a$ can be dropped from
the modulus. We need one smooth equation at the full local precision
of $|a|g$ at each prime. Off $g$ the first test works. At a prime of
$g_L$ the $x$ derivative of $K_L$ is $a/h_L$ times a unit, hence a
unit by the gcd definition. Use $b/h_R$ on the right.

If $h_0<T$, then $T/h_0$ vanishes modulo $F$ and $(Aa+Bb)/h_0$
is a unit. Thus $K_0$ works. If $h_0=T$, then $g_0=F$ and $a,b$
are both units at $F$ by primitivity and the linear relation. Split
according as $\partial_x K_0$ vanishes modulo $F$, keeping the larger
part. Where it vanishes use this derivative as the smooth equation,
since $2Cb$ is a unit. Retain $K_0$ as a test in either case.
Now CRT supplies a smooth equation on all selected sites and
\eqref{eq:lift} supplies the extra tests.

The area is $O(ZX)\ll |a|g/G^2$ by \eqref{eq:liftarea}.
The pair $(t,x)$ determines $z$ and hence all three coordinates.
A second application of the patch lemma gives integral polynomials
$t,x$ satisfying \eqref{eq:lift} coefficientwise. Recover $z=D/a$
integrally, compose, and cancel the common factors. This gives
the required three congruences, and distinct sites remain distinct
since the projected parametrization is injective on its nodes.
\end{proof}

\lead{Why the overlap matters}
For example, take $L=5^3$ and $(a,b)=(5,1)$. Then $h_L=5$,
$g_L=5^2$ and the left test in \eqref{eq:lift} is needed modulo $5^3$.
Combining a test modulo $5^2$ with $5\mid D$ would still control
$K_L$ only modulo $5^2$. Dividing by $a$ would leave one digit of
the divided equation, where two are needed.

\subsection{Choosing the central edge}\label{sec:center}
Some edge $\ell$ is opposite an input with $L_k\le uv$ for the
other two primes $u,v$. Otherwise $V>(prs)^2$, impossible.
If possible choose such a fourth-power edge and cancel there.
Otherwise cancel at any fourth-power edge and use a cubic edge
opposite a small input as the central edge. The central mixed term
then has order exactly $n_\ell-1$ in both cases. Take
\[
 F=\ell,\quad T=G_\ell,\quad L=R_u,\quad R=R_v,\quad Z=\ceil{L_k}.
\]
With $X,Y$ the other rounded lengths, $Z\le uv$ and
$XYZ\le8TLR\,Q^{-\gamma}/(uv)$. Thus \eqref{eq:wide} holds
for large $Q$ if no pair was short. The modulus $N$ is at most
a fixed power of $G$. Lemma~\ref{lem:period} gives one of the two
alternatives already ruled out by the fixed-coordinate and moving
leading-product arguments.

All fixed-class fibres in the fourth-power case therefore have size
$Q^{o(1)}$. Cauchy--Schwarz on each fibre bounds the profile. Summing on
the cycles of the six copies and choosing $\gamma$ small in
\eqref{eq:tristrict} proves Theorem~\ref{th:triangle}.

%% file: sections/limits.tex
\nextsection
\section{Fifth powers and the limits of projection}\label{sec:limits}
Let the three exponents now be five, at odd primes. After the same sign
partitions, only depths one and two can lose a digit. A conflict requires
all three edges to have a forbidden relative sign. Denote the corresponding
depths by $h_\ell$.

\begin{proposition}[Two deeper cancellations]\label{prop:fifth}
Under \V, on a strict tile \eqref{eq:tristrict} within the indicated
partitions, the nonnegative contribution of conflicting collisions with
at least two $h_\ell=2$ is $\ll_{\gamma,\ep} Q^\ep W$.
\end{proposition}
\begin{proof}
Take $h_p=h_r=2$ with $p<r$ and $h_s=h\in\{1,2\}$. Choose cancellation
at $p$ alone and match classes to depths $h_\ell$ as before.
The six-copy cycle bound still applies. Now
\[
 D_1=p^2s^h,\quad D_2=p^2r^2,\quad D_3=r^2s^h,\qquad
 V\le prs^{5-2h}Q^{-\gamma}.
\]
As in the preceding section take $L_i=H_i/D_i>1$ after treating a
fixed input by the pair theorem. Divide the edge equations by
$\ell^{h_\ell}$, giving $R_p=p^3,R_r=r^3,R_s=s^{5-h}$.
At $p$ the mixed term has valuation four, so the equation is linear.
The other mixed exponents are $2,h$. Leading products on an integral
piece are divisible at the three edges by
\[
 E_p=1,\qquad E_r=r^2,\qquad E_s=s^{5-2h}.
\]
At $r$ use linearity modulo $r^2$ and the top term modulo $r^3$.
At $s$ use the top term alone. Their product is at least $prs^{5-2h}$,
excluding a piece with all coordinates moving. If one is fixed the two
others acquire full powers on the edges to the fixed input. After scaling
the two fixed classes the area is $\ll V/(R_uR_v)\ll R_\ell Q^{-\gamma}$
at the remaining edge $\ell$, giving the same contradiction by extraction.

Use the integer widths and $G$ of Section~\ref{sec:wide}.
A pair with width product at most $R_\ell/G^2$ gives a piece
by the same two extractions since $B^2\ll L_iL_j/E_\ell$ and
$(BL_k)^2\ll V L_k/E_\ell\le(R_u R_v)^2Q^{-\gamma}$, using
$prs^{5-2h}\le E_\ell R_uR_v$. For $h=2$ some pair is short
by $V^2\le(prs)^2 Q^{-2\gamma}$ and $R_pR_rR_s=(prs)^3$.

Let $h=1$ and suppose all pairs are wide. On the $s$ edge we get
$s\le 4prG^2Q^{-\gamma}\le pr$ since $L_2>1$. Thus $s^2\le pr^3$.
On the $r$ edge this gives
\[
 L_1\le 4ps^3 G^2Q^{-\gamma}/r^2\le p^2rs .
\]
Use Lemma~\ref{lem:period} with central edge $r$, so
$F=r$, $T=r^2$, $L=p^3$, $R=s^4$, $Z=\ceil{L_1}$ and $X,Y$
the remaining rounded lengths. The mixed term at $r$ has exactly
the required valuation two, and the linear edge at $p$ is allowed
as an outer equation. Now $XYZ^2\le 8V p^2rs\le 8TLR Q^{-\gamma}$.
Both alternatives in the lemma have been excluded. Recombining the
profiles proves the proposition.
\end{proof}

\subsection{A limitation at depth one}
For clarity, a polynomial period is a translation preserving all
edge polynomials coefficientwise. For an edge $\ell=ij$ of modulus
$\ell^n$ and mixed valuation $\nu$ capped at $n$, its conditions are
\begin{equation}\label{eq:period}
 \ell^{n-\nu}\mid w_i,w_j,\qquad A_\ell w_i+B_\ell w_j=0\bmod\ell^n .
\end{equation}
The coefficients of the translated difference force the divisibilities.
They kill its mixed constant term, leaving the linear test. The local
index is $\ell^{2n-\nu}$, since after taking out the compulsory powers
one primitive linear test remains modulo $\ell^\nu$. Put
$\lambda(w)=\max_i |w_i|/L_i$.

\begin{proposition}\label{prop:obstruction}
For comparable odd primes $p,r,s\asymp P\to\infty$ at exponent five
there are intervals of lengths $\floor{P^{5-1/12}}$, coefficients and a
diagonal collision with conflicting depth-one cancellations such that in
each of the three single-cancellation readings every nonzero polynomial
period satisfies
$\lambda(w)/(N/V)\gg P^{1/12}$ with $N=(prs)^4$. All pair areas exceed
their edge moduli by powers of $P$.
\end{proposition}
\begin{proof}
Let $P\le p,r,s\le CP$ be distinct, $T=\ceil{P^{1/4}}$ and
$H=\floor{P^{5-1/12}}$. For example $C=8$ suffices for existence by
Bertrand's postulate on three consecutive dyadic intervals.
Orient the edges $12,23,31$ cyclically. At $p^5$ take input residues
$(a,1,1)$ and coefficient residues $(a,p-1,0)$, where $1\le a<P$.
Use the cyclic versions with $b,c$ at $r^5,s^5$. CRT gives unit inputs
and the required three conductors. Start each interval immediately
before its chosen representative. The two copies are identical.
The phases at $p$ are $1,p-1,0$, so equal signs give depth one and
opposite signs depth zero. The same holds cyclically.

Consider the reading with cancellation at $p$. On each edge normalize
the first sign to $+1$ and call the relative sign $\sigma$. At $p$
the reduced equation, after dividing by one $p$, is
\[
 -sX-\sigma(p-1)arY-p(1+\sigma(p-1))srXY=0\bmod p^4 .
\]
Use $\sigma=1$ here and $-1$ at both cyclic variants. If all entries
of a nonzero period have magnitude at most $P^6 T$, \eqref{eq:period}
forces $(p^2s^3u,p^2r^3v,r^3s^3t)$ with
$|u|,|v|\le PT$, $|t|\le T$. The remaining tests are
\[
 s^4u=(1-p)ar^4v\bmod p^2,\quad
 p^3v=-bs^4t\bmod r,\quad cp^3u=-r^4t\bmod s .
\]
Fix $b,c$. There are at most $(2T+1)^3$ candidates:
$t,\floor{u/P},\floor{v/P}$ determine $u,v$ by the last two tests.
Each nonzero candidate forbids at most one $a$. Indeed the difference
of two choices is a unit at $p$, so $p^2\mid v,u$, forcing $v=u=0$
since $T<P$. The outer tests then force $t=0$. Even summing over
the three readings excludes at most $3(P-1)^2(2T+1)^3<(P-1)^3$
choices for large $P$.

Now $L_i\le H/P^2$, $V=H^3/(prs)^2$ and $H\ge P^{59/12}/2$.
Thus $\lambda(w)V/N>P^8 T H^2/(prs)^6\ge P^{1/12}/(4C^{18})$.
Each pair area divided by its edge modulus is at least
$H^2/(CP)^8\ge P^{11/6}/(4C^8)$.
\end{proof}

For $X-Y-p^2XY\bmod p^4$, taking $X=Y=pT$ gives a coefficientwise
solution with leading valuation sum two, one below the desired three.
The preceding proposition concerns a projection criterion, and this
example concerns a local leading term. Neither supplies excess moment.

\subsection{What the fourth reading gives}\label{sec:fourth}
In a conflict one can realize all three cancellations at the same time.
Start with cancellation at $12$ alone. Changing the sign at vertex $3$
leaves that depth fixed. Changing instead at $1$ would give units at $12$
and $23$, hence cancellation at $31$ by conflict. This last depth is
unchanged if we also switch vertex $2$, giving the original change at
$3$ up to overall sign. The argument at $23$ is identical.

Mark one digit at each edge. On a class of a fixed signed target,
subtract one solution and divide the three differences by $ps,pr,rs$.
The new moduli are $\ell^4$. The linear coefficients are units, and
the mixed coefficients are divisible by $\ell^2$, since the target
already contains one factor $\ell$. Put $N=(prs)^4$. For the unrounded
lengths $L_i$ of this class let $V=\prod L_i$. Then $V\le(prs)^3Q^{-\gamma}$
on \eqref{eq:tristrict}. Each local index is at most $\ell^6$. Thus the
minimum nonzero period in the weighted norm satisfies
\[
  (\lambda_1 V/N)^3\le (prs)^6 V^2/N^3\le Q^{-2\gamma}.
\]
Indeed set $t=((prs)^6/V)^{1/3}$. The integer points in
$\prod_i[0,t L_i]$ number strictly more than $(prs)^6$, and two with
identical local records differ by a period. The next lemma gives the
integral version used for a polynomial piece.

\clearpage
\begin{lemma}[An integral quotient plane]\label{lem:quotient}
On the three edges let the moduli $m_e$ be pairwise coprime, the two
linear coefficients units, and $C_e$ the mixed coefficient, divisible
by every prime of $m_e$. Write
\[
 N=\prod m_e,\qquad K=\prod_e\frac{m_e}{\gcd(m_e,C_e)}.
\]
Use positive integer side lengths $X_i$, set $U=\prod X_i$ and
$R(w)=\max_i |w_i|U/X_i$. There is a shortest nonzero period $gv$,
with $v$ primitive and $g\mid N$, and two integral forms $a,b$ on the
quotient by $\Z v$ giving coordinates on $\Z^2$. Their widths
$W(a)=\sum_i|a_i|X_i$ and $W(b)$ satisfy
\[
 R(gv)^3\le NKU^2,\qquad g W(a)W(b)\le6R(gv).
\]
The projected equations have combined modulus $N/g$, degree at most
two and a nonzero gradient at each surviving prime.
\end{lemma}
\begin{proof}
For edge $ij$ of modulus $m$ record $x_i\bmod m/\gcd(m,C)$ and
$Ax_i+Bx_j\bmod m$. Equal records are equivalent to a period difference
by \eqref{eq:period} and invertibility of $B$. Thus at most $NK$ records
occur. Minimize the positive integer $R=R(gv)$. The grid with
$\ceil{RX_i/U}$ consecutive integers in coordinate $i$ has distinct
records. Its size is at least $R^3/U^2$. Also $Nv$ is a period, so
$\gcd(g,N)v$ is one too. Minimality gives $g\mid N$.

Complete $v$ to a unimodular basis by two B\'ezout identities.
Choose two rows with $a\times b=v$ and a third row $c$ with $c\cdot v=1$.
The inverse matrix has last column $v$. Scale each row entry by $X_i$
and denote the first two scaled rows by $a',b'$. Among the allowed
pairs minimize $\|a'\|^2+\|b'\|^2$. Adding or subtracting a row from
the other shows that $2|a'\cdot b'|$ is at most each squared length.
The cross product has entries $v_i U/X_i$, so
\[
 \tfrac34\|a'\|^2\|b'\|^2\le \|a'\times b'\|^2\le 3R(v)^2.
\]
As $W(a)\le\sqrt3\|a'\|$, and likewise for $b$, the width bound follows.

At modulus $m$ divide the period tests by $\gcd(m,g)$. They say that
$v$ is a period modulo $m/\gcd(m,g)$. Substitution of an arbitrary
multiple of $v$ preserves the equation coefficientwise. Its last
derivative is therefore zero in the new coordinates, so one of the first
two survives at every remaining prime by unimodularity. The reduced
moduli multiply to $N/g$.
\end{proof}

\lead{Application to the fourth reading}
If $L_i\le1$ the class fixes that coordinate. Otherwise $X_i=\ceil{L_i}$
gives $U\le8V$, $K\le(prs)^2$. With $G=\ceil{Q^{\gamma/100}}$ we have
\[
 \frac{KU^2(6G)^3}{N^2}\le 64(6G)^3 Q^{-2\gamma}\le1
\]
for large $Q$. The lemma gives $W(a)W(b)G\le N/g$. For a class of size
at least $G^\alpha$, a fibre has more than $G^{\alpha/2}$ points or the
image has at least that many. In the first case all those points lie on
a single integral line, with direction $v$.

In the second case write $M=N/g$. Since $G\le M\le Q\le G^k$ for a
fixed $k>100/\gamma$, the projected width product is at most
$M^{1-1/k}$ and there are at least $M^{\alpha/(2k)}$ distinct sites.
The regular equation can be chosen separately at each prime of $M$.
Under \V, Lemma~\ref{lem:patch} therefore gives a bounded-degree
integral parametrization with a power of $G$ distinct nodes. The three
projected equations hold coefficientwise at their respective moduli.

\clearpage
\subsection{Choosing the direction and bounding the parameters}
The preceding construction used a shortest period. In some applications
a different direction is prescribed by the shape of the box. We give the
precise alternatives for that situation. Let $\tau(N)$ denote the number
of positive divisors of $N$.

\begin{corollary}[A prescribed direction]\label{cor:ray}
Assume the edge conditions of Lemma~\ref{lem:quotient} and the patch
lemma. Fix $k>0$ and $\alpha>0$. Suppose $N\le G^k$ and a box of
integer widths $X_i$ contains a set $E$ of at least $G^\alpha$ solutions.
Let $w$ be any nonzero period satisfying $6G R(w)\le N$.
For large $G$ one of the following holds.
\begin{enumerate}[leftmargin=1.75em,itemsep=.25em]
\item A parametrization by three integral polynomials of degree at most
one solves the three original equations coefficientwise and meets $E$
at $G^{\alpha/4}$ or more distinct points on integer parameters.
\item In the quotient by the direction of $w$, a bounded-degree
integral parametrization solves the projected equations coefficientwise.
At least $G^\beta$ distinct points on it have distinct preimages in $E$
and distinct integer parameters in $[1,N/g]$, where $g$ is the least
positive period multiplier on the primitive ray.
\end{enumerate}
Here $\beta>0$ and the degree bound depend only on $\alpha,k$.
\end{corollary}
\begin{proof}
Write $w=l v$ with $l>0$ and $v$ primitive. The positive multipliers
of $v$ that give periods are exactly the multiples of $g$, since periods
form a group. In particular $g\mid l,N$. The basis reduction and
elimination in Lemma~\ref{lem:quotient} use only the direction and the
divisibility $g\mid N$. Thus $G W(a)W(b)\le 6G R(w)/l\le N/g$.
Either a fibre exceeds $G^{\alpha/2}$ or the image has at least that size.

For the image apply Lemma~\ref{lem:patch} with the three tests, as on the
preceding page. For distinct integer parameters $u,t$ giving distinct
sites, $u-t$ divides both coordinate differences since the polynomials
are integral. One difference is nonzero. Hence $|u-t|<\max(W(a),W(b))\le
N/g$. Translate the parameter so that its least value is one. This
preserves the degree and all identities. Choose one preimage per point.

On a large fibre, write the sites as $x_0+t v$. The edge equations
become quadratic congruences in $t$. Fix a parameter $z$ of one site.
Group all the parameters by $\gcd(N,t-z)$. Choose the
largest group $T$ and $x\in T$. At modulus $m\mid N$ all
$\gcd(m,t-z)$, $t\in T$, have the same value $d$. Put
$r=m/d$ and $h=\gcd_{t\in T}(t-x)$. For a test $f(t)=A+Bt+Ct^2$,
\[
  m\mid f(t)-f(z)=(t-z)(B+C(t+z)),\qquad
  r\mid B+C(t+z).
\]
Subtract at $x$ to get $r\mid Ch$. Also $d\mid h,x-z$. Thus
$m\mid h(B+2Cx)$ and $m\mid Ch^2$, proving the coefficientwise
congruence after $t=x+hT'$ simultaneously for all edges. The class
has more than $G^{\alpha/2}/\tau(N)\ge G^{\alpha/4}$ members for large
$G$ by the divisor bound, so $h\ne0$ and every member is recovered.
\end{proof}

\lead{Remaining question}
Lifting the projected curve and comparing leading coefficients
at three cancelling edges remain unresolved here for the patterns
$(1,1,1)$ and $(1,1,2)$ up to permutation.

\lead{Why four readings need not suffice}
Let $p_0,p_1,p_2,p_3>3$ be distinct primes. Use modulus $q=\prod p_j^3$,
lengths $p_0^3,p_1^3,p_2^3p_3^3$ and two copies of $(1,1,1)$. In
reading $j$ prescribe the three signed coefficients at $p_j^3$ to be
$1,1,p_j-2$. Undo the signs and combine by CRT. All coefficients are
units. Reading $j$ has depth one at $p_j$ and zero at the other primes,
since a different reading flips exactly one sign up to overall reversal.
At the assigned prime \eqref{eq:Wp} gives $W_{p_j}=2$ instead of three.
Thus each reading supplies full-target modulus $q/p_j$ for a volume
of $q$. This shows an arbitrarily large loss in the selection rule.
It gives no lower bound for excess collisions.

%% file: sections/notes.tex
\partline{V \quad CHECKS AND SOURCES}
\section{Examples and source concordance}\label{sec:checks}
\subsection{Exact computations}
For indicator weights, let $a_t$ count tuples at target $t$ and let
$N_0=\sum_t a_t$. Then $\cM=\sum_t a_t^2$ and $W=N_0$. The following
are integer convolution counts with intervals beginning at one. The
accompanying \texttt{checks/examples.py} recomputes them with the Python
standard library. The ratios are exact and are not used as evidence for
an asymptotic exponent.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
$q=p^{6h}$ & Common length $p^{2h}$ & $D(m)$ & $\cM/W$\\
\midrule
$2^6$    &4&4&2\\
$2^{12}$ &16&16&8\\
$2^{18}$ &64&64&32\\
$3^{12}$ &81&81&$81/2$\\
$5^6$ &25&25&$65/4$\\
\bottomrule
\end{tabular}\par\smallskip
\textit{Three coefficients $(p^{4h},p^{4h},1)$. The pair of smaller orders
determines the scale.}
\end{center}

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
$q$ & First length & Second length & $\cM/W$\\
\midrule
$3^4 5^4$ &81&625&$19435/14319$\\
$3^3 5^5$ &135&625&$16217/11988$\\
$3^5 5^5$ &243&3125&$151283/108355$\\
\bottomrule
\end{tabular}\par\smallskip
\textit{Two coefficients $(1,-11)$ and volume $q$.}
\end{center}

\lead{The two sixth powers}
For $q=3^6 5^6=11\,390\,625$, lengths $3125,3645$ and coefficients
$(1,-199)$ there are $3\,240\,648$ unit pairs and $4\,299\,380$ ordered
collisions. Of these, $2\,908$ off-diagonal collisions have exact target
gcds $(9,25)$. At plus gcd nine, fixing the target and both classes
modulo $225$ gives $265\,772$ singletons, $1\,955$ doubletons and $124$
triples. All triples are collinear. There are $648$ unordered secants
with both differences divisible by $1125$, in $240$ residue blocks.

\lead{A conductor triangle}
Use $(p,r,s)=(5,7,3)$ and lengths $(75,147,105)$. With coefficients
$(343,27,125)$ modulo $105^3$, the $112\,560$ unit triples give
$124\,836$ ordered collisions. The triples $(4,4,73)$ and $(64,89,16)$
give target $927\,780$ with depth one at every edge. At modulus $105^4$
the coefficients $(104186593,100481877,97240625)$ retain this collision
at target $41\,676\,180$.

\lead{A fifth-power period test}
Take $(p,r,s)=(1009,1013,1019)$ and the site $(x,y,z)=(17,29,43)$.
Prescribe the ordered phases $1,\ell-1$ at each cyclic edge as in
Proposition~\ref{prop:obstruction}. Use lengths
$H,\floor{9H/10},\floor{17H/20}$ for $H=\floor{1009^{59/12}}$.
At cancellation on edge $12$, write the period as
$(p^2s^3u,p^2r^3v,r^3s^3t)$. The outer tests become
\[
 p^3zu=-r^4xt\bmod s,\qquad p^3zv=-s^4yt\bmod r.
\]
The script enumerates the nonzero candidates with $\lambda(w)\le2N/V$,
checking the original translation tests at each step. For cancellation at
$p,r,s$ in turn, the outer tests leave $4\,062$, $4\,094$ and $3\,840$
candidates. The central equation eliminates all of them.

\clearpage
\subsection{Where the six arguments enter}
The supplied drafts are identified by title and original numbering below.
The first four are dated 22 December 2026 and the last two 23 December 2026.
All companion results used in the deductions have been stated and developed
in this text. We assume the usual background in algebraic geometry and
number theory and cite the principal external results.

\begin{description}[style=nextline,leftmargin=0pt,labelindent=0pt,labelwidth=0pt,labelsep=0pt,itemsep=.75em]
\item[\textnormal{\textbf{I.} Modular hyperbolas in every fixed dimension}]
Theorems 1.1--1.2 become Corollary~\ref{th:prod}. The surface estimate
and the exact equation are Lemma~\ref{lem:monicsurface}. The four-variable
comparison appears in Section~\ref{sec:apps}.
\item[\textnormal{\textbf{II.} Polynomial congruences in short boxes}]
Theorem 1.1 and Corollary 1.2 are Theorem~\ref{th:path}.
Lemma~\ref{lem:cluster} treats the clustered evaluations. Section~\ref{sec:finitecluster}
gives the finite proof developed for Lean.
Section~\ref{sec:apps} includes the integral corollary, coupled systems,
extension fields and the mixed rational-phase theorem.
\item[\textnormal{\textbf{III.} Weighted reciprocal moments}]
Theorems 1.1--1.3 appear in Sections~\ref{sec:results}
and \ref{sec:fourier}. The geometric comparison uses
Lemma~\ref{lem:successive}. The rational-function extension is
Theorem~\ref{th:power}, followed by the bilinear estimate \eqref{eq:bilinear}.
\item[\textnormal{\textbf{IV.} Mixed reciprocal moments}]
Theorems 1.1--1.3 correspond to Theorems~\ref{th:general},
\ref{th:pair} and \ref{th:plc}. Section~\ref{sec:pairs} retains the
low-depth lattice argument and the separate coordinate comparison of
the original Theorem 6.1.
\item[\textnormal{\textbf{V.} Joint reciprocal collisions}]
Theorem 1.1 becomes Theorem~\ref{th:pair}. Section~\ref{sec:patch}
proves the required curve and rational-value inputs. The leading ratio,
iteration, four-input consequence and sixth-power example are in
Section~\ref{sec:pairs}.
\item[\textnormal{\textbf{VI.} Three reciprocal lists}]
Theorems 1.1--1.3 become Theorems~\ref{th:triangle}, \ref{th:triple}
and \ref{th:widths}. The two fifth-power propositions are
Propositions~\ref{prop:fifth} and \ref{prop:obstruction}. The latter
uses a finite count in place of random slopes. Lemma~\ref{lem:quotient}
and Corollary~\ref{cor:ray} develop the projection of the original Lemma~6.1.
\end{description}

\lead{Relation to the earlier translated-box manuscript}
The separate manuscript \emph{Modular hyperbolas in translated boxes at
arbitrary moduli} treats a related local polynomial problem. Its counting
conclusions also follow from the path method here. The local nonexistence of polynomial
curves implies the bounded-degree path test. Apply it on a rectangular
support and partition the box to recover the weighted estimate. This
argument avoids the earlier geometric alternative about minimal supports.
The companion Lean file checks this change of argument. The separate
derivation of that alternative remains incomplete.

\medskip
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Where to start} & \textbf{Main ingredients} & \textbf{Conclusions}\\
\midrule
Product fibres & \S\S\ref{sec:curves}--\ref{sec:sites} & \ref{th:path}, \ref{th:prod}\\
Reciprocal moments & \ref{th:plc}, \ref{lem:orient}, \ref{lem:allocate} & \ref{th:power}, \ref{th:general}\\
Two lists & \ref{lem:patch}, \ref{lem:ratios}, \ref{lem:leading} & \ref{th:pair}, \ref{cor:four}\\
Three lists & \ref{th:plc}, \ref{th:pair}, \ref{lem:period} & \ref{th:triple}, \ref{th:widths}, \ref{th:triangle}\\
Limits of projection & \S\S\ref{sec:triangle}--\ref{sec:limits} & \ref{prop:fifth}, \ref{prop:obstruction}, \ref{cor:ray}\\
\bottomrule
\end{tabular*}

\clearpage
\subsection{What the Lean project checks}\label{sec:verification}
The \proofguide\ gives a short argument and links to declarations for
every numbered result. It separates references to prior work, geometric
data to be supplied, deductions with those hypotheses, and results over
Mathlib alone. Its second view records references in the types and proof
terms of the \leansource. These references show which declarations Lean
uses. Interpreting a formal statement as the intended mathematical one
still requires reading its hypotheses.

\lead{Four independently stated targets}
The files \texttt{Challenge.lean} and \texttt{Solution.lean} present the
finite path test in Section~\ref{sec:curves}, the leading ratio in
Lemma~\ref{lem:leading}, the simultaneous choice of shifts in
Section~\ref{sec:fourier} and the long-period example in
Proposition~\ref{prop:obstruction}. The challenge contains four statement
templates. Each has a proof in the solution. These four results use
neither \V\ nor the geometric model assumptions.

\lead{The height input}
The declaration block for the bounded-degree statement comes from the
revision of \cite{OAI} identified below. The proof of that theorem is
external. For the same choice of divisor, model and Weil heights,
\texttt{Vojta.Choices} gives the finite count and the fixed-pair deduction
of Section~\ref{sec:height}. A separate presentation allows bounded height
changes and good-prime comparisons. In the rest of the library one can
also use the fixed-pair inequality directly.

\lead{Geometric inputs}
For a prescribed graph one supplies a smooth compactification, divisors
and local equations on a resolution, numerical classes, and compatible
metrics. One also supplies the pullbacks to covering curves, their pole
spaces and the local charts for maps, including the deformation dimension
bound. The incidence argument needs ordinary blowup charts over the
smooth locus of a centre, and the auxiliary surface computation takes
intersection data. In the text these choices use resolution, spreading,
deformation theory and positivity. The Lean records specify their
properties. The project does not construct all these records on the
particular schemes from the cited general theorems.

The checked deductions include the clustered expansion and its
dimension estimate, the construction of the arithmetic models from
these data, the divisor comparisons, and the deductions of the counting
and moment bounds. A theorem with such inputs is conditional even if
its proof term uses only Lean's usual axioms. In particular, checking
the four targets above does not certify the whole manuscript.

\lead{Contributions and provenance}
Aditya Bhattad supplied the six drafts and directed the project.
He credits 6.3 Astra with the primary mathematical research.
OpenAI Codex (GPT-6) prepared the exposition, Lean proofs, checks
and proof guide. The synthesis consolidates the fixed-pair conventions and common proof in
Sections~\ref{sec:curves}--\ref{sec:sites}. In Lemma~\ref{lem:rational}
the integral path test supplies the one-pole conclusion.
Section~\ref{sec:descent} gives a uniform proof by polynomial descent.
Lemma~\ref{lem:patch} uses the same interpolation estimate at the
real and finite places. The alternative coordinate comparison uses
integral leading coefficients. Section~\ref{sec:algebra} supplies a
second proof of Lemma~\ref{lem:leading} using the ring of coefficient
functions. The prime-field mean in Section~\ref{sec:apps} uses boxes
avoiding zero. Corollary~\ref{cor:four} allows four independent
inputs. We make no claim of
priority or independent human verification.

\clearpage
\phantomsection